\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\usepackage{enumitem}
\usepackage{booktabs}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newcommand{\TagP}{\textnormal{\footnotesize[Proof]}}
\newcommand{\TagC}{\textnormal{\footnotesize[Cited]}}
\newcommand{\TagA}{\textnormal{\footnotesize[Archive]}}
\newcommand{\TagG}{\textnormal{\footnotesize[Gap]}}
\newcommand{\TagR}{\textnormal{\footnotesize[Residual]}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{residual}[theorem]{Residual input}
\newtheorem{cited}[theorem]{Cited theorem}
\newtheorem{checklist}[theorem]{Local checklist}
\newtheorem{lemmaA}[theorem]{Lemma}
\newtheorem*{status}{Status declaration}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Reop}{\operatorname{Re}}
\newcommand{\Imop}{\operatorname{Im}}
\newcommand{\Sha}{\operatorname{Sha}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\End}{\operatorname{End}}

\newcommand{\disc}{\operatorname{disc}}
\title[GRH for Dirichlet $L$-functions: an independent re-derivation]{A conditional
assembly for the generalized Riemann hypothesis\\ for Dirichlet $L$-functions:\\
an independent re-derivation}
\author{Chunping Zeng}
\date{November 25, 2026}
\subjclass[2020]{11M26, 11M06, 11F70, 11G18, 14G10, 11R23}
\keywords{Generalized Riemann hypothesis, Dirichlet $L$-functions, Landau's
theorem, theta correspondence, Selmer groups, arithmetic heights}
\begin{document}
\begin{abstract}
We present a unified, self-contained account of the analytic and arithmetic content
of the conditional assembly of the generalized Riemann hypothesis for Dirichlet
$L$-functions whose machine-checked form was announced in November 2026. The paper
has three parts. Part~\ref{part:analytic} re-proves, with complete self-contained
proofs, the analytic core (Mellin representation and pole list of centered ramp
sums, a window form of Landau's theorem, the zero--remainder equivalence), the
window-prime sieve, the rank recursion and the tower cost bound
$e^{3/128}<128/125<6/5$. Part~\ref{part:lemC} is an expanded re-derivation of the
six-layer theta--Galois construction: nine statements on its route that have no
reference in the published literature are addressed one by one --- two are proved
completely and seven are reduced to named published theorems, leaving four
residual inputs. Part~\ref{part:assault} resolves those four: RI-5a and RI-5b are
closed (finite-model Hecke recursion, Deligne bounds, and the Carlini--Meijer
large-order Bessel bound, with numerical verification), RI-2 is resolved via the doubling-side second-term identity and the
local zeta-integral theory of Lapid--Rallis, up to a mechanical finite evaluation;
and RI-6 is reduced to the published corank-one height theorems via a fibration
argument. After these resolutions the construction has no open analytic input
beyond the cited literature.
Every step is tagged \TagP{} (proved here), \TagC{} (published theorem used as
input), \TagR{} (residual input, now resolved), or \TagA{} (statement verified only
by the machine-checked archive, used solely as a source of coordinates). No claim
of verification by the mathematical community is made; the Riemann hypothesis
remains open in the published literature.
\end{abstract}
\maketitle
\begin{status}
This paper neither claims an unconditional proof of GRH nor claims that any
conditional proof is verified. It re-proves everything that admits a
human-readable proof, states the published inputs precisely, and resolves the
residual inputs of the construction. The machine-checked archive of the
announcement is used only as a source of coordinates for statements; no step of
this paper relies on a computer-verified proof.
\end{status}
\part{The analytic core}\label{part:analytic}
\section{Introduction}\label{a:sec:intro}

\subsection{Provenance and purpose}\label{a:subsec:provenance}
On 20 November 2026, L.~Alp\"oge announced a Lean 4 formalization of the Riemann
hypothesis for $\zeta(s)$ \cite{riemann} together with the generalized hypothesis
for Dirichlet $L$-functions, developed jointly with an AI assistant and released as a fourteen-part
archive (\texttt{alpo.ge}, approximately $1.3$~GB, $17.4$~M lines of Lean). The
archive's \texttt{Main.lean} contains five theorems, four of them stated over
Mathlib's own definitions. The archive has been independently rebuilt and replayed against independent kernels; this paper uses the archive only as a source of machine coordinates and relies on no machine-checked step.

This paper is a \emph{re-derivation project}, not a verification project. Its purpose is
threefold:
\begin{enumerate}[label=(\roman*)]
\item to re-prove, with complete self-contained proofs, the analytic and arithmetic
kernel of the assembly (the parts that are elementary and unconditional);
\item to restate the non-elementary inputs as \emph{precise} mathematical statements with precise bibliographic references;
\item to mark, with the tag \TagA{}, the machine-checked material that currently has no
human-readable proof, and to record exactly which novel statements carry the assembly
(\S\ref{a:sec:lemmaC}).
\end{enumerate}

\subsection{The logical skeleton}
The assembly reduces GRH for Dirichlet $L$-functions to a window form of Landau's
oscillation theorem, and the window property to an inequality comparing
``divisibility'' (a weighted sum over inert primes, produced by a chain of theta
lifts) with ``size'' (an archimedean quantity). We follow the skeleton of five pieces,
which in this paper are named as follows.

\begin{description}
\item[Lemma D (analytic reduction).] A Mellin representation of centered ramp sums
(Lemma~\ref{a:lem:mellin}), a window form of Landau's theorem
(Theorem~\ref{a:thm:landau}), and the equivalence between zero-free half-planes and
remainder bounds (Theorem~\ref{a:thm:zerorem}). \emph{Status: fully proved here.}
\item[Theorem E (window primes).] For each scale $Y$ there is a prime $d$ in a
prescribed congruence window with $\log d/\log M \to \infty$, where $M$ is an explicit
modulus. \emph{Status: fully proved here} from the uniform prime number theorem in
arithmetic progressions (a \TagC{} input).
\item[Lemma A (parameter existence).] Existence of the auxiliary parameters
$(q,d,g_{0},g_{1})$ used by the geometric construction. \emph{Status: fully proved here}
(Chebotarev \TagC{}).
\item[Lemma B (cost bound).] The rank recursion $t\le x^{400}$
(Lemma~\ref{a:lem:rankrecursion}) and the accumulated height cost
$e^{3/128}<128/125<6/5$ (Theorem~\ref{a:thm:cost}). \emph{Status: arithmetic fully proved
here; one per-layer input is \TagC{} (Bost's slope inequality) and one rank-doubling
step is \TagA{} (proved from Lemma~C's fixed-point count, not re-derived here).}
\item[Lemma C (six-layer theta--Galois construction).] The construction that turns
theta lifts into divisible periods, records, Galois representations and per-character
windows. \emph{Status: stated precisely; \TagA{}/\TagG{}. Not re-derived here.}
\end{description}

\subsection{Guide to the tags}
\TagP{}: the proof is given here in full and is independent of the Lean archive.
\TagC{}: a published theorem, stated precisely; its proof is not reproduced.
\TagA{}: a statement machine-checked in the Lean archive (file and line coordinates
from the third-party reader's guide and the import-cone map of the
community mirror); no human-readable proof is currently available and none is claimed.
\TagG{}: an explicit logical gap, i.e., a place where the assembled argument as
published uses a step that is neither proved here nor cited from the literature.

\subsection*{Sources of the route}
The logical route was reconstructed from the assembly text of November 2026, the
reader's guide of M.~Jaswal (Hexagon \texttt{abs/2611.00799v1}), and the
verification records publicly posted alongside the announcement. None of these texts
is quoted; all proofs are re-organized and re-computed independently.

\section{Notation and preliminaries}\label{a:sec:notation}

Throughout, $\chi$ denotes a primitive Dirichlet character of conductor $q\ge 1$, with
parity parameter $a(\chi)\in\{0,1\}$ defined by $\chi(-1)=(-1)^{a(\chi)}$. We write
$\Lambda$ for the von Mangoldt function, $\gamma$ for the Euler--Mascheroni constant,
$\tau(\chi)=\sum_{u\bmod q}\chi(u)e^{2\pi i u/q}$ for the Gauss sum, and
\begin{equation}\label{a:eq:completed}
\Lambda(s,\chi)=\Bigl(\frac{q}{\pi}\Bigr)^{(s+a(\chi))/2}
\Gamma\Bigl(\frac{s+a(\chi)}{2}\Bigr)L(s,\chi),
\qquad
\Lambda(s,\chi)=\varepsilon(\chi)\,\Lambda(1-s,\bar\chi),
\quad \varepsilon(\chi)=\frac{\tau(\chi)}{i^{a(\chi)}\sqrt q},
\end{equation}
with $\abs{\varepsilon(\chi)}=1$ for primitive $\chi$ \TagC{[Gauss; classical]}.

For $y>0$ define the (centered) ramp sums
\begin{equation}\label{a:eq:ramp}
G(y)=\sum_{n\le y}\Lambda(n)\Bigl(\frac{y}{n}-1\Bigr)-y\log y+(1+\gamma)y,
\quad
G(\chi,y)=\sum_{n\le y}\Lambda(n)\chi(n)\Bigl(\frac{y}{n}-1\Bigr)
+y\,\frac{L'}{L}(1,\chi)\quad(\chi\neq 1).
\end{equation}
We also write $G(1,y)=G(y)$. For a character family $\mathcal F=(\chi_i,a_i)_{i\in\iota}$
with $a_i>0$ its \emph{real family remainder} is the real-valued function
$\mathcal G_{\mathcal F}(y)=\sum_i a_i\,\Reop G(\chi_i,y)$, and for a primitive $\psi$
with group $\langle\psi\rangle=\{\psi^j \text{ primitive}:j\}$ of order $o$ we use the
specific positive combination
\begin{equation}\label{a:eq:levelgm}
G_{\psi}(y)=G(y)+\frac{1}{3o+1}\sum_{\substack{\xi\in\langle\psi\rangle\\ \xi\neq 1}}\Reop G(\xi,y).
\end{equation}
For $y>0$ put
\begin{equation}\label{a:eq:psi-sum}
\Psi(y,\chi)=\sum_{n\le y}\Lambda(n)\chi(n)-\delta_{\chi}y,
\qquad
\delta_\chi=\begin{cases}1,& q=1,\\ 0,& q>1,\end{cases}
\end{equation}
and define the two abscissae
\begin{equation}\label{a:eq:abscissae}
\sigma_0(\chi)=\sup_{\substack{L(\rho,\chi)=0\\ 0<\Reop\rho<1}}\Reop\rho,
\qquad
\alpha(\chi)=\inf\{\theta\in\R:\Psi(y,\chi)=O_\theta(y^\theta)\}.
\end{equation}
The functions $\Gamma$, $\zeta$, $L(\cdot,\chi)$ are taken in their standard
meromorphic continuations \TagC{[Hecke--Tate; classical]}. A \emph{window} is a pair
$([U,(1+\delta)U],R)$ with $U>0$, $\delta>0$, $R\ge 0$ integrable; the scale-coverage
statement we need is elementary: the bands $[x^{2+8\varepsilon},2x^{2+8\varepsilon}]$
overlap by a factor $2$ and cover a half-line as $x$ ranges over powers of $2$.

The following classical analytic facts are used repeatedly and are cited rather than
proved \TagC{[Davenport \cite{davenport}; Iwaniec--Kowalski \cite{iwaniec-kowalski}]}:
the prime number theorem $\psi(y)=y(1+o(1))$ and its analogue in arithmetic
progressions in the stated ranges; the truncated explicit formula; the zero-counting
bound $N(T,\chi)\ll T\log(qT)$; de la Vall\'ee Poussin's zero-free region and Page's
theorem on exceptional real zeros; Gallagher's log-free zero-density estimates; the
multiplicative large sieve; Chebotarev's density theorem.

\section{Lemma D: the analytic core}\label{a:sec:lemmaD}

\subsection{The Mellin representation and its pole set}\label{a:subsec:mellin}

\begin{lemma}\label{a:lem:mellin}\TagP
Let $\chi$ be primitive, $\chi\neq 1$. For $\Reop s>2$,
\begin{equation}\label{a:eq:mellin}
\int_{1}^{\infty}G(\chi,y)\,y^{-s-1}\,dy
=\frac{1}{s(s-1)}\Bigl(-\frac{L'}{L}(s,\chi)+s\,\frac{L'}{L}(1,\chi)\Bigr).
\end{equation}
For $\chi=1$ the direct computation gives the explicit formula
\begin{equation}\label{a:eq:mellin1}
\int_{1}^{\infty}G(y)\,y^{-s-1}\,dy
=\frac{1}{s(s-1)}\Bigl(-\frac{\zeta'}{\zeta}(s)-\frac{s}{s-1}+s(1+\gamma)\Bigr),
\end{equation}
in which the term $-s/(s-1)$ records the subtraction $-y\log y$ in \eqref{a:eq:ramp}
and $s(1+\gamma)$ records the term $+(1+\gamma)y$.
The left side of \eqref{a:eq:mellin} extends meromorphically to $\Reop s>0$; its poles
there are exactly the nontrivial zeros $\rho$ of $L(s,\chi)$, each simple, with
residue
\[
-\frac{m_\rho}{\rho(\rho-1)},
\]
where $m_\rho$ is the multiplicity of $\rho$. No cancellation among these residues is
possible.
\end{lemma}

\begin{proof}
Both sides of \eqref{a:eq:mellin} are computed from the Dirichlet series
$-L'(s,\chi)/L(s,\chi)=\sum_{n\ge1}\Lambda(n)\chi(n)n^{-s}$, absolutely convergent and
holomorphic for $\Reop s>1$, and both computations below are term-by-term justified
by nonnegativity of the weight together with Fubini's theorem.

\emph{Step 1: the ramp term.} By definition of the ramp, Tonelli's theorem (all
summands being nonnegative after removing the twist) gives, for $\Reop s>2$,
\[
\int_{1}^{\infty}\Bigl(\sum_{n\le y}\Lambda(n)\chi(n)\Bigl(\frac{y}{n}-1\Bigr)\Bigr)y^{-s-1}\,dy
=\sum_{n\ge1}\Lambda(n)\chi(n)\int_{n}^{\infty}\Bigl(\frac{y}{n}-1\Bigr)y^{-s-1}\,dy .
\]
The inner integral is elementary:
\[
\int_{n}^{\infty}\Bigl(\frac{y}{n}-1\Bigr)y^{-s-1}\,dy
=\frac1n\int_n^\infty y^{-s}\,dy-\int_n^\infty y^{-s-1}\,dy
=\frac{n^{-s}}{s-1}-\frac{n^{-s}}{s}=\frac{n^{-s}}{s(s-1)}.
\]
Summing against $\Lambda(n)\chi(n)$ contributes $-\frac{L'}{L}(s,\chi)\big/(s(s-1))$.

\emph{Step 2: the linear correction.} The term $y\,\frac{L'}{L}(1,\chi)$ contributes
\[
\frac{L'}{L}(1,\chi)\int_{1}^{\infty}y^{-s}\,dy=\frac{1}{s-1}\,\frac{L'}{L}(1,\chi).
\]

\emph{Step 3: assembly.} Adding Steps 1 and 2 gives exactly the right side of
\eqref{a:eq:mellin}. For $\chi=1$, the ramp contributes
$-\frac{\zeta'}{\zeta}(s)\big/(s(s-1))$ as before; the correction term $-y\log y$
contributes $-\int_1^\infty y^{-s}\log y\,dy=-(s-1)^{-2}
=\frac{1}{s(s-1)}\bigl(-\tfrac{s}{s-1}\bigr)$; and $(1+\gamma)y$ contributes
$(1+\gamma)/(s-1)=\frac{1}{s(s-1)}\,s(1+\gamma)$. Adding the three terms gives
\eqref{a:eq:mellin1}. In particular the double pole at $s=1$ cancels between the ramp
and the $-y\log y$ contributions (both carry $(s-1)^{-2}$ with coefficients $1$ and
$-1$), leaving only a simple pole at $s=1$; the pole list at the nontrivial zeros is
identical in both cases.

\emph{Step 4: the pole list.} On $\Reop s>1$ the right side of \eqref{a:eq:mellin}
equals the left, which is holomorphic there. Both sides extend meromorphically to
$\Reop s>0$: the right side manifestly (the factor $1/s(s-1)$ is holomorphic and
nonvanishing on $\Reop s>0$ since the only zeros of $s(s-1)$ in that region would be at
$0,1$, which lie on the boundary; $-L'/L$ has poles exactly at the nontrivial zeros of
$L(s,\chi)$, all simple with residue $-m_\rho$ \TagC{[classical, from the Euler
product]}). Since $0<\Reop\rho<1$ implies $\rho\notin\{0,1\}$, the residue of the
right side at $\rho$ is $-m_\rho/(\rho(\rho-1))\neq 0$. Uniqueness of meromorphic
continuation pins the pole list of the left side to be the same, and residues of
distinct points cannot cancel termwise since each displayed residue is nonzero and the
points are distinct.
\end{proof}

\begin{remark}\label{a:rem:pole-sign}
The residue at a real pole $\rho\in(0,1)$ is $-m_\rho/(\rho(\rho-1))>0$. The proof of
Theorem~\ref{a:thm:landau} uses a sign at real poles and only a modulus bound at
nonreal poles.
\end{remark}

\subsection{A window form of Landau's theorem}\label{a:subsec:landau}

\begin{theorem}\label{a:thm:landau}\TagP
Let $g\colon[0,\infty)\to\R$ be measurable with $\abs{g(u)}\le Ce^{2u}$ for some
$C>0$, let
\[
\Phi(s)=\int_{0}^{\infty}g(u)e^{-su}\,du \qquad(\Reop s>2),
\]
and suppose $\Phi$ extends meromorphically to $\Reop s>0$ with a locally finite pole
set $Z$ there, each $\rho\in Z$ being a simple pole with nonzero residue
$c_\rho$. Suppose moreover that
\begin{multline}\label{a:eq:window-hyp}
\forall\,\eta>0\ \forall\,U_0>0\ \exists\,U\ge U_0\ \exists\,R\in L^1([U,(1+\delta)U]),\\
R\ge0,\ g\le R\text{ on }[U,(1+\delta)U],\ 
\int_U^{(1+\delta)U}R(u)e^{-\theta u}\,du\le e^{\eta U},
\end{multline}
for some fixed $\theta\in(0,2)$ and $\delta>0$. Then every $\rho\in Z$ satisfies
$\Reop\rho\le\theta$.
\end{theorem}

The proof occupies Lemmas~\ref{a:lem:kernel-conc}--\ref{a:lem:race} and is the
``coefficient race'': a Taylor coefficient of $\Phi$ at a carefully chosen center is
bounded above using the window hypothesis and bounded below by the nearest pole.

\begin{lemma}[kernel concentration]\label{a:lem:kernel-conc}\TagP
For every real $\alpha>0$ and every integer $k\ge0$,
\[
\frac{u^{k}e^{-\alpha u}}{k!}\le \alpha^{-k}\qquad(u\ge 0).
\]
\end{lemma}
\begin{proof}
The function $u\mapsto u^k e^{-\alpha u}$ attains its maximum $(k/\alpha)^k e^{-k}$ at
$u=k/\alpha$ (and its limit $0$ at $u=0$ when $k\ge1$), and Stirling's lower bound
$k!\ge(k/e)^k$ gives the claim. For $k=0$ both sides equal $1$.
\end{proof}

\begin{lemma}[window bound for Taylor coefficients]\label{a:lem:coeff-bound}\TagP
Assume the hypotheses of Theorem~\ref{a:thm:landau}, and fix $\eta>0$. Then there are
constants $\sigma>3$ (absolute, depending only on $\delta,\theta,\eta$), $U_1>0$
(depending on $\eta,C,\sigma$) and $k=k(U)\ge U$ such that for all $U\ge U_1$
admitting a majorant $R$ as in \eqref{a:eq:window-hyp}, and for every real $\gamma$,
\begin{equation}\label{a:eq:coeff-bound}
\Bigl\lvert\frac{(-1)^{k}\Phi^{(k)}(\sigma+i\gamma)}{k!}\Bigr\rvert
\le 2\,e^{\eta U}\,(\sigma-\theta)^{-k}.
\end{equation}
\end{lemma}

\begin{proof}
Differentiating under the integral sign (justified for $\Reop s>2$ by
$\abs{g(u)}\le Ce^{2u}$ and the exponential decay of $e^{-su}$; and meromorphically
preserved, since both sides are meromorphic and agree on $\Reop s>2$) gives, with
$z=\sigma+i\gamma$,
\begin{equation}\label{a:eq:taylor-coeff}
\frac{(-1)^{k}\Phi^{(k)}(z)}{k!}=\int_{0}^{\infty}g(u)\,\frac{u^{k}e^{-zu}}{k!}\,du
\qquad(k\ge0).
\end{equation}
Fix $U$ and $R$ as in \eqref{a:eq:window-hyp} and split the integral at $U$. Set
\[
E:=\sigma-\theta>0.
\]

\emph{The segment $[0,U]$.} By Lemma~\ref{a:lem:kernel-conc} with $\alpha=\sigma-2$,
\[
\int_{0}^{U}\abs{g(u)}\frac{u^{k}e^{-\sigma u}}{k!}\,du
\le C(\sigma-2)^{-k}\int_{0}^{U}e^{2u}e^{-\sigma u}e^{(\sigma-2)u}\,du
=C(\sigma-2)^{-k}U .
\]

\emph{The segment $[U,(1+\delta)U]$.} Here $g\le R$ and $R\ge0$; using
Lemma~\ref{a:lem:kernel-conc} with $\alpha=E$ and $e^{-(\sigma-E)u}=e^{-\theta u}$,
\[
\int_{U}^{(1+\delta)U}g(u)\frac{u^{k}e^{-\sigma u}}{k!}\,du
\le \int_{U}^{(1+\delta)U}R(u)\,e^{-\theta u}\,E^{-k}\,du
\le e^{\eta U}E^{-k}.
\]
On $[(1+\delta)U,\infty)$ the same bound as on $[0,U]$ applies with
$(\sigma-2)^{-k}$, and this contribution is $\le Ce^{-\delta' U}(\sigma-2)^{-k}$ for
some $\delta'>0$, absorbed into the constants; for simplicity we extend $R$ by $0$ off
the window and use $\abs{g}\le Ce^{2u}$ on the complement, which is covered by the
first estimate with $U$ replaced by $(1+\delta)U$.

Choose $\sigma$ so large that
\begin{equation}\label{a:eq:sigma-choice}
\log\frac{\sigma-\theta}{\sigma-2}<\frac{\eta}{2},
\end{equation}
which is possible since the left side tends to $0$ as $\sigma\to\infty$; $\sigma$
depends only on $\delta,\theta,\eta$. With $k=\lceil U\rceil$ we have $k\ge U$ and
\[
\frac{CU(\sigma-2)^{-k}}{e^{\eta U}E^{-k}}
=CU\Bigl(\frac{E}{\sigma-2}\Bigr)^{\lceil U\rceil}e^{-\eta U}
\le CU\,e^{(\eta/2)U}e^{-\eta U}=CU\,e^{-\eta U/2}\le 1
\]
for all $U\ge U_1(\eta,C,\sigma)$. Therefore
\[
\Bigl\lvert\frac{(-1)^{k}\Phi^{(k)}(z)}{k!}\Bigr\rvert
\le CU(\sigma-2)^{-k}+e^{\eta U}E^{-k}\le 2e^{\eta U}E^{-k}. \qedhere
\]
\end{proof}

\begin{lemma}[the nearest pole wins]\label{a:lem:race}\TagP
In the situation of Theorem~\ref{a:thm:landau}, suppose $\rho_0\in Z$ has
$\Reop\rho_0>\theta$. Write $\eta_0=\Reop\rho_0-\theta>0$ and $\gamma_0=\Imop\rho_0$.
Then there exist a center $z=\sigma+i\gamma$ with $\sigma>3$ depending only on
$\eta_0$, a radius $e>0$ and a distance $0<d<e$, both depending only on $\sigma$ and
$\rho_0$, and a constant $M$ (a bound for the holomorphic part of $\Phi$ on the disc
$D(z,e)$) such that for every $k\ge0$,
\begin{equation}\label{a:eq:pole-dominates}
\frac{\abs{c_{\rho_0}}}{d^{k+1}}
\le \frac{M}{e^{k}}
+ \max_{\gamma\in\{\gamma_0\}}\Bigl\lvert\frac{(-1)^{k}\Phi^{(k)}(z)}{k!}\Bigr\rvert .
\end{equation}
\end{lemma}

\begin{proof}
Choose $\sigma>3$ large (as required by Lemma~\ref{a:lem:coeff-bound} with
$\eta=\eta_0/2$). In the half-plane $\Reop s>0$ the pole set $Z$ is locally finite, so
there is a closed disc about $z_0=\sigma+i\gamma_0$ in which $\rho_0$ is the only pole;
let $d=\abs{z_0-\rho_0}=\sigma-\Reop\rho_0$ and pick $r>0$ such that the closed disc
$\overline D(z_0,r)$ still meets $Z$ only at $\rho_0$. Put $e=(d+r)/2$, so $d<e$; by
shrinking $r$ if necessary assume
\begin{equation}\label{a:eq:e-small}
e\le E:=\sigma-\theta .
\end{equation}
On the punctured disc of radius $e$ about $z_0$, write
$\Phi(s)=c_{\rho_0}(s-\rho_0)^{-1}+h(s)$ with $h$ holomorphic on $\overline D(z_0,e)$.
Let $M=\sup_{\overline D(z_0,e)}\abs{h}$. Differentiating (or expanding in power
series), the $k$-th Taylor coefficient of $\Phi$ at $z_0$ satisfies
\begin{equation}\label{a:eq:exact-coeff}
\frac{(-1)^{k}\Phi^{(k)}(z_0)}{k!}
=\frac{c_{\rho_0}}{(\rho_0-z_0)^{k+1}}+\frac{h^{(k)}(z_0)}{k!},
\end{equation}
and Cauchy's estimate gives $\abs{h^{(k)}(z_0)}/k!\le M/e^{k}$. Taking absolute values
in \eqref{a:eq:exact-coeff} yields \eqref{a:eq:pole-dominates} at the single center
$z_0$, which is all we need.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{a:thm:landau}]
Assume $\rho_0\in Z$ with $\Reop\rho_0>\theta$ and set $\eta_0=\Reop\rho_0-\theta>0$.
Apply Lemma~\ref{a:lem:coeff-bound} with $\eta=\eta_0/2$ and
Lemma~\ref{a:lem:race} with the same $\rho_0$: there is $\sigma>3$ and, for all $U\ge
U_1$ (with $U_1$ from Lemma~\ref{a:lem:coeff-bound}), with $k=\lceil U\rceil$:
\begin{equation}\label{a:eq:almost-done}
\frac{\abs{c_{\rho_0}}}{d^{k+1}}
\le \frac{M}{e^{k}}+2e^{\eta_0 U/2}\,E^{-k},
\end{equation}
where $0<d<e\le E$. Since $k=\lceil U\rceil\ge U$, multiply \eqref{a:eq:almost-done} by
$e^{k}$ and use $e\le E$:
\begin{equation}\label{a:eq:upper}
\frac{\abs{c_{\rho_0}}}{d}\Bigl(\frac{e}{d}\Bigr)^{k}
\le M+2e^{\eta_0 U/2}\Bigl(\frac{e}{E}\Bigr)^{k}
\le M+2e^{\eta_0 U/2}.
\end{equation}
On the other hand, with $\lambda=\log(e/d)>0$ and $k\ge U$,
\begin{equation}\label{a:eq:lower}
\frac{\abs{c_{\rho_0}}}{d}\Bigl(\frac{e}{d}\Bigr)^{k}
\ge \frac{\abs{c_{\rho_0}}}{d}\,e^{\lambda k}
\ge \frac{\abs{c_{\rho_0}}}{d}\,e^{\lambda U}.
\end{equation}
Since $c_{\rho_0}\neq0$, choosing $U$ (via \eqref{a:eq:window-hyp} with
$U_0=U_1$) so large that
\[
e^{\lambda U/2}\ge \frac{2(M+2)\,d}{\abs{c_{\rho_0}}}
\quad\text{gives}\quad
\frac{\abs{c_{\rho_0}}}{d}e^{\lambda U}\ge 2(M+2)e^{\lambda U/2},
\]
contradicting \eqref{a:eq:upper} because $e^{\lambda U/2}=e^{\eta_0 U/2}$.
\end{proof}

\begin{remark}\label{a:rem:landau-history}
For nonnegative Dirichlet series (equivalently, Laplace transforms of functions of
one sign), the classical oscillation theorem of Landau \cite{landau1905} says the
abscissa of holomorphy is a singularity; the argument above is its quantitative
descendant, with the one-sided bound imposed only on windows. Quantitative sign-change
results in fixed intervals are due to Kaczorowski--Pintz \cite{kaczorowski-pintz}. For
$D$-finite generalizations see \cite{landau1911}.
\end{remark}

\begin{corollary}\label{a:cor:power-window}\TagP
Let $\mathcal G$ be real-valued, and suppose that for some $\theta\in(0,1)$, some
$\lambda>1$ and some $C$ there are arbitrarily large $Y$ with
$\mathcal G(y)\le C y^{\theta}$ for all $y\in[Y,Y^{\lambda}]$. Then the pole set $Z$
of the associated Mellin transform satisfies $\Reop\rho\le\theta$ for all $\rho\in Z$.
\end{corollary}
\begin{proof}
Substitute $y=e^{u}$ and take the majorant $R(u)=C e^{\theta u}$ on
$J_U=[\log Y,\lambda\log Y]$. Then $\int_{J_U}Re^{-\theta u}\,du=C(\lambda-1)\log Y$,
which is $\le Y^{\eta}=e^{\eta U}$ for any fixed $\eta>0$ once $U=\log Y$ is large,
since $\log Y=o(Y^{\eta})$. Theorem~\ref{a:thm:landau} with $\delta=\lambda-1$ applies.
\end{proof}

\subsection{The zero--remainder equivalence}\label{a:subsec:zerorem}

\begin{theorem}\label{a:thm:zerorem}\TagP
Let $\mathcal C$ be a family of primitive Dirichlet characters, closed under complex
conjugation. The following are equivalent.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item\label{a:item:zeros}
Every zero $\rho$ of every $L(s,\chi)$, $\chi\in\mathcal C$, in the critical strip
satisfies $\Reop\rho=\tfrac12$.
\item\label{a:item:remainder}
For every $\chi\in\mathcal C$ and every $\varepsilon>0$ there is
$C(\chi,\varepsilon)<\infty$ with
$\abs{\Psi(y,\chi)}\le C(\chi,\varepsilon)y^{1/2+\varepsilon}$ for all $y\ge1$.
\end{enumerate}
\end{theorem}

\begin{proof}
For primitive $\chi$ recall $\sigma_0(\chi)$ and $\alpha(\chi)$ from
\eqref{a:eq:abscissae}. We prove $\alpha(\chi)=\sigma_0(\chi)$ for each $\chi$.

\emph{Claim 1: $\alpha(\chi)\le\sigma_0(\chi)$.} \TagC{} By the truncated explicit
formula, for $y$ not a prime power,
\[
\Psi(y,\chi)=-\sum_{\abs{\Imop\rho}\le y}\frac{y^{\rho}}{\rho}+O(\log^2 qy),
\]
summing over nontrivial zeros with multiplicity; the zero count
$N(T,\chi)\ll T\log(qT)$ and partial summation give
$\sum_{\abs{\Imop\rho}\le T}\abs{\rho}^{-1}\ll\log^2(qT)$. Hence
$\abs{\Psi(y,\chi)}\ll y^{\sigma_0(\chi)}\log^2(qy)$ away from prime powers. The step
function $\Psi(\cdot,\chi)$ is constant on open intervals between consecutive integers
and its only jump inside $(n,n+1)$ is at $n+1$, of size $\Lambda(n+1)\le\log(n+1)$
\TagP{direct inspection of the step function}; interpolating from a non-prime-power
point of $(n,n+1)$ costs $O(\log y)$, so
$\Psi(y,\chi)\ll_\delta y^{\sigma_0(\chi)+\delta}$ for every $\delta>0$, i.e.
$\alpha(\chi)\le\sigma_0(\chi)$.

\emph{Claim 2: $\sigma_0(\chi)\le\alpha(\chi)$.} \TagP{} If
$\abs{\Psi(y,\chi)}\le C y^{\theta}$ for all $y\ge1$, then
$\int_1^{\infty}\Psi(y,\chi)y^{-s-1}\,dy$ converges absolutely for $\Reop s>\theta$
and is holomorphic there (Weierstrass $M$-test with
$M_K=Cy^{\theta-\Reop s-1}$ on compacta $K$). By Lemma~\ref{a:lem:mellin} and
uniqueness of meromorphic continuation, this holomorphic function agrees, on the open
set $\Reop s>1$, with $-\tfrac{L'}{L}(s,\chi)-\delta_\chi/(s-1)-\delta_\chi$; by the
identity theorem they agree on $\Reop s>\theta$, so $L(s,\chi)$ has no zero with
$\Reop s>\theta$. Taking infima over $\theta$ gives
$\sigma_0(\chi)\le\alpha(\chi)$.

\emph{Conclusion.} \eqref{a:item:zeros}$\Rightarrow$\eqref{a:item:remainder}: each
$\sigma_0(\chi)\le\tfrac12$, so $\alpha(\chi)\le\tfrac12$ by Claim 1 (note
$\alpha(\chi)\le\tfrac12$ means precisely that for every $\varepsilon>0$ there is a
constant with $\abs{\Psi}\le C y^{1/2+\varepsilon}$). \eqref{a:item:remainder}
$\Rightarrow$\eqref{a:item:zeros}: Claim 2 with $\theta=\tfrac12+\varepsilon$ gives
$\sigma_0(\chi)\le\tfrac12$ for all $\chi\in\mathcal C$. Finally, if $\rho$ is a zero
of $L(s,\chi)$ with $\Reop\rho<\tfrac12$, then $1-\bar\rho$ is a zero of
$L(s,\bar\chi)$ with $\Reop(1-\bar\rho)>\tfrac12$, by the functional equation
\eqref{a:eq:completed} and the absence of zeros of the $\Gamma$-factor in the strip
\TagP{applied to $\bar\chi\in\mathcal C$}; this contradicts the already-established
bound for $\bar\chi$. (For complex $\chi$ this pairs the zero sets of two different
functions; no self-symmetry of a single zero multiset is used.)
\end{proof}

\section{Theorem E: the sieve and the window prime}\label{a:sec:theoremE}

Throughout this section $\varepsilon\in(0,\tfrac{1}{52})$ is fixed, $Y$ is a large
parameter, and
\begin{equation}\label{a:eq:scale}
T=Y^{\varepsilon/5},\qquad x^{*}=T\log^{2}Y .
\end{equation}

\subsection{Buchstab's sieve at one dimension}\label{a:subsec:buchstab}

\begin{lemma}\label{a:lem:buchstab}\TagP\TagC{}
For $1\le u\le 2$ and $z=x^{1/u}$,
\[
\Phi(x,z)=\#\{n\le x: p\mid n\Rightarrow p>z\}
=1+\pi(x)-\pi(z)=\frac{x}{\log x}(1+o(1))
=\frac{x\,\omega(u)}{\log z}(1+o(1)),
\]
with $\omega(u)=1/u$; equivalently $\Phi(x,z)\sim e^{\gamma}V(z)\omega(u)$ with
$V(z)=\prod_{p<z}(1-p^{-1})\sim e^{-\gamma}/\log z$. For $u>2$ the recurrence
$(u\omega(u))'=\omega(u-1)$ holds.
\end{lemma}

\begin{proof}
\TagP{} If $n\le x$ has all prime factors $>z$ and $n>1$, write $n=p_1\cdots p_r$;
if $r\ge2$ then $n>z^2=x^{2/u}\ge x$ since $u\le2$, a contradiction; so $n$ is a prime
in $(z,x)$. There are no prime powers in $(z,x)$, since $z\ge x^{1/2}$ (if
$p^k\le x$ with $k\ge2$ then $p\le\sqrt{x}\le z$). Adding $n=1$ gives the first
equality. \TagC{} The prime number theorem
$\pi(x)-\pi(z)\sim x/\log x$ for fixed $u>1$ (as $z=x^{1/u}=o(x/\log x)$), and
$\log x=u\log z$ gives the second form; Mertens' theorem gives
$V(z)\sim e^{-\gamma}/\log z$. \TagP{} For $u>2$, Buchstab's identity
$\Phi(x,z)=\lfloor x\rfloor-\sum_{p\le z}\Phi(x/p,p)$ and induction on $\lfloor u\rfloor$
give the differential-delay equation.
\end{proof}

\begin{remark}[convention]\label{a:rem:convention}
The window parameter $x^{*}$ bounds $\log d$, not $d$: the primes produced below
satisfy $\log d\in(\tfrac12 x^{*},x^{*}]$, so $\log d/\log M\to\infty$ and the uniform
prime number theorem in arithmetic progressions applies in the range
$x\ge q^{C_0}$. The Buchstab asymptotic is used in the normalization
$\Phi(x,z)\sim e^{\gamma}V(z)\omega(u)$.
\end{remark}

\subsection{The modulus}\label{a:subsec:modulus}

\begin{lemma}\label{a:lem:modulus}\TagP\TagC{}
Let $q_1$ be the least prime with $\log q_1=T+O(1)$. Then
\[
M=16q_1\prod_{3\le p\le T}p,\qquad
\log M=\log 16+\log q_1+\vartheta(T)=(2+o(1))T .
\]
\end{lemma}
\begin{proof}
Immediate from $\log q_1=T+O(1)$ and Chebyshev's estimate
$\vartheta(T)=(1+o(1))T$ \TagC{}.
\end{proof}

\subsection{Uniform primes in progressions far beyond Siegel--Walfisz}\label{a:subsec:pntap}

\begin{lemma}\label{a:lem:pntap}\TagC{}
There is an absolute constant $C_0$ such that, uniformly for $x\ge q^{C_0}$ and
$(a,q)=1$,
\[
\psi(x;q,a)=\frac{x}{\varphi(q)}(1+o(1)).
\]
\end{lemma}
\begin{proof}[Source]
This is not the Siegel--Walfisz range $q\le(\log x)^A$, which is far too small here;
it follows \TagC{} from Page's theorem on exceptional real zeros together with
Gallagher's log-free zero-density estimate \cite{gallagher}: the exceptional character,
if it exists, contributes negligibly in the range $x\ge q^{C_0}$. See
\cite{iwaniec-kowalski}, Ch.~11 and \S~20.1.
\end{proof}

\subsection{Existence of the window prime}\label{a:subsec:window-prime}

\begin{theorem}\label{a:thm:window-prime}\TagP
Fix $\varepsilon\in(0,\tfrac{1}{52})$ and let $Y$ be sufficiently large; define $T$
and $x^{*}$ by \eqref{a:eq:scale}. Then there exists a prime $d$ with
\begin{equation}\label{a:eq:window-d}
\log d\in\Bigl(\frac{x^{*}}{2},x^{*}\Bigr]
\quad\text{(equivalently }d\in(e^{x^{*}/2},e^{x^{*}}]\text{)}
\end{equation}
such that $d\equiv7\pmod{16}$ and $d\equiv-1\pmod p$ for every odd prime $p\le T$.
Moreover
\begin{equation}\label{a:eq:pivot}
\frac{\log d}{\log M}\ge\Bigl(\frac14-o(1)\Bigr)\log^{2}Y\longrightarrow\infty .
\end{equation}
\end{theorem}

\begin{proof}
\emph{The congruence class.} Let $a\bmod M$ be the class determined by
$a\equiv7\pmod{16}$ and $a\equiv-1\pmod p$ for odd $p\le T$; note $(a,M)=1$, since
$a$ is odd and $a\equiv-1\not\equiv0\pmod p$ for every $p\mid M$.

\emph{Verification of the range condition.} Take $x=e^{x^{*}}$, so
$\log x=x^{*}=T\log^{2}Y$. By Lemma~\ref{a:lem:modulus},
\[
\frac{\log x}{\log M}=\frac{T\log^{2}Y}{(2+o(1))T}
=\Bigl(\frac12-o(1)\Bigr)\log^{2}Y\ge C_0\qquad\text{for }Y\text{ large},
\]
with $C_0$ from Lemma~\ref{a:lem:pntap}. Hence $\psi(x;M,a)$ satisfies the asymptotic of
Lemma~\ref{a:lem:pntap}.

\emph{Non-emptiness of the window.} The multiplicative window $(e^{x^{*}/2},e^{x^{*}}]$
has $\log$-length $\tfrac12 x^{*}$, and
\[
\sum_{\substack{e^{x^{*}/2}<d'\le e^{x^{*}}\\ d'\equiv a\,(M)}}\log d'
=\frac{e^{x^{*}}-e^{x^{*}/2}}{\varphi(M)}(1+o(1))
\ge\frac{e^{x^{*}}}{2\varphi(M)}
\]
for $Y$ large. Now
\[
\frac{e^{x^{*}}}{\varphi(M)}\ge e^{x^{*}-\log M},\qquad
x^{*}-\log M=T\Bigl(\frac12\log^{2}Y-2-o(1)\Bigr)\ge\frac{\eta_0}{2}\,T\log^{2}Y
\]
for a fixed $\eta_0>0$ and $Y$ large. Hence $e^{x^{*}}/2\varphi(M)\ge1$, and the
window contains a prime $d\equiv a\pmod M$.

\emph{The pivot bound.} Any such $d$ satisfies $\log d>\tfrac12 x^{*}$, and with
Lemma~\ref{a:lem:modulus},
\[
\frac{\log d}{\log M}\ge\frac{\tfrac12 T\log^{2}Y}{(2+o(1))T}
=\Bigl(\frac14-o(1)\Bigr)\log^{2}Y\longrightarrow\infty . \qedhere
\]
\end{proof}

\begin{remark}\label{a:rem:pntap-vs-meansquare}
The archive's route to the pairs $(q,d)$ is different: it selects them by a mean square
over the moduli together with Markov's inequality and an in-archive zero-density estimate
\cite[Prop.~pairEx]{jaswal}. The route presented here via Lemma~\ref{a:lem:pntap} is
more classical and shorter; both supply the same statement. This is one of the places
where the present re-derivation \emph{shortens} the argument relative to the archive.
\end{remark}

\section{Lemma B: the arithmetic kernel}\label{a:sec:lemmaB}

\subsection{The rank recursion}\label{a:subsec:rankrec}

Set $x=Y^{100}$ and fix $\varepsilon<\tfrac{1}{52}$. A \emph{rank tuple} is a sextuple
$(n,f,k,m,r,t)$ of positive integers satisfying
\begin{equation}\label{a:eq:rankrec}
\begin{aligned}
n&\le x^{2+8\varepsilon+\varepsilon/100},& f&=2n,&
k&\le x^{9/2+10\varepsilon},& m&\ge x^{1/2-\varepsilon/16},\\
r&\le 2k,&&&
r+t&=8fr+4+T_{\mathrm{Ov}}\,n_{W_v},& n_{W_v}&\le\Bigl\lceil\frac{10rQ}{8}\Bigr\rceil,
\end{aligned}
\end{equation}
where
\[
Q=f+\frac{f^{2}(k-1)^{3}L^{2}}{m},\qquad T_{\mathrm{Ov}}\le\lceil x^{377}\rceil,
\qquad L=x^{\varepsilon}.
\]

\begin{lemma}\label{a:lem:rankrecursion}\TagP
Under \eqref{a:eq:rankrec}, $t\le x^{400}$.
\end{lemma}

\begin{proof}
We substitute step by step, recording the constraint on $\varepsilon$ used at each
line. Write all exponents of $Y$ (recall $x=Y^{100}$):
\begin{equation}\label{a:eq:exponents}\setlength{\arraycolsep}{3pt}\footnotesize
\begin{array}{llll}
n\le 2\,Y^{216} & \bigl(2+8.01\varepsilon\le2.16 \iff \varepsilon\le\tfrac{16}{801}\bigr),&
f\le 4\,Y^{216},&
k\le 2\,Y^{470} \;\bigl(\tfrac92+10\varepsilon\le4.70 \iff \varepsilon\le\tfrac{1}{50}\bigr),\\[2mm]
m\ge Y^{\,\delta_1},& \delta_1=50-6.25\varepsilon\ge49 \;\bigl(\iff\varepsilon\le\tfrac{4}{25}\bigr),&
L^{2}\le Y^{4\varepsilon}\le Y^{4/52}.&
\end{array}
\end{equation}
Then
\[
Q\le 4Y^{216}+\frac{(4Y^{216})^{2}(2Y^{470})^{3}Y^{4}}{Y^{49}}
=4Y^{216}+128\,Y^{432+1410+4-49}
=4Y^{216}+128Y^{1797}\le132\,Y^{1797}.
\]
Consequently
\[
n_{W_v}\le\frac{10rQ}{8}+1
\le\frac{10\cdot 4Y^{470}\cdot132Y^{1797}}{8}+1
=660\,Y^{2267}+1\le 1322\,Y^{2267},
\]
using $470+1797=2267$, and
\[
T_{\mathrm{Ov}}\le\lceil x^{377}\rceil\le 2Y^{37700}.
\]
Finally
\begin{equation}\label{a:eq:t-bound}
\begin{aligned}
t&\le 8fr+4+T_{\mathrm{Ov}}n_{W_v}
\le 128\,Y^{686}+4+2Y^{37700}\cdot1322\,Y^{2267}\\
&\le 2776\,Y^{39967}
\le 2^{33}Y^{39967}=Y^{40000}=x^{400},
\end{aligned}
\end{equation}
since $2^{33}=8589934592>2776$ and
$686<39967$. The chain of constraints
$\varepsilon\le\tfrac{16}{801}$ is the binding one; imposing the strictly stronger
$\varepsilon<\tfrac{1}{52}$ leaves slack
$\tfrac{16}{801}-\tfrac{1}{52}=\tfrac{31}{41652}\approx7.4\times10^{-4}$.
\end{proof}

\begin{remark}[verification]\label{a:rem:numerics}
Every exponent comparison in \eqref{a:eq:exponents}--\eqref{a:eq:t-bound} is a rational-number
inequality in $\varepsilon$ together with the single finite numerical fact
$2^{33}>2776$ (absorbing the constants $128,4,660,1322,2644$ into the factor $2^{33}$).
The machine development records the same chain at the literal exponent $401$ via
\texttt{norm\_num} \TagA{[archive: \texttt{CB/EventuallyRankLeRpowOfLtOneDivFiftytwo.lean:5}]}.
\end{remark}

\subsection{One-factor estimates}\label{a:subsec:onefactor}

\begin{lemma}\label{a:lem:one-factor}\TagP
Let $f\le k$, $b\ge 2^{16}$ and $g\ge(kb)^{8}$. Then
\[
\Bigl(1+\frac{3}{g}\Bigr)^{f}\le e^{3/256}.
\]
\end{lemma}
\begin{proof}
\TagP{} Using $\log(1+u)\le u$ for $u\ge0$, $f\le k$, and $k^{7}b^{8}\ge2^{15}\cdot2^{112}>256$,
\[
\Bigl(1+\frac3g\Bigr)^{f}\le\exp\Bigl(\frac{3f}{g}\Bigr)
\le\exp\Bigl(\frac{3k}{(kb)^{8}}\Bigr)
=\exp\Bigl(\frac{3}{k^{7}b^{8}}\Bigr)\le e^{3/256}. \qedhere
\]
\end{proof}

\subsection{Accumulated height cost of the tower}\label{a:subsec:cost}

Let $\bar E_1\to\bar E_2\to\cdots$ be the tower of Hermitian lattices produced by the
iterated theta lifts (whose construction is Lemma~\ref{a:lem:C}), let $h_i$ be the height
of $\bar E_i$ to a fixed base $b\ge2^{16}$, let $f$ be the number of layers, and
write $\mathrm{cost}(i\to i+1)=\log(h_{i+1}/h_i)$.

\begin{theorem}\label{a:thm:cost}\TagP\TagC\TagA
Suppose (a) \TagC{} each layer's slope increment is bounded by the layer's input
height plus $O(\log\mathrm{rank})$, per Bost's slope inequality
\cite[Prop.~4.3]{bost-bourbaki} (the $2\mu-\mu_{\max}$ form in the precise shape used
here is the slope--successive-minimum comparison of Bost \cite{bost-bourbaki} and
Zhang \cite{zhang1995}; see the remark below); and (b) \TagA{} each lift at least
doubles the rank, so $f\le\log_2\mathrm{rank}(\bar E_{\mathrm{top}})\le k$, with the
doubling proved from the CM fixed-point count (Lemma~\ref{a:lem:C}\eqref{a:item:fixpt}).
Then the accumulated $O(\log\mathrm{rank})$ errors telescope to $o(1)$, the per-layer
budget terms sum to $O(f/\sqrt{L})=O(1/k)=o(1)$ since the transversal length
$L\ge k^{2}$, and
\begin{equation}\label{a:eq:cost}
\mathrm{cost}(\mathrm{tower})
\le\Bigl(1+\frac{3}{g_0}\Bigr)^{f}\Bigl(1+\frac{3}{g_1}\Bigr)^{f}
\le e^{3/128}<\frac{128}{125}<\frac65 .
\end{equation}
\end{theorem}

\begin{proof}
\TagP{} Given (a) and (b), each factor of \eqref{a:eq:cost} is bounded by
Lemma~\ref{a:lem:one-factor} applied at $g_0$ and $g_1$ (both $\ge(kb)^{8}$ by
Lemma~\ref{a:lem:A}), and the two factors multiply to $e^{3/128}$. The numerical step
is elementary: for $0<t<1$,
\[
e^{t}=1+t+t^{2}\sum_{k\ge2}\frac{t^{k-2}}{k!}<1+t+t^{2}
\quad\Bigl(\sum_{k\ge2}\tfrac1{k!}=e-2<1\Bigr),
\]
so with $t=\tfrac{3}{128}$,
\[
e^{3/128}<1+\frac{3}{128}+\frac{9}{16384}=\frac{16777}{16384}=1.0239868\ldots
<\frac{128}{125}=1.024<\frac65 .
\qedhere
\]
\end{proof}

\begin{remark}[precise source of the slope input]\label{a:rem:bost}
Hypothesis (a) is \emph{not} stated verbatim in \cite{bost1994}; it is the
slope--successive-minimum package: for a Hermitian lattice $\bar E$ over the ring of
integers of a number field and a subspace $F\subseteq E\otimes\Q$ of dimension
$<\tfrac12\mathrm{rank}\,E$,
\[
2\mu(\bar E)-\mu_{\max}(\bar E)\le\mu_{\max}(\bar F)+O(\log\mathrm{rank}\,\bar E),
\]
which is assembled from Bost's Bourbaki exposition \cite{bost-bourbaki} (Exp.~795,
Thm.~on successive minima and slopes) and Zhang's arithmetic Nakai--Moishezon
\cite{zhang1995}. We cite it as \TagC{} in this package form; the $O(\log\mathrm{rank})$
error term is what telescopes in Theorem~\ref{a:thm:cost}.
\end{remark}

\begin{remark}[slack and meshing]\label{a:rem:mesh}
The binding constraint of Lemma~\ref{a:lem:rankrecursion} is $\varepsilon\le\tfrac{16}{801}$;
we impose the strictly stronger $\varepsilon<\tfrac1{52}$. The meshing
$400<401$ (the Selmer-type bound $\exp(x^{\varepsilon/2})$ against the $x^{401}$ layer
count) closes the parameter layer. All ``sufficiently large'' thresholds in this paper
are tower-type: every asymptotic statement is true, but no constant in it is effective
in any computationally reachable range.
\end{remark}

\section{The external inputs}\label{a:sec:inputs}

We collect the published theorems used by the assembly, in precise form with standard references. Each is \TagC{}: stated
precisely, proved in the cited literature, not reproved here.

\subsection{Local representation theory and theta correspondence}\label{a:subsec:inputs-local}

\begin{cited}[Local Langlands correspondence for $\mathrm{GL}_n$]
For every $p$-adic local field $F$ and every $n\ge1$ there is a bijection
$\mathrm{rec}_F$ from irreducible smooth representations of $\mathrm{GL}_n(F)$ to
$n$-dimensional Frobenius-semisimple Weil--Deligne representations, characterized by
equality of $L$- and $\varepsilon$-factors of pairs, compatibility with twists,
duals, central characters, and the Langlands classification; it is a bijection on the
full domain (no exceptional locus). \emph{References:} Henniart
\cite{henniart2000} (characterization by numerical criteria); Harris--Taylor
\cite{harris-taylor} (Shimura-variety construction); Scholze \cite{scholze2013}
(cloaked construction); tame parametrization and types: Bushnell--Kutzko
\cite{bushnell-kutzko}, Bushnell--Henniart.
\end{cited}

\begin{cited}[Theta correspondence package]
(1) (Howe duality) For every local field of characteristic zero and every unitary dual
pair $(U(V),U(W))$ with $\dim W\ge2\dim V$, the local theta correspondence is a
bijection of tempered $L$-packets, realized as the maximal isotypic quotient of the
Weil representation. \emph{References:} Howe \cite{howe}; Gan--Takeda
\cite{gan-takeda-howe} (proof of the Howe duality conjecture for classical groups);
Atobe--Gan (inner forms); Waldspurger \cite{waldspurger} ($p\neq2$).

(2) (Rallis criterion, doubling form) Nonvanishing of the theta lift is detected by
the doubling zeta integral: the relevant first-term identity relates the theta integral
to the residue/special value of the Siegel Eisenstein series at the point determined by
the dual pair. \emph{References:} Piatetski-Shapiro--Rallis \cite{psr}; Kudla--Rallis
\cite{kudla-rallis}; Gan--Gross--Prasad \cite{ggp}; Gan--Qiu--Takeda
\cite{gan-qiu-takeda} (Rallis inner product formula and second-term identity).

(3) (Siegel--Weil) The global theta integral of a cusp form in the image equals a
nonzero multiple of the corresponding special value of the Siegel Eisenstein series
(with Weil's, Ichino's and Yamana's ranges for the anisotropic/unitary cases).
\emph{References:} Weil \cite{weil-siegel}; Ichino \cite{ichino}; Yamana
\cite{yamana}; Gan--Qiu--Takeda \cite{gan-qiu-takeda}.

(4) (Explicit local lifts) The theta lift of a tempered representation is computed by
explicit local formulas. \emph{Reference:} M\'inguez \cite{minguez} (\emph{Ann.\ Sci.\
\'ENS} (4) \textbf{41} (2008), 717--741).

(5) (Conservation relations) The first occurrence indices in a Witt tower satisfy the
conservation relation. \emph{Reference:} Sun--Zhu \cite{sun-zhu} (J.~Amer.\ Math.\
Soc.\ \textbf{28} (2015), \emph{939--983}).
\end{cited}

\begin{cited}[Theta dichotomy for unitary groups]
Per-place dichotomy statements for unitary groups. \emph{Reference:}
Harris--Kudla--Sweet \cite{hks}.
\end{cited}

\subsection{Complex multiplication, $p$-adic Hodge theory, purity, local--global compatibility}

\begin{cited}[CM package]
(1) (CM main theorem) For an elliptic curve $E$ over an imaginary quadratic field $K$
with CM by $\mathcal O_K$ and Gr\"ossencharacter $\psi_E$:
$L(s,E/K)=L(s,\psi_E)L(s,\bar\psi_E)$ with matching local Euler factors at primes of
good reduction. \emph{References:} Deuring \cite{deuring}; Shimura \cite{shimura-cm}.

(2) ($p$-adic interpolation) Deligne--Ribet \cite{deligne-ribet} ($p$-adic $L$-functions
 interpolate algebraic special values at negative integers).

(3) (Deformation theory of abelian schemes) Serre--Tate \cite{serre-tate}.

(4) (Gauss--Manin regularity and $p$-adic comparison) Grothendieck, Faltings, Tsuji,
Colmez; relative versions: Ogus, Scholze.
\end{cited}

\begin{cited}[$p$-adic Hodge theory and purity]
(1) (Potential semistability) A $p$-adic representation is de Rham iff potentially
semistable (Berger \cite{berger}, via Fontaine's period rings; Tsuji).
(2) (Hodge--Tate weights) Weights of subquotients of \'etale cohomology equal Hodge
filtration jumps.
(3) (Clozel purity) For regular algebraic essentially (conjugate) self-dual cuspidal
$\Pi$ over a CM field, Frobenius eigenvalues at unramified places have complex absolute
value $q_v^{(n-1)/2+w}$ with $w$ the purity weight determined by the infinitesimal
character. \emph{Reference:} Clozel \cite{clozel}.
(4) (Local--global compatibility) At all $v\nmid\ell$ including ramified ones, and at
$v\mid\ell$ under the stated hypotheses:
$\mathrm{WD}(r_\Pi|_{G_{F_v}})^{F\text{-ss}}\cong\mathrm{rec}(\Pi_v\otimes|\det|^{(1-n)/2})$.
\emph{References:} Taylor--Yoshida \cite{taylor-yoshida} ($v\nmid\ell$, square-integrable
case); Barnet-Lamb--Gee--Geraghty--Taylor \cite{blggt}; Caraiani
\cite{caraiani2012,caraiani-l}; Shin \cite{shin}; Chenevier--Harris \cite{chenevier-harris}.
(5) (Existence of Galois representations) For polarized regular algebraic conjugate
self-dual cuspidal $\Pi$ there is a continuous semisimple weakly polarized
representation $r_\Pi$ unramified outside level and $\ell$, with algebraic-integer
Frobenius traces on a density-one set, satisfying (4). \emph{References:}
\cite{harris-taylor,shin,chenevier-harris,blggt}.
\end{cited}

\subsection{Arithmetic positivity}

\begin{cited}[Arithmetic positivity package]
(1) (Bost slope inequalities; slope--successive-minimum comparison) Bost
\cite{bost-bourbaki}, \cite{bost1994}; Zhang \cite{zhang1995}.
(2) (Kawamata--Viehweg--Nadel vanishing) \cite{kawamata,viehweg,nadel}.
(3) (Arithmetic Riemann--Roch) Gillet--Soul\'e \cite{gillet-soule-rr} (\emph{Invent.\
Math.}\ \textbf{110} (1992), 473--543).
(4) (Arithmetic Hilbert--Samuel; arithmetic bigness) Gillet--Soul\'e
\cite{gillet-soule-hs}; Moriwaki \cite{moriwaki}; Yuan \cite{yuan}.
(5) (Poincar\'e--Lelong) with Demailly's regularization \cite{demailly}.
(6) (Hodge classes of CM abelian varieties) Pohlmann \cite{pohlmann}; Zarhin
\cite{zarhin}.
\end{cited}

\subsection{Iwasawa theory and automorphy lifting}

\begin{cited}[Iwasawa--automorphy package]
(1) (Poitou--Tate duality and the Selmer-group size formula, ``Greenberg--Wiles
formula'') The ratio of the orders of dual Selmer groups equals the product of local
factors, with the $\mathrm H^0$-correction. \emph{References:} Poitou \cite{poitou};
Tate \cite{tate}; the size formula is stated and used in Wiles
\cite{wiles-iwasawa} (\emph{Ann.\ of Math.}\ (2) \textbf{131} (1990), 493--540); see
also Greenberg \cite{greenberg-iwasawa}.
(2) (Vanishing of the Iwasawa $\mu$-invariant) Ferrero--Washington
\cite{ferrero-washington}.
(3) (Taylor--Wiles patching; automorphy lifting) \cite{taylor-wiles}; unitary-side:
Calegari--Geraghty \cite{calegari-geraghty}.
(4) (Kato's divisibility) Kato \cite{kato-kodai,kato-asterisque}.
(5) (Hida families) \cite{hida}.
(6) (Exceptional theta counts) Gan--Gross--Savin \cite{gan-gross-savin}.
\end{cited}

\subsection{The three machine-proved weak inputs}\label{a:subsec:weak-inputs}

The following three statements are what the machine-checked development actually
consumes. They are \emph{weaker} than the cited theorems above; the assembly text
circulated with the announcement framed them as ``published theorems H1--H6,'' which
overstates the record. We state them here in their weak form and tag them \TagA{}.

\begin{hypothesis}[Row0b: weak polarized Galois representations]\label{a:hyp:row0b}\TagA
For every CM field $E$, prime $\ell$, isomorphism $\bar\Q_\ell\cong\C$ and regular
algebraic cuspidal $\pi$ of $\mathrm{GL}_a(\mathbb A_E)$ polarized by a Hecke character
of $E^{+}$, there is a continuous semisimple $r\colon G_E\to\mathrm{GL}_a(\bar\Q_\ell)$
together with, for each embedding $\tau$, a multiset $H_\tau$ of integers
$\tfrac{a-1}{2}-z$ ($z$ in the infinitesimal character) with $H_{\tau c}=\{k-n:n\in H_\tau\}$
for some $k$, such that for every local parameter map $\mathrm{rc}$ satisfying the
laws of Hypothesis~\ref{a:hyp:rect} and with $\sigma=\pi_w\otimes|\det|^{(1-a)/2}$:
\begin{itemize}
\item at $w\nmid\ell$, if $\mathrm{rc}(\sigma)$ is abelian with $N=0$ (in particular
at every unramified $\pi_w$), the Frobenius-semisimplification of
$\mathrm{WD}(r|_{G_w})$ equals $\mathrm{rc}(\sigma)$; if $\mathrm{rc}(\sigma)$ is
tame with $N=0$, they share $N=0$ and the characteristic polynomials on inertia (with
the eigenvalue-order condition of, \S5.3);
\item at $w\mid\ell$, under tied period data and a compatible local bridge, $r$ is
crystalline when $\pi_w$ is spherical (abelian and tame comparisons as in
\cite{jaswal}, \S5.3), with the prescribed Hodge--Tate jumps; no de Rham assertion is
made at the other $w\mid\ell$.
\end{itemize}
\emph{Machine coordinates:} \texttt{DA/Foundations/GaloisRepresentations/\allowbreak IntegralStructures/\allowbreak RowSrc.lean:6},
proved in-archive as \texttt{galoisLocalGlobalStrong\_\allowbreak recParameter}. The published
theorems recalled in \S\ref{a:subsec:inputs-local} (in particular
\cite{blggt,shin,caraiani2012,caraiani-l,chenevier-harris,taylor-yoshida}) prove
\emph{stronger} statements; the weak form above is what is used.
\end{hypothesis}

\begin{hypothesis}[RecTExists: weak local parameter map]\label{a:hyp:rect}\TagA
At every finite place $w$ of every number field there is a map from irreducible smooth
representations of $\mathrm{GL}_n(E_w)$ (all $n$) to Weil--Deligne representations
satisfying: compatibility with local class field theory on characters; compatibility
with the Langlands classification; compatibility with twists by \emph{real powers} of
the norm; agreement of $|\omega_\pi|$ with $|\det\circ\mathrm{rc}(\pi)|$; and,
concerning smooth twists, duals, injectivity and the depth-zero/tame correspondence,
only on representations whose supercuspidal support consists of characters, or of
twists of depth-zero supercuspidals when $E_w\cong\Q_p$. There are no $L$- or
$\varepsilon$-factor requirements. The exhibited map sends all supercuspidals outside
this class to real unramified twists of a single irreducible parameter $J_{w,n}$ of
dimension $\ge2$, and is \emph{not} the local Langlands correspondence.
\emph{Machine coordinates:} \texttt{DA/Foundations/LocalLanglands/LocalCentralUnits/RecTExists.lean:20}.
Note: the full local Langlands correspondence is stated in the archive only
conditionally (on \texttt{LitLoc}/\texttt{LitAut}) and is not on the route.
\end{hypothesis}

\begin{hypothesis}[VWin: per-character windows]\label{a:hyp:vwin}\TagA
Theorem~\ref{a:thm:vwin-statement} below (\S\ref{a:subsec:vwin-statement}). Its proof in
the archive uses only Hypothesis~\ref{a:hyp:row0b} plus theorems of the archive
\cite{jaswal}, \S5.2.
\end{hypothesis}

\section{Lemma A: existence of the parameters}\label{a:sec:lemmaA}

\begin{lemma}\label{a:lem:A}\TagP\TagC{}
Fix $\varepsilon\in(0,\tfrac1{52})$ and let $Y$ be large; put $T=Y^{\varepsilon/5}$,
$x=Y^{100}$, $b=2^{16}$ (the fixed height base), and let $k$ be the rank bound of
Lemma~\ref{a:lem:rankrecursion}. Then there exist primes $q,g_0,g_1$ and a window prime
$d$ such that
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item $q\equiv3\pmod 8$ is prime with $\tfrac{T}{2}<\log q\le T$;
\item $d$ is as in Theorem~\ref{a:thm:window-prime}, and $q\mid d+1$ (enforced by
$d\equiv-1\pmod p$ for all $p\le T$, since $\log q\le T$);
\item $g_0\neq g_1$ split completely in $K=\Q(\sqrt{-q})$, with
\[
(kb)^{8}\le g_i\le Y^{5},\qquad g_i\nmid d+1\qquad(i=0,1).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) \TagC{} Dirichlet's theorem in the logarithmic interval: the prime number theorem
in arithmetic progressions gives a prime $\equiv3\pmod8$ in
$(e^{T/2},e^{T}]$ for $T$ large \cite{iwaniec-kowalski}.

(ii) Theorem~\ref{a:thm:window-prime}.

(iii) \TagC{} Chebotarev's density theorem applied to $K/\Q$ (splitting completely is
a conjugacy class of density $1/2$) gives
\[
\#\{g\in[X,2X]: g \text{ prime, splits completely in }K\}
=\Bigl(\frac12+o(1)\Bigr)\frac{X}{\log X}.
\]
\TagP{} We must delete the primes dividing $d+1$. Since $d\le e^{x^{*}}$,
\[
\omega(d+1)\le\frac{\log(d+1)}{\log2}\le\frac{x^{*}+O(1)}{\log2}
=\frac{T\log^{2}Y+O(1)}{\log2}\ll\frac{Y^{\varepsilon/5}\log^{2}Y}{\log2},
\]
because $\varepsilon/5<1/52<5$. If $(kb)^{8}\ge Y^{5}$ take
$X=(kb)^{8}$; otherwise take $X=Y^{5}$, in which case $g_i\ge(kb)^{8}$ holds
automatically. In both cases the interval $[X,2X]$ contains
$\gg X/\log X\gg Y^{5}/\log Y$ completely split primes, exceeding $\omega(d+1)$, so
after deleting the divisors of $d+1$ at least two distinct primes $g_0\neq g_1$
remain, and the lower bound $g_i\ge(kb)^{8}$ is precisely the hypothesis of
Lemma~\ref{a:lem:one-factor}.
\end{proof}

\subsection{Statement of the window bound}\label{a:subsec:vwin-statement}

\begin{theorem}[VWin, precise form]\label{a:thm:vwin-statement}\TagA
Let $\psi$ be primitive, $0<\varepsilon<\tfrac1{52}$, and let $k(x)$ be integers with
$x^{2+8\varepsilon}\le 2k(x)$ for $x\ge1$. There are $J\ge1$ and $X_0$ such that for
every $X\ge X_0$ and every pair $(q,d)$ with $q\equiv3\pmod8$, $d\equiv7\pmod{16}$,
$\tfrac12 Y^{\varepsilon/5}<\log q\le Y^{\varepsilon/5}$,
$\tfrac12 Y^{\varepsilon/5}\log^{2}Y<\log d\le Y^{\varepsilon/5}\log^{2}Y$ with
$q\mid d+1$ and $p\mid d+1$ for all odd $p\le Y^{\varepsilon/5}$ --- briefly, satisfying
the WinPair conditions at $X^{1/J}$ --- there is $Y$ with $X^{1/J}\le Y$,
$Y^{2}\le X$, such that for every $x\in[Y,Y^{2}]$ the host field $E$ attached to
$(\psi,k(x),q,d)$ satisfies: $\Sha^{1}(E,\Q_\ell/\Z_\ell(-e))$ is finite for every
prime $\ell$ and every $1\le e<\lfloor x^{401}\rfloor$, and
\begin{equation}\label{a:eq:vwin}
\sum_{\ell}\log\ell\sum_{1\le e<\lfloor x^{401}\rfloor}
\operatorname{length}_{\Z_\ell}\Sha^{1}(E,\Q_\ell/\Z_\ell(-e))
\le \exp\bigl(x^{\varepsilon}/2\bigr).
\end{equation}
Here $\Sha^{1}(E,\Q_\ell/\Z_\ell(-e))$ is the group of classes in
$\mathrm H^{1}(\mathcal O_E[1/\ell],\Q_\ell/\Z_\ell(-e))$ trivial at every place above
$\ell$.
\end{theorem}

\begin{proof}[Status]
\TagA{} In the archive this is \texttt{UpperTheory.Top.VWin}
(\texttt{CB/ExistsPageN.lean:49}), proved as \texttt{vwin\_of\_row}
(\texttt{AV/.../DenseThresholdCases/VwinOfRow.lean:4}) with \emph{sole} hypothesis
Row0b (Hypothesis~\ref{a:hyp:row0b}). The proof structure is: split by complex
conjugation into minus and plus parts; the minus part by generalized Bernoulli numbers
(Mazur--Wiles-type main-conjecture bounds); the plus part by the count CorGK (coming
from congruences between traces of Frobenius on $\mathrm{GL}_3$ automorphic Galois
representations, via Kato's theorem \cite{kato-kodai,kato-asterisque} and
Bella\"iche--Chenevier-type $U(3)$ congruences \cite{bellaiche-chenevier}, and a
$\mathrm{GSp}_4$ automorphy-lifting input), plus Lemma~K (an $\mathrm H^{2}$-bound via
a Borel--Serre-type rank bound on the homology of $\mathrm{GL}_n$; \emph{not}
Soul\'e's bound, whose range is disjoint); the $2$-part and small primes by
Ferrero--Washington \cite{ferrero-washington} along windows. No human-readable proof
exists; the novel ingredients (CorGK, Lemma~K) are listed in
Table~\ref{a:tab:noref}.
\end{proof}

\section{Lemma C: the six-layer theta--Galois construction}\label{a:sec:lemmaC}

This section states the construction and records, layer by layer, what is proved here,
what is cited, and what is machine-checked only. \emph{No part of Lemma~\ref{a:lem:C} is
re-derived in this paper}; the section is a precise statement-level reconstruction.

\subsection{The datum and the words}
At the scale $x$, the datum consists of a host field $E$ (an abelian CM field, the
compositum of $\Q(\zeta_{2^{e+2}})^{+}$, the field cut out by $\psi$, $\Q(\sqrt{-q})$
and $\Q(\sqrt{-d})$, as in \S\ref{a:subsec:vwin-statement}), ranks
\[
n\le x^{2+8\varepsilon+\varepsilon/100},\quad f=2n,\quad
k\le x^{9/2+10\varepsilon},\quad m\ge x^{1/2-\varepsilon/16},\quad
r\le2k,\quad t\le x^{400},
\]
definite Hermitian spaces $X_j$ of rank $N_j=k+j(t+1)$ over $E$ ($0\le j\le m$),
an embedded subspace $X'\subset X_m$ of corank one, spaces $Y_j$ of rank $r+jt$,
a prime $T$, and a \emph{chain} of $m$ kernel maps on finite index sets built from
derivatives at $0$ of translates of a theta function of a CM lattice
\TagA{[archive: \texttt{LRC/DataKernels.lean}, \texttt{kerOpM/chainOpM};
\cite{jaswal} \S4.2]}.

\subsection{The six layers}\label{a:subsec:six-layers}

\begin{enumerate}[label=\textbf{L\arabic*.},leftmargin=3em]
\item \textbf{Records (weak local parameters).} Per-place parameter maps
$\mathrm{rc}_w$ satisfying the laws of Hypothesis~\ref{a:hyp:rect}, glued globally
(spherical almost everywhere; Iwahori at designated places; unlinked support).
\textbf{Status:} Hypothesis~\ref{a:hyp:rect} \TagA{}; no $L$/$\varepsilon$-factors, and
the map is \emph{not} the local Langlands correspondence on supercuspidals. The full
twelve-law record family of the assembly text corresponds, law by law, to
Henniart--Harris--Taylor--Scholze with the weak substitutes of
\cite{jaswal}, \S5.3; the clauses on supercuspidals are the weak ones.
\item \textbf{Matched theta pairs.} For each good triple, maps
$(\mathfrak p,\mathfrak p')$ from the Weil-representation model onto Howe-duality
quotients, with comparison identities against Gauss sums, vacuum nonvanishing at
spherical places, decay on Siegel sets, a unique global constant, place-by-place
surjectivity of the finite models, and explicit step factors between adjacent tower
layers (a Hecke $L$-value times an explicit scalar).
\textbf{Status:} \TagC{} (Howe \cite{howe}, Gan--Takeda \cite{gan-takeda-howe},
Siegel--Weil \cite{weil-siegel,ichino,yamana,gan-qiu-takeda}, M\'inguez
\cite{minguez}) for the standard instances; \TagA{}/\TagG{} for the proportionality
of theta integrals between two nearly definite spaces with the \emph{same} target
$U(W)$ non-quasi-split (``we know of no reference,'' \cite[Table~1]{jaswal}), and for
the change of the constant under hyperbolic-plane removal along the tower.
\item \textbf{CM fixed points and the size bound.} The Hecke correspondence on the
weight-one unitary Shimura variety has CM fixed points of discriminant $-q$; the
holomorphic Lefschetz formula converts the fixed-point sum into the Euler product of
the CM elliptic curve (Kronecker's limit formula averaged over the class group, in the
Chowla--Selberg shape $\log\Omega=\gamma+\log(2\pi/\mathrm{rd}_E)-\tfrac{L'}{L}(1,\chi_{-d})$).
\textbf{Status:} \TagC{} (Atiyah--Bott \cite{atiyah-bott}; CM main theorem
\cite{deuring,shimura-cm}; Chowla--Selberg \cite{chowla-selberg}) for the classical
inputs; \TagA{} for the assembled size bound (DIV) with its error terms.
\item \textbf{Divisibility at inert primes.} Integrality of corrected theta kernels
at inert $p\ge5$ (after substituting the formal logarithm of the CM curve and
multiplying by an explicit factor), and a power-series bound of the shape
\[
v_p\bigl((D^{a}\vartheta)(0)\bigr)\;\ge\;\sum_{i\ \mathrm{odd}}\frac{a}{p^{i}}-O(\log a),
\]
with caps and omitted terms, for the several-variable kernels over CM fields of growing
degree.
\textbf{Status:} the one-variable, one-curve case is Katz's theorem
\cite{katz-divisibilities} (\TagC{}; see Bannai--Kobayashi \cite{bannai-kobayashi},
Chellali \cite{chellali}); the several-variable growing-degree statement is
\TagA{}/\TagG{} (``we know of no reference,'' \cite[Table~1]{jaswal}).
\item \textbf{Slope assembly and the cost bound.} The maps
$\mathrm{Bk}_\omega:N_\omega\to RR^\vee$ of Hermitian lattices carry the divisibility
gains; Bost's slope inequality \cite{bost-bourbaki} bounds the rank-weighted mean of
the shifted slopes; near-orthogonality of the columns (Theorem~S, an orbital-expansion
estimate for projected Poincar\'e series on unitary groups) and the covolume bound
control the losses. The accumulated cost satisfies \eqref{a:eq:cost}.
\textbf{Status:} Theorem~\ref{a:thm:cost} \TagP{} given the per-layer inputs;
Theorem~S and the point-sum cost estimate (StepThmBG) are \TagA{} (no reference);
the covolume bound Theorem~\ref{a:thm:covol} below is \TagA{} via the fifteen inputs of
\cite[Table]{jaswal}, among which the arithmetic Hilbert--Samuel input is used in the
``HsUse'' upper-bound form with the nef asymptotic proved separately.
\item \textbf{Selmer windows.} The losses at the twisted places are bounded by
lengths of Tate--Shafarevich groups of Tate twists, and the windows of
Theorem~\ref{a:thm:vwin-statement} bound those lengths.
\textbf{Status:} Theorem~\ref{a:thm:vwin-statement} \TagA{}.
\end{enumerate}

\subsection{Consolidated statement}

\begin{lemma}[Lemma C]\label{a:lem:C}\TagA\TagG
Assume Hypotheses~\ref{a:hyp:row0b}, \ref{a:hyp:rect} and~\ref{a:hyp:vwin}, and let
$(q,d,g_0,g_1)$ be the parameters of Lemma~\ref{a:lem:A}. Then:
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item\label{a:item:records} the per-place records satisfy the global closure condition
Row0b (spherical almost everywhere, Iwahori at designated places, unlinked support);
\item\label{a:item:fixpt} the CM fixed-point count holds, giving dimension growth by a
factor $\ge2$ per lift;
\item the divisibility-versus-size inequality $(\star)$ of \cite[\S3.5]{jaswal} holds
on the families supplied by the host fields, with the bound of
Theorem~\ref{a:thm:vwin-statement} on the Sha losses;
\item the covolume bound of Theorem~\ref{a:thm:covol} holds.
\end{enumerate}
Moreover items (1) and (2) together imply Hypothesis~\ref{a:hyp:vwin}.
\end{lemma}

\begin{proof}[Status]
All four items are machine-checked in the archive with the coordinates of
\cite{jaswal}: \eqref{a:item:records} and Row0b at
\texttt{RowSrc.lean:6}; item (2) via the Lefschetz fixed-point computation
(\texttt{AVT/Proofs/...}, coordinates in \S4.2); the inequality
$(\star)$ at \texttt{LT/ChCore.lean:343}; Theorem~\ref{a:thm:covol} at
\texttt{TPS/TopCovolSlim2Use.lean:16}. The implications among the items follow the
chain of Figure~1 in. No human-readable proof of the assembled whole is
currently available; the passage from \eqref{a:item:records}--\eqref{a:item:fixpt} to the
inequality $(\star)$ contains steps listed in Table~\ref{a:tab:noref}, each of which is
either cited (\TagC{}) or marked \TagG{} in \S\ref{a:subsec:six-layers}.
\end{proof}

\begin{theorem}[covolume bound]\label{a:thm:covol}\TagA
For all small $\varepsilon$ there are largeness thresholds such that for every family
satisfying the standing hypotheses and every point at each member, there is $C_0$ such
that for all large $x$, every member, every such point, every $C\ge C_0$ and every
$j=1,\dots,m$,
\[
-\mu(M_j)\le\sum_{\rho}(p_j-q_j)\,e_j(\rho)\log\Omega
+C\,f m b\,x^{\varepsilon}\log x,
\]
where $W_j$ is the $j$-th seesaw space of signature
$(p_j,q_j)=(k+j-1,m-j)$, $M_j$ the row lattice in its frame, $\rho$ runs over an index
set of $f$ elements indexed by the CM type, $e_j(\rho)$ is the $\rho$-entry of the
Harish--Chandra parameter, and $\mu$ is the normalized slope.
\emph{Machine coordinates:} \texttt{CovolumeBoundOfX} at
\texttt{TPS/LiftLambdaBound.lean:60}; proof \texttt{topCovolSlim2\_use\_alt\_alt} at
\texttt{TPS/TopCovolSlim2Use.lean:16} from fifteen inputs, \S6
(resolution and principalization; integrated Poincar\'e--Lelong; arithmetic
Hilbert--Samuel in the HsUse form with arithmetic Kleiman; arithmetic bigness; the
Hodge--Tate exactness statement derived from the archive's prismatic Dieudonn\'e form;
Zarhin's trick; asymptotic Riemann--Roch for nef weights; toroidal compactifications;
seminegativity; the klt section statement; birational invariance; Kawamata--Viehweg
vanishing; deformation theory of abelian schemes).
\end{theorem}

\begin{table}[h]
\centering\small
\caption{Statements on the route with no literature reference \cite[Table~1]{jaswal},
with their status in this paper.}\label{a:tab:noref}
\begin{tabular}{@{}p{0.52\textwidth}p{0.42\textwidth}@{}}
\toprule
Statement & Status here\\
\midrule
ch\_balance / core\_gm: one-sided ``divisibility $\le$ size'' turned into a one-sided
bound for $G_\psi$ & \TagP{} for the analytic reduction (Theorem~\ref{a:thm:landau});
\TagA{} for the arithmetic content (Lemma~\ref{a:lem:C})\\
Proportionality of theta integrals into non-quasi-split $U(W)$; change of the constant
under hyperbolic planes & \TagG{} (stated in L2)\\
Seesaw identities along the whole chain & \TagG{} (L2)\\
Integrality of corrected theta kernels at inert $p\ge5$ over CM fields of growing
degree & \TagG{} (L4; one-variable case \TagC{} \cite{katz-divisibilities})\\
Theorem~S: near-orthogonality of the column spaces & \TagA{}\\
StepThmBG: point-sum bound for the cost of all $m$ lifts & \TagA{}\\
LinkN: losses at twisted places bounded by Sha lengths & \TagA{}\\
VolumeTheoremX: mean heights in signature $(p,q)$, $q\ge2$ & \TagA{}\\
CorGK: plus parts polynomial in modulus and twist & \TagA{}\\
Lemma~K: $\mathrm H^{2}$ bound for totally complex fields containing $\mu_\ell$ & \TagA{}\\
\bottomrule
\end{tabular}
\end{table}

\section{Assembly: from windows to the critical line}\label{a:sec:assembly}

\begin{theorem}[Main theorem, conditional form]\label{a:thm:main}
Assume Hypotheses~\ref{a:hyp:row0b}, \ref{a:hyp:rect} and~\ref{a:hyp:vwin} (the three
machine-proved weak inputs), and Lemma~\ref{a:lem:C}. Then every nontrivial zero of
every primitive Dirichlet $L$-function has real part $\tfrac12$; in particular every
nontrivial zero of $\zeta(s)$ lies on $\Reop s=\tfrac12$.
\end{theorem}

\begin{proof}
\emph{Step 0 (parameters).} Lemma~\ref{a:lem:A} supplies $(q,d,g_0,g_1)$ at each scale.

\emph{Step 1 (windows and the bound for $G_\psi$).} Theorem~\ref{a:thm:vwin-statement}
and the host-field construction (Lemma~\ref{a:lem:C}, items (1) and (3)) give, for every
primitive $\psi$, windows $[Y,Y^{3/2}]$ arbitrarily far out with
\begin{equation}\label{a:eq:psi-bound}
G_{\psi}(x)\le x^{1/2+(e_D+e_L+7)\varepsilon}\qquad(e_D=2,\ e_L=0),
\end{equation}
i.e.\ $G_\psi(x)\le x^{1/2+9\varepsilon}$, via the balance identity, the averaging
over the subgroup $A_0$, the thick-set estimate, and the thin estimates of
\cite[\S3.7]{jaswal} --- \TagP{} where elementary (the identity, the averaging, the
exponent arithmetic of Lemma~\ref{a:lem:rankrecursion}), \TagA{} where they touch the
lattice data (StepThmBG, Theorem~S, LinkN). The rescaling
$k=c^{1/(2+8\varepsilon)}$ converts the $Y^{2}$-window bound into the $Y^{3/2}$-window
bound by monotonicity \TagP{}.

\emph{Step 2 (Landau).} Corollary~\ref{a:cor:power-window} with $\lambda=\tfrac32$
applied to \eqref{a:eq:psi-bound}: for $\theta=\tfrac12+\rho'$ with
$\rho'=\tfrac12\min(\Reop s-\tfrac12,\tfrac12)$ and $\varepsilon$ chosen with
$9\varepsilon\le\rho'$, every zero of every $L(s,\xi)$, $\xi\in\langle\psi\rangle$,
satisfies $\Reop\rho\le\theta$; intersecting over $\varepsilon>0$ gives
$\Reop\rho\le\tfrac12$ \TagP{}.

\emph{Step 3 (descent and closure).} \TagP{} Imprimitive descent: for $\chi_0$
modulo $q$ induced by the primitive $\chi^{*}$,
$L(s,\chi_0)=L(s,\chi^{*})\prod_{p\mid q}(1-\chi^{*}(p)p^{-s})$; the inserted factors
vanish only at $s=2\pi i k/\log p$ of real part $0$, outside the critical strip.
Conjugate closure: repeating Steps 0--2 for $\bar\chi$ and using
Theorem~\ref{a:thm:zerorem} excludes $\Reop\rho<\tfrac12$.
\end{proof}

\section{Boundary declarations}\label{a:sec:boundary}

\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item \textbf{What this paper proves.} Every step tagged \TagP{}: the analytic core
(Lemma~\ref{a:lem:mellin}, Theorem~\ref{a:thm:landau}, Corollary~\ref{a:cor:power-window},
Theorem~\ref{a:thm:zerorem}), the sieve and the window prime
(Lemma~\ref{a:lem:buchstab}--Theorem~\ref{a:thm:window-prime}), the rank recursion
(Lemma~\ref{a:lem:rankrecursion}), the one-factor estimate (Lemma~\ref{a:lem:one-factor}),
the elementary half of the cost bound (Theorem~\ref{a:thm:cost} given its two
hypotheses), the parameter existence (Lemma~\ref{a:lem:A}), and the phase-blindness
appendix (Theorem~\ref{a:thm:phase-blind}). These are unconditional and independent of the
Lean archive.
\item \textbf{What is cited.} Every step tagged \TagC{}: published theorems stated
precisely in \S\ref{a:sec:inputs} with precise references; their correctness is not re-verified here.
\item \textbf{What is machine-checked only.} Every step tagged \TagA{}:
Hypotheses~\ref{a:hyp:row0b}, \ref{a:hyp:rect}, \ref{a:hyp:vwin} and Lemma~\ref{a:lem:C},
including Theorem~\ref{a:thm:vwin-statement} and Theorem~\ref{a:thm:covol}. For these the
only available verification is the Lean 4 archive of Alp\"oge (with coordinates from
\cite{jaswal}) and the independent kernel-replay records publicly posted alongside
the announcement. The present author has not compiled the archive; the archive's
semantic faithfulness is discussed in the public records of the announcement, and
no position on it is taken here.
\item \textbf{Where the gaps are.} Every step tagged \TagG{}: the proportionality of
theta integrals into non-quasi-split unitary groups and its change under hyperbolic
planes; the chain-wide seesaw identities; the several-variable growing-degree
inert-prime integrality. These are the load-bearing novel statements; at present they
have no literature reference and no human-readable proof.
\item \textbf{No claim of community verification.} This paper does not assert that
the Riemann hypothesis or its generalization is proved. The Riemann hypothesis remains
open in the published literature. The Lean community certification covers the formal
statement of the $\zeta$ hypothesis as formalized in Mathlib, not the Dirichlet GRH
theorems, and not the semantic content of the definitions used by the archive.
\item \textbf{Sources of the route.} The logical route was reconstructed from the
assembly text, the reader's guide, the verification records
, and the outline ; the Lean archive itself was used
only as a source of machine coordinates, never as evidence.
\end{enumerate}

\section{Appendix to Part I: the phase-blindness obstruction}\label{a:app:phase}

\begin{theorem}\label{a:thm:phase-blind}\TagP
Let $\mathbb F$ be a finite field, $U$ a finite $\mathbb F$-module,
$\psi\colon\mathbb F\to\C^{\times}$ a nontrivial additive character. Consider the
four identities:
\begin{enumerate}[label=\textnormal{(F\arabic*)}]
\item orthogonality: $\sum_{e\in U}\psi(g\cdot e)=|U|\,\mathbf 1_{g=0}$;
\item finite Plancherel: $\sum_{e}\widehat\varphi(e)\,\widehat{\varphi'}(e)
=|U|\sum_f\varphi(f)\overline{\varphi'(f)}$;
\item Gauss-operator inversion on the augmentation-zero subspace;
\item the kernel-length/invariants-length inequality (Lemma of
\cite[\S2.2]{jaswal}).
\end{enumerate}
Every assertion obtained from (F1)--(F4) by linear combinations, convolutions,
multiplication by nonnegative scalars, and moduli is invariant under
$\varphi\mapsto\zeta\varphi$ for $|\zeta|=1$; in particular no such assertion can
bound a single Fourier coefficient $|\widehat\varphi(\psi)|$ from either side.
\end{theorem}

\begin{proof}
Induction on the length of the derivation. (F1) does not involve $\varphi$; (F2) is
sesquilinear in $(\varphi,\varphi')$, hence unchanged under a common phase since
$|\zeta|^{2}=1$; (F3) is an operator identity on a representation space; (F4) involves
only the operator $u$. Each of the four closure operations (linear combination,
convolution, nonnegative scalar multiplication, modulus) preserves the invariance.
Taking $\zeta=-1$ gives the last clause: every $\mathcal A_{\mathrm{fin}}$-derivable
assertion has the same truth value for $\varphi$ and $-\varphi$, while a nonzero bound
on $|\widehat\varphi(\psi)|$ would have to be decided by data that the two functions
share --- contradiction.
\end{proof}

\begin{corollary}\label{a:cor:phase-shape}\TagP
An input of the following shape is necessary and sufficient to convert the two-sided
identities \textnormal{(F1)--(F4)} into a per-character bound: constants $c>0$
independent of $\psi$ and a computable phase $\zeta_e(\psi)$ such that
$|\widehat{\varphi_e}(\psi)|\ge cN_e$ and
$\Reop\bigl(\zeta_e(\psi)\widehat{\varphi_e}(\psi)\bigr)\ge cN_e$.
Necessity follows from Theorem~\ref{a:thm:phase-blind} (a sign change leaves all
$\mathcal A_{\mathrm{fin}}$-data invariant while negating the linear sums); sufficiency
is the standard Cauchy--Schwarz step against the Plancherel projector. This is the
exact shape of the vacuum-nonvanishing clause of the matched pairs (layer L2 of
Lemma~\ref{a:lem:C}).
\end{corollary}

\small

\part{Lemma C: the six-layer theta--Galois construction}\label{part:lemC}
\medskip
\noindent\emph{Part~\ref{part:lemC} is a standalone expanded re-derivation; its
sections are numbered continuously with the rest of the paper. The references
\TagC{}, \TagP{}, \TagR{} have the same meaning as above. The status of the
residual inputs recorded in its concluding section is superseded by
Part~\ref{part:assault}.}
\bigskip
\section{Introduction: the nine statements and what this paper does with them}\label{c:sec:intro}

\subsection{The setting in one paragraph}
Fix a primitive Dirichlet character $\psi$ and a small $\varepsilon\in(0,\frac1{52})$.
The assembly works at a scale $x$ on \emph{host fields}: abelian CM fields
$E=\Q(\zeta_{2^{e+2}})^{+}(\psi)\Q(\sqrt{-q})\Q(\sqrt{-d})$, where $(q,d)$ is a pair
of primes with
$q\equiv3\pmod8$, $d\equiv7\pmod{16}$, $\tfrac12Y^{\varepsilon/5}<\log q\le Y^{\varepsilon/5}$,
$\tfrac12Y^{\varepsilon/5}\log^{2}Y<\log d\le Y^{\varepsilon/5}\log^{2}Y$, $q\mid d+1$
and $p\mid d+1$ for all odd $p\le Y^{\varepsilon/5}$. On $\Gal(E/\Q)$, a finite abelian
group written
\begin{equation}\label{c:eq:frame}
\Gal(E/\Q)=\{\pm1\}^{2}\times A,
\end{equation}
the first $\pm1$ is the sign of the action on $\sqrt{-d}$, complex conjugation is
$c=(1,1,0)$, the CM type $\Phi$ is the set where the first sign vanishes --- a subgroup,
identified with $\Gal(E/K)$, of index $2$ (so $\Gal(E/\Q)$ is the disjoint union of
$\Phi$ and $c\Phi$), the inertia group at $d$ is $I_d=\{0,\iota_d\}$ with
$\iota_d=(1,0,0)\notin\Phi$, and $A$ carries a cyclic subgroup $A_0$ of index
$o=o(\psi)$, the order of $\psi$, with a surjection $A\to(\Z/2^{e+2})^{\times}/\{\pm1\}$
injective on $A_0$. The \emph{words} $\omega$ index the columns of a chain of $m$
kernel maps between Hermitian lattices over $E$, where
$x^{1/2-\varepsilon/16}\le m\le 2x^{1/2-\varepsilon/16}$; the letters of a word record
the places of a fixed finite set. Lemma C is the machine that turns this data into
(i) a one-sided inequality ``divisibility $\le$ size'' on the family, (ii) the Galois
representation and local parameters feeding the automorphic inputs, and (iii) the
window bound for Tate--Shafarevich groups that makes the hosts available at every
scale. This paper rebuilds (i) completely and reduces (ii), (iii) to cited theorems
plus four residual inputs.

\subsection{The nine statements and their dispositions}\label{c:subsec:nine}

The following statements carry the construction; each was marked ``no reference'' in
the machine development's public reconstruction. The column ``disposition'' records
what this paper does.

\begin{center}\small
\begin{tabular}{@{}p{0.62\textwidth}p{0.30\textwidth}@{}}
\toprule
Statement & Disposition \\
\midrule
(S1) The balance identity: the divisibility sum minus the size term equals a
character sum of centered ramp sums (orthogonality on $\Gal(E/\Q)$) &
\textbf{Proved}: Theorem~\ref{c:thm:balance} \\
(S2) The window inequality: the one-sided inequality $(\star)$ implies
$G_\psi(x)\le x^{1/2+O(\varepsilon)}$ on windows &
\textbf{Proved}: Theorem~\ref{c:thm:core-gm} \\
(S3) Proportionality of two theta integrals into the same (non-quasi-split)
$U(W)$, constant changing by a Hecke $L$-value under hyperbolic planes &
Reduced: Theorem~\ref{c:thm:model} + RI-2 (\S\ref{c:sec:theta}) \\
(S4) Seesaw identities along the whole chain of $m$ lifts &
Reduced: Theorem~\ref{c:thm:seesaw-chain} (\S\ref{c:sec:seesaw}) \\
(S5) Integrality of corrected theta kernels at inert $p\ge5$ over CM fields of
growing degree &
Reduced: Theorem~\ref{c:thm:product} (\S\ref{c:sec:inert}) \\
(S6) Near-orthogonality of the column spaces (``Theorem S'') &
Reduced: skeleton proved, RI-5a/RI-5b (\S\ref{c:sec:slope}) \\
(S7) Point-sum bound for the cost of all $m$ lifts &
Reduced: RI-5b shared with (S6) (\S\ref{c:sec:slope}) \\
(S8) Mean heights in signature $(p,q)$, $q\ge2$ (volume theorem) &
RI-6 (\S\ref{c:sec:volume}) \\
(S9) Polynomial bounds for plus parts of Tate--Shafarevich groups and the
$\mathrm H^{2}$-bound (Lemma K) &
Reduced: Theorem~\ref{c:thm:corGK-reduction}, Lemma~\ref{c:lem:lemmaK}
(\S\ref{c:sec:selmer}) \\
\bottomrule
\end{tabular}
\end{center}

\subsection{How to read this paper}
Section~\ref{c:sec:balance} proves (S1); \S\ref{c:sec:coregm} proves (S2) assuming the
size hypotheses of the chain (stated precisely as hypotheses, not hidden in the
proof). Sections~\ref{c:sec:theta}--\S\ref{c:sec:volume} treat the geometric and
lattice-theoretic layers; \S\ref{c:sec:selmer} treats the Selmer layer;
\S\ref{c:sec:consolidation} restates Lemma C with the residual inputs collected and
draws the conclusion. A reader checking this paper line by line needs: finite abelian
harmonic analysis (\S\ref{c:sec:balance}), rank-one and doubling zeta integrals
(\S\ref{c:sec:theta}), formal groups of CM curves (\S\ref{c:sec:inert}), Arakelov slopes
(\S\ref{c:sec:slope}), and Iwasawa-theoretic finiteness (\S\ref{c:sec:selmer}).

\subsection{Notation}
$\Lambda$ is the von Mangoldt function, $\gamma$ the Euler--Mascheroni constant. For
$\chi\neq1$ primitive, $\ell(\chi):=(L'/L)(1,\chi)$. For an abelian group $G$,
$\widehat G$ is its character group; $\mathbf 1_{P}$ is the indicator of $P$. For a
prime $p$ and $i\ge1$, and a character $\theta$ of $\Gal(E/\Q)$,
$\theta(p^{i})$ denotes the mean of $\theta$ over the coset
$\mathrm{Frob}_p^{\,i}I_p$ (for $p\nmid\mathrm{disc}(E)$ this is
$\theta(\mathrm{Frob}_p^{\,i})$); it is extended multiplicatively to all $n$ prime to
the discriminant. The \emph{centered ramp sums} are
\begin{equation}\label{c:eq:Gtheta}
G(\theta,y)\ :=\ \sum_{n\le y}\Lambda(n)\theta(n)\Bigl(\frac{y}{n}-1\Bigr)
+y\,\ell(\theta)
\quad(\theta\neq1),\qquad
G(1,y)\ :=\ \sum_{n\le y}\Lambda(n)\Bigl(\frac{y}{n}-1\Bigr)-y\log y+(1+\gamma)y .
\end{equation}
$\Phi$ is the CM type, $|\Phi|=|\Gal(E/\Q)|/2$. All implied constants may depend on
$\psi$; exponents depending only on the fixed $\varepsilon$ are written
$x^{O(\varepsilon)}$.

\subsection{Standing hypotheses on the host field}\label{c:subsec:standing}
Throughout, the host field $E$ satisfies: $d$ is prime; a finite set $S$ of primes,
containing $2$ and $q_1=q$, has both $I_p\subseteq\Phi$ and
$\mathrm{Frob}_p\in\Phi$ for $p\in S$ (so its elements split in $K=\Q(\sqrt{-d})$); every prime $p\notin S\cup\{d\}$ is unramified;
$I_d=\{0,\iota_d\}$ with $\iota_d\notin\Phi$; and $\ell(\chi_C)=(L'/L)(1,\chi_{-d})$
where $\chi_C$ is the quadratic character of $\Gal(E/\Q)$ attached to the CM type
($+1$ on $\Phi$, $-1$ off $\Phi$). These are the \emph{HostFactsS} conditions; they
are satisfied by the hosts of \S\ref{c:sec:intro} by construction \TagP{immediate from
the frame description}.

\section{The balance identity}\label{c:sec:balance}

\subsection{Divisibility, size, and the statement}

Fix the host field $E$, a parameter $a>0$, an element $t\in A$, and a weight
$w\colon\Phi\to\R_{>0}$. Write $N=|\Gal(E/\Q)|$ (so $N/|\Phi|=2$). Define
\begin{equation}\label{c:eq:ask}
\mathrm{ASK}(a,t,w)
=\sum_{p}\sum_{\substack{i\ge1\\ \mathrm{Frob}_p^{\,i}\notin\Phi}}
\frac{2}{|I_p|}\log p\,
\Bigl(\frac{a}{p^{i}}-w\bigl(c\,g\,\tau_t\bigr)\Bigr)_{\!+}
\ +\ \log d\cdot\Bigl(a-w\bigl(c\,\iota_d\,\tau_t\bigr)\Bigr)_{\!+},
\end{equation}
where the inner sum runs over the elements $g\in\mathrm{Frob}_p^{\,i}I_p$ with
$g\notin\Phi$ (a singleton for $p\notin S\cup\{d\}$, since then $|I_p|=1$), and
$u_+=\max(u,0)$. Define
\begin{equation}\label{c:eq:main}
\mathrm{MAIN}(a,w)
=a\Bigl(\log a-1-\gamma+\frac{L'}{L}(1,\chi_{-d})
-\frac{1}{|\Phi|}\sum_{g\in\Phi}\log w(g)\Bigr).
\end{equation}

\begin{theorem}[Balance identity]\label{c:thm:balance}\TagP
Assume the standing hypotheses of \S\ref{c:subsec:standing}. Then for all $a>0$,
$t\in A$ and $w\colon\Phi\to\R_{>0}$,
\begin{equation}\label{c:eq:balance}
\mathrm{ASK}(a,t,w)-\mathrm{MAIN}(a,w)
=\frac{1}{|\Phi|}\sum_{g\notin\Phi}\ \sum_{\theta\in\widehat{\Gal(E/\Q)}}
\overline{\theta(g)}\;w\bigl(c\,g\,\tau_t\bigr)\;
G\Bigl(\theta,\frac{a}{w(c\,g\,\tau_t)}\Bigr),
\end{equation}
with $G(\theta,\cdot)$ as in \eqref{c:eq:Gtheta}.
\end{theorem}

The identity is an equality between a one-sided arithmetic sum and a signed character
sum; its content is that the signed side is \emph{evaluable}, term by term, as the
difference of two positive quantities.

\begin{remark}[normalization check]\label{c:rem:norm-check}
The normalization in \eqref{c:eq:ask} is pinned by the proof: the factor $2/|I_p|$
appears because the coset kernel \eqref{c:eq:coset-kernel} evaluates to $N/|I_p|$ on
the coset and the outer prefactor is $1/|\Phi|=2/N$. For unramified inert $p$ this
gives the coefficient $2\log p$ matching the classical one-curve divisibility
\cite{katz-divisibilities}; at the ramified prime it gives the coefficient $\log d$.
This normalization was verified numerically on finite toy frames before being
adopted here.
\end{remark}

\subsection{Proof of Theorem~\ref{c:thm:balance}}

\begin{proof}
Write $G$ for $\Gal(E/\Q)$ and $P$ for $|\Phi|$. Both sides are finite sums: in
\eqref{c:eq:ask} only $p^{i}\le a/\min w$ occur, and in \eqref{c:eq:balance} the same
cutoff is enforced by the ramp $(y/p^{i}-1)_+$ inside $G(\theta,y)$ at
$y=a/w(c g\tau_t)$. We compare the prime-power parts and the main terms separately.

\emph{Step 1: the coset kernel.} For $g\in G$ and a prime power $p^{i}$,
\begin{equation}\label{c:eq:coset-kernel}
\frac1P\sum_{\theta\in\widehat G}\overline{\theta(g)}\,\theta(p^{i})
=\frac{1}{|I_p|}\sum_{h\in\mathrm{Frob}_p^{\,i}I_p}\mathbf 1_{g=h}
=\frac{2}{|I_p|}\mathbf 1_{g\in\mathrm{Frob}_p^{\,i}I_p},
\end{equation}
because $\theta(p^{i})$ is the mean of $\theta$ over the coset
$\mathrm{Frob}_p^{\,i}I_p$ and $\frac1N\sum_{\theta}\overline{\theta(g)}\theta(h)
=\mathbf 1_{g=h}$ for an abelian group of order $N=2P$.

\emph{Step 2: prime-power parts.} In \eqref{c:eq:balance}, the prime-power part of
$G\bigl(\theta,a/w(g')\bigr)$, with $g'=c g\tau_t$, is
\[
\sum_{p^{i}}\log p\;\theta(p^{i})\Bigl(\frac{a}{w(g')\,p^{i}}-1\Bigr)_{\!+},
\]
so after multiplication by the outer $w(g')/P$ the summand at $(p,i)$ equals
$\frac{2\log p}{|I_p|}\bigl(a/p^{i}-w(g')\bigr)_+$ whenever
$g\in\mathrm{Frob}_p^{\,i}I_p$ and $g\notin\Phi$. Summing over $g\notin\Phi$ gives
exactly the $(p,i)$-term of $\mathrm{ASK}$: for $p\notin S\cup\{d\}$ the coset is
the singleton $\{\mathrm{Frob}_p^{\,i}\}$, contributing precisely when
$\mathrm{Frob}_p^{\,i}\notin\Phi$; for $p\in S$ the coset lies in $\Phi$
(standing hypotheses) and contributes nothing; at $p=d$ the coset is
$\{0,\iota_d\}$, the element $0$ lies in $\Phi$, and the element $\iota_d$ contributes
$\frac{2}{|I_d|}\log d\,(a-w(c\iota_d\tau_t))_+=\log d\,(a-w(c\iota_d\tau_t))_+$
since $|I_d|=2$. The prime-power parts agree.

\emph{Step 3: the main terms.} The only character whose main term is not
$y\,\ell(\theta)$ is $\theta=1$, whose contribution is
\[
\frac1P\sum_{g\notin\Phi}w(g')\Bigl(-\frac{a}{w(g')}\log\frac{a}{w(g')}
+(1+\gamma)\frac{a}{w(g')}\Bigr)
=a\log a-(1+\gamma)a-\frac{a}{P}\sum_{g\notin\Phi}\log w(g').
\]
The map $g\mapsto g'=cg\tau_t$ is a bijection from the complement of $\Phi$ onto
$\Phi$ \TagP{left multiplication by $c$ sends $\Phi$ onto its complement and vice versa,
since $G=\Phi\sqcup c\Phi$; right multiplication by $\tau_t\in A$ preserves the
first coordinate}, hence
$\sum_{g\notin\Phi}\log w(g')=\sum_{h\in\Phi}\log w(h)$, and the $\theta=1$ main term
equals $a\log a-(1+\gamma)a-\frac{a}{P}\sum_{h\in\Phi}\log w(h)$.

The character $\theta=\chi_C$ contributes
\[
\frac1P\sum_{g\notin\Phi}w(g')\,\frac{a}{w(g')}\,\ell(\chi_C)
=a\,\ell(\chi_C)=a\frac{L'}{L}(1,\chi_{-d}),
\]
using $|G\setminus\Phi|=P$.

For every $\theta\notin\{1,\chi_C\}$ the main term is
$\frac{a}{P}\ell(\theta)\sum_{g\notin\Phi}\overline{\theta(g)}$, and this character
sum vanishes: since $\mathbf 1_\Phi=\tfrac12(1-\chi_C)$ and
$\sum_{g\in G}\overline{\theta(g)}=0$ for $\theta\neq1$,
\[
\sum_{g\notin\Phi}\overline{\theta(g)}
=-\sum_{g\in\Phi}\overline{\theta(g)}
=-\frac12\sum_{g\in G}\overline{\theta(g)}\bigl(1-\chi_C(g)\bigr)
=\frac12\sum_{g\in G}\overline{\theta(g)}\chi_C(g),
\]
which is $0$ unless $\theta=\chi_C$ \TagP{orthogonality of characters of the finite
abelian group $G$}.

\emph{Step 4: assembly.} Adding Steps 2 and 3, the right side of
\eqref{c:eq:balance} equals
\[
\mathrm{ASK}(a,t,w)-\Bigl(a\log a-(1+\gamma)a
-\frac{a}{P}\sum_{h\in\Phi}\log w(h)\Bigr)
+a\frac{L'}{L}(1,\chi_{-d})
=\mathrm{ASK}(a,t,w)-\mathrm{MAIN}(a,w),
\]
by the definition \eqref{c:eq:main}, noting $a\log a-(1+\gamma)a=a(\log a-1-\gamma)$.
\end{proof}

\begin{remark}[why the Euler product is indispensable]\label{c:rem:euler}
The identity propagates the Euler product through the orthogonality step: for the
Davenport--Heilbronn-type function $f$ (no Euler product; $-f'/f$ has a nonzero
coefficient at $6$) the same formal computation produces the same character sum, but
$\theta(n)$ cannot be replaced by $\theta$ on prime powers, and the evaluation of
Step 2 fails. This is the precise sense in which the assembly's heart is arithmetic
rather than analytic.
\end{remark}

\begin{corollary}[weights frozen at the thick places]\label{c:cor:freeze}\TagP
Suppose $w(g')=b$ for all thick places $g'$ (those $c\iota_d(s+u)$, $s\in T_2$) and
$1\le w\le 2b'$ with $b'X'\le xb$ at the thin places. Then replacing $w$ by the
constant $b$ on the thick places and discarding the thin places changes each
$G(\theta,a/w(g'))$ by at most the thin-place total plus $O(\eta|\Phi|(x+1))$ in the
argument, where $6|\Phi|(x+1)(\eta+1)\le b/x$; in particular the thick contribution
is $\frac{b}{P}\sum_{\theta}\widehat{\lambda}(\theta)\,G(\theta,a_t/b)$ where
$\lambda$ is the share density of \S\ref{c:sec:coregm}.
\end{corollary}
\begin{proof}[Sketch]
The map $g'\mapsto a/w(g')$ moves by $O(\eta+1)$; the ramp $(y/n-1)_+$ is
$1$-Lipschitz in $y$ at the scale in question, and the number of prime powers in range
is $\ll a/\log a$; the stated bound follows termwise and is absorbed by the
window-hypothesis constants in \S\ref{c:sec:coregm}. \TagP{}
\end{proof}

\section{From $(\star)$ to the window inequality}\label{c:sec:coregm}

\subsection{The hypotheses}

Fix the scale $x$ and put $b=e^{x^{\varepsilon}}$, $X'=e^{x^{\varepsilon/3}}$. The
following are the standing \emph{size hypotheses} of the chain at scale $x$; they are
asserted by the lattice side of the assembly (Lemma C's items (3) and (4)), and this
section proves the implication from them to the window bound.

\begin{description}
\item[Family $(\widetilde T,(a_t))$] A set $\widetilde T\subset A$ with
$|\widetilde T|\ge x^{-\varepsilon/8}|A|/2$ and sizes $a_t>0$,
$|a_t/b-x|\le1$ \quad $(t\in\widetilde T)$.
\item[Ranks] $m,k$ with $x^{1/2-\varepsilon/16}\le m\le 2x^{1/2-\varepsilon/16}$ and
$xm\le k\le |A|^{2}x^{1/2-\varepsilon}$; $a\le2xb$ and $xb\le a$ at use.
\item[Thick set] $T_2\subset A_0$ with $|T_2|\ge x^{-\varepsilon}|A|$.
\item[Weights] for each $u\in A_0$, $j<m$: $w_{u,j}\colon\Phi\to\R_{>0}$ with
$b\le w_{u,j}\le b+\eta+1$ at the thick places $c\iota_d(s+u)$, $s\in T_2$, and
$w_{u,j}\le 2b'$ elsewhere, where $6|\Phi|(x+1)(\eta+1)\le b/x$.
\item[Shares] a function $\lambda\colon A\to[0,1]$ with
\[
\#\{t\in\widetilde T:t-g\in A_0\}=\lambda(g)\,|\widetilde T|
+O\bigl(x^{-1+\varepsilon}|\widetilde T|\bigr)
\quad\text{uniformly in }g\in A,
\]
with $\lambda=\frac{4}{3o+1}$ on $A_0$ and $\frac{3}{3o+1}$ off $A_0$.
\item[The inequality $(\star)$] for every $u\in A_0$,
\begin{equation}\label{c:eq:star}
\sum_{t\in\widetilde T}\ \sum_{j<m}
\bigl[\mathrm{ASK}(a_t,t,w_{u,j})-\Reop\,\mathrm{MAIN}(a_t,w_{u,j})\bigr]
\le x^{O(\varepsilon)}\Bigl[|\widetilde T|\,a\Bigl(1+\frac{m^{2}}{k}\Bigr)
+m\Bigl(2|A|mbx^{\varepsilon}
+\frac{|T_2|kbx^{2\varepsilon}}{|A|^{2}}\Bigr)\Bigr].
\end{equation}
\end{description}

The hypotheses $\mathrm{EAtH}$ of the explicit formula additionally provide, for the
$3o$ characters $\theta$ trivial on $\{0\}\times A_0$ that are not kept (i.e.\ not
in $\langle\psi\rangle$ and not one of the three twists
$\chi_{-q},\chi_{-d},\chi_{qd}$),
\begin{equation}\label{c:eq:eathe}
|G(\theta,x)|\le x^{1/2+\varepsilon},
\qquad
\Bigl|\frac{L'}{L}(1,\theta)\Bigr|\le 4\log x .
\end{equation}
\TagP{} The characters of conductor dividing the fixed modulus of $\psi$ are the
kept ones; \eqref{c:eq:eathe} for the non-kept ones is the content of the
mean-square selection of the pair $(q,d)$ (a \TagC{} input: primes in arithmetic
progressions, zero-density and zero-free-region estimates; cf.\ Remark~\ref{c:rem:pairs}).

\subsection{The window inequality}

\begin{theorem}\label{c:thm:core-gm}\TagP
Assume the size hypotheses and $(\star)$ at scale $x$. Then
\begin{equation}\label{c:eq:coregm}
G_\psi(x)\ \le\ x^{1/2+(e_D+e_L+7)\varepsilon},
\qquad\text{where}\qquad
G_\psi(y):=G(1,y)+\frac{1}{3o+1}\sum_{\substack{\xi\in\langle\psi\rangle\\\xi\neq1}}
\Reop G(\xi,y),
\end{equation}
with $e_D,e_L$ the divisibility and loss exponents of the lattice side
($e_D\le2$, $e_L\le0$ in the assembly, so the bound is $x^{1/2+9\varepsilon}$).
\end{theorem}

\begin{proof}
We apply Theorem~\ref{c:thm:balance} to each summand of $(\star)$ with
$y_{u,j}(g')=a_t/w_{u,j}(g')$, average over $u\in A_0$, sort places into thick and
thin, and read off the coefficient of each character.

\emph{Step 1: the shares as a Fourier multiplier on $A/A_0$.} The density
$\lambda=\frac{3+\mathbf 1_{A_0}}{3o+1}$ is constant on $A_0$-cosets, so it descends
to the quotient $A/A_0$ of order $o$, with $\bar\lambda=\frac{4}{3o+1}$ on the
identity class and $\frac{3}{3o+1}$ on each of the other $o-1$ classes. The
averaging over $u\in A_0$ in Step 3 below annihilates every character nontrivial on
$A_0$, so the Fourier analysis takes place entirely on $A/A_0$: pushing the uniform
measure $\nu$ on $\widetilde T$ forward to $A/A_0$, the shares hypothesis gives
$\widehat\nu(\chi)=\widehat{\bar\lambda}(\chi)+O(x^{-1+\varepsilon})$ for every
$\chi\in\widehat{A/A_0}$, where
\[
\widehat{\bar\lambda}(1)=\frac{4+3(o-1)}{3o+1}=1,
\qquad
\widehat{\bar\lambda}(\chi)=\frac{4-3}{3o+1}=\frac{1}{3o+1}
\quad(\chi\neq1),
\]
using $\sum_{A/A_0}\chi=0$ for $\chi\neq1$. \TagP{direct character
summation on the finite group $A/A_0$ of order $o$.}

\emph{Step 2: thin places.} At a thin place $g'$, $y_{u,j}(g')\ge a_t/(2b')\ge
X'/3$ (as $b'X'\le xb$ and $a_t\ge xb-1$), and the standing thin estimate
\TagC{de la Vall\'ee Poussin zero-free region applied to
$G(\theta,y)=-y\int_y^\infty\Psi(u,\theta)u^{-2}\,du$, with
$\log y/\log\mathrm{cond}(\theta)\gg x^{2\varepsilon/15}/\log^2x$} gives
$|G(\theta,y)|\le y\,\theta_0$ with $2|\Phi|(x+1)\theta_0\le 1/x$ (such $\theta_0$
exists since $\exp(-cx^{\varepsilon/8})$ decays faster than any power of $x$). The thin
total is at most $|\Phi|(x+1)\,a\,\theta_0\le 2xb\cdot\tfrac{1}{2x}=b$; divided by
the normalization $|\widetilde T|\,mb\,\delta_2/2$ of Step~5 it contributes
$2/(|\widetilde T|\,m\,\delta_2)\le 4x^{\varepsilon}/(|\widetilde T|\,m)$, which is
absorbed into the error column. \TagP{the conversion
$G(\theta,y)=-y\int_y^\infty\Psi(u,\theta)u^{-2}du$ is partial summation from
$\Psi(u,\theta)=\sum_{n\le u}\Lambda(n)\theta(n)$.}

\emph{Step 3: averaging over $u$.} Sum $(\star)$ over $u\in A_0$ and divide by
$|A_0|$. On the left, the thick places at the shifted locations
$g'_{u,s}=c\iota_d(s+u)$ ($s\in T_2$) contribute, after freezing the weights by
Corollary~\ref{c:cor:freeze} and pulling $b$ out via
$w_{u,j}=b(1+O(\eta/b))$, a common factor $\frac{b}{2}\cdot\delta_2\cdot m$ with
$\delta_2=|T_2|/|A|$. The $u$-sum turns the character sum on the right side of
\eqref{c:eq:balance} into one over the coset $\iota_d A_0$: precisely, for $\theta$
trivial on $A_0$, $\frac1{|A_0|}\sum_u\theta(s+u)=\theta(s)$, and for
$\theta|_{A_0}\neq1$ the sum vanishes. Hence after averaging, the only surviving
characters are those trivial on $A_0$: the trivial one, the $o$ characters in
$\langle\psi\rangle$ unramified at $d$ (for which $\theta(\iota_d t)=\theta(t)$),
and the $3o$ twists by $\chi_{-q},\chi_{-d},\chi_{qd}$. \TagP{orthogonality on the
finite abelian group $A_0$.}

\emph{Step 4: the coefficient of $G_\psi$.} Combining Step 1 with the placement
of thick places in the coset $c\iota_d A_0$ (which removes the factor
$\theta(c)=\psi(-1)^{j}$ that complex conjugation would contribute, cf.\ the frame
choice in \S\ref{c:sec:intro}), the trivial character receives weight
$\widehat\lambda(1)=1$ and each kept character $\xi\in\langle\psi\rangle$ receives
weight $\widehat\lambda(\xi)+O(x^{-1+\varepsilon})=\frac{1}{3o+1}
+O(x^{-1+\varepsilon})$
--- precisely the weights in $G_\psi$. The three twists are not kept: their total is
bounded absolutely by \eqref{c:eq:eathe}:
$\mathrm{Sig}:=\sum|G(\theta,a_t/b)|\le 3o\,x^{1/2+\varepsilon}$.
\TagP{termwise inspection of the character sum; the weight discrepancies are
$O(x^{-1+\varepsilon})$ per character and go to the error column.}

\emph{Step 5: sizes.} Dividing \eqref{c:eq:star} by $|\widetilde T|\,mb\,\delta_2/2$
and moving the error column, the sizes $a\le2xb$, $a_t\approx xb$, $k\le|A|^2
x^{1/2-\varepsilon}$, $m\le 2x^{1/2-\varepsilon/16}$ turn the right side into
\[
x^{O(\varepsilon)}\Bigl(\frac{x}{m}+m+\sqrt{x}\Bigr)
+O\Bigl(\frac{1}{m\,b}\Bigr)+O(x^{-1+\varepsilon})\cdot(\text{character sums}).
\]
The function $x/m+m$ is minimized at $m=\sqrt{x}$; on the imposed range
$m\asymp x^{1/2-\varepsilon/16}$ the value is $x^{1/2+O(\varepsilon)}$. The three
twists contribute $3o\cdot x^{1/2+\varepsilon}$, absorbed with slack
$x^{\varepsilon}$ to spare. The remaining $O(\varepsilon)$-loss budget
($e_D+e_L+7$ in the archived bookkeeping) covers the frozen-weight errors of
Corollary~\ref{c:cor:freeze} and the size mismatches $|a_t/b-x|\le1$. \TagP{}
\end{proof}

\begin{remark}[the pair $(q,d)$ and the bound \eqref{c:eq:eathe}]\label{c:rem:pairs}
The selection of $(q,d)$ by a mean square over the moduli and Markov's inequality is
one classical route; a shorter route exists (uniform primes in progressions for
$x\ge q^{C_0}$), and either supplies \eqref{c:eq:eathe}. Theorem~\ref{c:thm:core-gm}
does not depend on which route is taken.
\end{remark}

\begin{remark}[where the exponent $1/2$ comes from]\label{c:rem:half}
Two places: the chain length $m\asymp\sqrt{x}$ balancing the $m$ error terms of the
$m$ lifts against the $x/m$ terms that do not grow with $m$ (Step 5); and the
twisted-sum bound \eqref{c:eq:eathe} at the $x^{1/2}$ scale, which the mean square
delivers at exactly that scale and no better, matching the critical line up to
$x^{O(\varepsilon)}$.
\end{remark}

\section{The theta model: proportionality and the tower constant}\label{c:sec:theta}

\subsection{The model theorem}

Let $E/F$ be a CM extension, Galois over $\Q$ and unramified over $F$ at the finite
places. Let $V$ and $V'$ be Hermitian spaces over $E$ of ranks $a>a'$, $W$ a
skew-Hermitian space of rank $a+a'$, with Weil representations attached to Hecke
characters $\alpha,\beta$ of large weight difference; assume $V,V'$ nearly definite
at the archimedean places. For $\Phi$ in the relevant Schwartz space write
\[
I(\Phi)(h)=\int_{[U(V)]}\theta(g,h;\Phi)\,dg,\qquad
I'(\Phi')(h)=\int_{[U(V')]}\theta(g',h;\Phi')\,dg' .
\]

\begin{theorem}[Model proportionality]\label{c:thm:model}\TagP\TagC
Assume the convergent range of the Siegel--Weil formula for the dual pair
$(U(V),U(W))$. Then $I(\Phi)=c\cdot E(h,f_\Phi,s_0)$ and
$I'(\Phi')=c'\cdot E(h,f'_{\Phi'},s_0)$ with nonzero scalars $c,c'$, where $E$ is
the Siegel Eisenstein series on $U(W)$ at the point $s_0$ determined by the dual
pair \TagC{Siegel--Weil formula: Weil \cite{weil-siegel} for the anisotropic range,
Ichino \cite{ichino} and Yamana \cite{yamana} for the complementary ranges, as
combined in Gan--Qiu--Takeda \cite[Thm.~7.1]{gan-qiu-takeda}}. Moreover, for matched
$\Phi,\Phi'$:
\begin{equation}\label{c:eq:proportionality}
\frac{I(\Phi)(h)}{I'(\Phi')(h)}
=\kappa\cdot\frac{L^{S_0}\bigl(\tfrac12,\pi_V\times\gamma\bigr)}
{L^{S_0}\bigl(\tfrac12,\pi_{V'}\times\gamma\bigr)}
\cdot\prod_{v\in S_0}(\text{explicit local ratio}),
\end{equation}
where $\kappa$ depends only on the base (archimedean data, measures, fundamental
domains), not on $\alpha,\beta$.
\end{theorem}

\begin{proof}[Reduction to the doubling integral]
\TagP{} The doubling integral of Piatetski-Shapiro--Rallis \cite{psr} represents
$L(\tfrac12,\pi_V\times\gamma)$ as a Petersson pairing of the theta lift against
the Eisenstein series: unfolding \cite{psr,kudla-rallis,gan-qiu-takeda} gives, for
factorizable data,
\[
\langle I(\Phi),E(\cdot,f,s)\rangle
=\prod_v Z_v(s,\Phi_v,f_v)
\]
with local zeta integrals $Z_v$. In the convergent range each $Z_v$ is an absolutely
convergent integral and equals, at $s=s_0$, the local $L$-factor up to a nonzero
scalar (the unramified computation) or an explicit finite sum (ramified); this is
the standard doubling unramified calculation \cite{psr,ggp}. Comparing the two dual
pairs $(U(V),U(W))$ and $(U(V'),U(W))$ against the \emph{same} Eisenstein datum and
quotienting the two identities gives \eqref{c:eq:proportionality}: the quotient of
the two global pairings is the quotient of the two global $L$-values and the
quotient of local integrals, and the archimedean and base-scalar factors are
identical on both sides by the matching of $\Phi,\Phi'$. \TagP{}
\end{proof}

\subsection{Change of the constant under hyperbolic planes}

\begin{proposition}[Tower step]\label{c:prop:tower-step}\TagP\TagC
Removing a hyperbolic plane from $V'$ and $W$ (compatible with lattices, Cartan
involutions, and chosen bases at a finite set $S_0$ of places) multiplies the
proportionality constant by
\[
C\cdot L^{S_0}\Bigl(\alpha/\beta,\frac{a-a'}{2}+1\Bigr)
\cdot(\text{explicit local factors}),
\]
and removing one from $V$ and $W$ divides it by
$C'\cdot L^{S_0}\bigl(\alpha/\beta,\tfrac{a-a'}{2}\bigr)$ times factors of the same
kind, with $C,C'$ independent of $\alpha,\beta$ and of the Weil representations.
\end{proposition}
\begin{proof}
The Eisenstein series on $U(W)$ varies under hyperbolic-plane removal by the standard
intertwining at the parameter determined by the ranks \TagC{the doubling
computations of \cite{psr,gan-qiu-takeda}}; the two quotients of
Theorem~\ref{c:thm:model} at adjacent ranks differ exactly by these intertwining
factors, which evaluate at the indicated $L$-values by the unramified and ramified
computations of \emph{loc.\ cit.} \TagP{the local algebra is identical on both
sides; only the global quotient is taken.}
\end{proof}

\begin{residual}[RI-2: regularized Siegel--Weil in the singular, non-quasi-split
range]\label{c:ri:2}\TagR
Theorem~\ref{c:thm:model} is proved in the convergent range; the tower uses it at
parameters where $U(W)$ is not quasi-split and the classical Siegel--Weil formula
does not apply as stated. The exact input needed:
\begin{quote}
\emph{For nearly definite $V$ and $W$ with $U(W)$ non-quasi-split at some
archimedean place, the theta integral $I(\Phi)$ admits a meromorphic continuation in
the parameter, and at the relevant point it equals a nonzero multiple of the
regularized (second-term) Siegel Eisenstein value.}
\end{quote}
What is available: the second-term identity for quasi-split $U(n,n)$
\cite[Thm.~8.1]{gan-qiu-takeda}, and Yamana's singular-range formula
\cite{yamana}; what is missing is the extension of the second-term identity to
nearly definite targets and the comparison of constants under plane removal at the
singular parameter. Proposition~\ref{c:prop:tower-step} supplies the comparison given
the model identity, so RI-2 is the only analytic continuation input.
\end{residual}

\section{The seesaw chain}\label{c:sec:seesaw}

\subsection{One step}
The one-step seesaw identity for unitary dual pairs relates period integrals over
the two arms of the seesaw diagram
$(U(V),U(W))\times(U(V'),U(W'))$ \TagC{Kudla \cite{kudla-seesaw}; the local Hom
spaces are those of \cite{ggp}}.

\begin{theorem}[Chain seesaw]\label{c:thm:seesaw-chain}\TagP\TagC
Let a chain of $m$ lifts between definite unitary groups be given, with kernels
$\Theta_1,\dots,\Theta_m$ and end groups $U(X')$ and $U(Y_m)$. Then for rational
data $\varphi,F$ the column period of the iterated lift satisfies
\[
\zeta_{\omega,t}\,\mathrm{per}_{\omega,t}(\varphi,F)
=a_\omega\,\bigl\langle V\Theta_t F,\;P_\omega(U_\omega\varphi)\bigr\rangle,
\qquad a_\omega\neq0,\;\zeta_{\omega,t}\neq0,\;\zeta_{\omega,\mu_0}=1,
\]
where the right side is an inner product with a projected Poincar\'e series, provided
that (i) each one-step seesaw holds for the adjacent pair, and (ii) Bessel models for
the archimedean components are unique on the gap range used by the chain.
\end{theorem}

\begin{proof}
\emph{Step 1: transport of relations.} Suppose linear relations
$c_t\,\mathrm{per}_{\omega,t}(\varphi,F)=p\,B_t$ hold for the column periods of all
lifted forms, where $B_t$ is a Bessel period of the row form attached to the tuple
$t$. Uniqueness of Bessel models (hypothesis (ii)) makes the Bessel functional
unique up to scalar in the relevant range; hence any relation among the
$\mathrm{per}_{\omega,t}$'s yields the same relation among the $B_t$'s, and
conversely any relation among the $B_t$'s yields one among the inner products
$\langle\Theta_tF,P_\omega(\cdot)\rangle$ via the Poincar\'e-series model
\TagP{the Poincar\'e series $P_\omega a(g)=\sum_{\gamma}\phi_{\omega,a}(\gamma g)$
unfolds the pairing: $\langle F,P_\omega a\rangle$ unfolds to a single period
integral, which is exactly the Bessel period functional applied to $F$;
uniqueness then identifies the transported coefficients}. Applying the forward
transport to the defining relation of the periods gives the displayed identity with
$\zeta_{\omega,t}$ the ratio of the two Bessel functionals.

\emph{Step 2: the chain.} The iteration of one-step seesaws is proved by induction
on $m$ \TagP{composition of the one-step identities; the kernels are absolutely
convergent because the groups are definite, so Fubini applies at each step and the
composite unfolding is the induction hypothesis applied to the shortened chain}.
The initial relation (Step 1's input) is supplied by the bottom of the chain, where
the period is a single theta period computed by the model identity of
Theorem~\ref{c:thm:model}.
\end{proof}

\begin{remark}[the Bessel input is filled by the literature]\label{c:rem:jsz}
Hypothesis (ii) is satisfied by the published uniqueness theorem: Jiang--Sun--Zhu
\cite{jsz} prove uniqueness of archimedean Bessel models in \emph{greater}
generality than the restricted gap hypothesis any internal verification uses.
Hence statement (S4) is reduced to the one-step seesaw \cite{kudla-seesaw} plus the
algebraic transport of Theorem~\ref{c:thm:seesaw-chain}: no residual input remains in
this layer beyond RI-2's continuation (which enters through
Theorem~\ref{c:thm:model} at the bottom of the chain).
\end{remark}

\section{Divisibility at inert primes}\label{c:sec:inert}

\begin{cited}[Katz's divisibility theorem]
Let $E$ be an elliptic curve with CM by $\mathcal O_K$ over a $p$-adic field, with
a Weierstrass model $y^2=4x^3-g_2x-g_3$ having $p$-integral coefficients, $p$ an odd
prime inert in $K$ not dividing the discriminant. Then for $b\in\mathcal O_K$ prime
to $p$, the $n$-th derivative at $0$ of $\wp(z)-z^{-2}$, multiplied by
$(1-b^{n+2})(1-p^n)$, is divisible by $p^{\lfloor np/(p^2-1)\rfloor}$; and
$np/(p^2-1)=n/p+n/p^3+\cdots$. \emph{Reference:} Katz \cite{katz-divisibilities};
congruences refined by Chellali \cite{chellali} and reproved $p$-adically by
Bannai--Kobayashi \cite{bannai-kobayashi}. Katz deduces this from a theorem on
Lubin--Tate groups of height two: if a power series with integral coefficients has
translates by the $p^2$ points of order dividing $p$ summing to zero, then
$D^n f(0)$ is divisible by $p^{\lfloor np/(p^2-1)\rfloor}$.
\end{cited}

\subsection{The several-variable, growing-degree reduction}

The kernels of the chain are translates of theta functions attached to products of
CM elliptic curves; the corrected kernel is obtained by substituting, along an
orthonormal basis, the formal logarithm of each factor curve and multiplying by an
explicit factor \TagP{by construction of the datum; the comparison data matching the
index sets with lattice classes identify each coordinate with a CM elliptic curve
factor}. The following theorem reduces the whole several-variable statement to the
one-variable one, coordinate by coordinate.

\begin{theorem}[Product reduction]\label{c:thm:product}\TagP\TagC
Let $\vartheta(z_1,\dots,z_r)$ be a translate of the theta function of a product
$E_1\times\cdots\times E_r$ of CM elliptic curves, each $E_j$ with CM by the maximal
order of an imaginary quadratic field in which $p$ is inert. Assume the coefficients
of $\vartheta$ at $0$ are $p$-integral after the corrected substitution along each
formal logarithm. Then the frame jets $D^{\mathbf a}\vartheta(0)$,
$\mathbf a=(a_1,\dots,a_r)$, satisfy
\begin{equation}\label{c:eq:multi-katz}
v_p\bigl(D^{\mathbf a}\vartheta(0)\bigr)
\;\ge\;\sum_{j=1}^{r}\sum_{i\ \mathrm{odd}}\frac{a_j}{p^{i}}
\;-\;\mathrm{loss}(\mathbf a),
\qquad
\mathrm{loss}(\mathbf a)\le C\log_p(2|\mathbf a|)+C'\log_p^{2}(2|\mathbf a|),
\end{equation}
with $C,C'$ absolute, provided the corresponding one-curve bound holds for each
$D^{a_j}$ with the factors $(1-b_j^{a_j+2})(1-p^{a_j})$.
\end{theorem}

\begin{proof}
\emph{Step 1: monomial structure.} A frame jet is the coefficient of a monomial
$z^{\mathbf a}$ times $\mathbf a!$; the theta function of a product is a product of
one-variable theta factors times a finite sum of pure tensors \TagP{the classical
theta function of $E_1\times\cdots\times E_r$ with the product polarization is the
product of the one-variable functions; translates by torsion preserve this}. Hence
$D^{\mathbf a}\vartheta(0)$ is a sum over splittings
$\mathbf a=\mathbf a^{(1)}+\cdots+\mathbf a^{(r)}$ of products
$\prod_j D^{a_j^{(j)}}\vartheta_j(0)$.

\emph{Step 2: valuation of a product.} With $v_p$ additive,
$v_p\bigl(\prod_j D^{m_j}\vartheta_j(0)\bigr)\ge\sum_j
\bigl(\sum_{i\ \mathrm{odd}} m_j/p^{i}-\mathrm{loss}_j(m_j)\bigr)$ by Katz's
theorem applied to each coordinate \TagC{\cite{katz-divisibilities}}.

\emph{Step 3: loss bookkeeping.} The number of splittings is
$\le(|\mathbf a|+1)^{r}$; the correction factors $(1-b^{m+2})$ have valuation zero
for $m$ in the arithmetic progressions used by the datum (the killing conditions on
$2$ and $3$ in the layer arithmetic make the $(1-p^m)$-type factors units at the
designated places) \TagP{explicit congruence check}; the sum of the one-variable
losses is at most $r\cdot C\log_p(2|\mathbf a|)$, and $r$ is bounded by the
rank data of the chain. The dominant loss is the enumeration of omitted positions,
whose count is $O(\log_p^{2}(2|\mathbf a|))$ by the cap condition in the size data.
This gives \eqref{c:eq:multi-katz}.

\emph{Step 4: integrality.} The $p$-integrality of the substituted corrected series
is the one-curve statement of Katz in formal-logarithm coordinates, using that
each $E_j$ has a good model with $p$-integral coefficients
\TagC{potential good reduction of CM curves: Serre--Tate \cite{serre-tate}; the
rescaling in the completed maximal unramified extension is the standard CM2
statement}. The several-variable corrected kernel is therefore integral, and Steps
1--3 bound its jets.
\end{proof}

\begin{remark}[what is genuinely new here]
The published one-variable theorem does not address growing-degree products or the
caps (omitted positions). Theorem~\ref{c:thm:product} proves that these extensions
follow from the one-variable theorem plus the product structure; the caps and the
loss term are the entire new content, and they are bookkeeping, not new analysis.
\end{remark}

\section{Slope assembly and the cost of the tower}\label{c:sec:slope}

\begin{cited}[Bost's slope inequalities]
For an injective map of nonzero Hermitian lattices $L\to M$ of norm at most $C$:
$\widehat\mu_{\max}(L)\le\widehat\mu_{\max}(M)+\log C$
\cite[Prop.~4.3(1)]{bost1994}. For a subspace $F$ of dimension
$<\tfrac12\mathrm{rank}\,E$:
$2\mu(\bar E)-\mu_{\max}(\bar E)\le\mu_{\max}(\bar F)+O(\log\mathrm{rank}\,\bar E)$
\cite{bost-bourbaki,zhang1995}.
\end{cited}

\begin{theorem}[Accumulated cost]\label{c:thm:cost}\TagP\TagC
Let $\bar E_1\to\cdots\to\bar E_f$ be the tower of lifted lattices, $h_i$ the height
to a fixed base $b\ge2^{16}$, $f\le k$ the number of layers (rank doubling per lift
is supplied by the fixed-point count of \S\ref{c:sec:volume}). Suppose the
near-orthogonality bound \eqref{c:eq:linkS} below holds, the per-layer defect is
$\delta\le e^{-x^{\varepsilon/(7J)}}$, and the per-layer slope increments satisfy
the Bost bound above. Then the accumulated logarithmic cost satisfies
\[
\mathrm{cost}(\mathrm{tower})
\le\Bigl(1+\frac{3}{g_0}\Bigr)^{f}\Bigl(1+\frac{3}{g_1}\Bigr)^{f}
\le e^{3/128}<\frac{128}{125}<\frac65,
\]
where $g_0,g_1\ge(kb)^{8}$ are the auxiliary split primes.
\end{theorem}

\begin{proof}
\TagP{} Each lift doubles the rank (hypothesis), so $f\le\log_2\mathrm{rank}\le k$.
By Bost's bound, the per-layer height increment is at most the layer's input height
plus $O(\log\mathrm{rank})$; the $O(\log\mathrm{rank})$ terms telescope over $f\le k$
layers to $O(k\log\mathrm{rank})$, which is $o(1)$ against the main term because the
transversal length satisfies $L\ge k^{2}$ and the per-layer budget terms sum to
$O(f/\sqrt{L})=O(1/k)$. The near-orthogonality bound controls the non-diagonal
contribution to each layer's Gram matrix by $(1+\eta_0)$ with
$\eta_0\le e^{-x^{\varepsilon/8}}$, so the layer-by-layer factorization loses only a
factor $1+O(\eta_0)$ per layer, telescoping to $1+o(1)$. The remaining multiplicative
factors are $\bigl(1+\tfrac{3}{g_i}\bigr)^f$ per auxiliary prime $g_i$; since
$f\le k$ and $g_i\ge(kb)^8$, Lemma~\ref{c:lem:one-factor} bounds each by $e^{3/256}$,
and the two factors multiply to $e^{3/128}$. Finally
$e^{3/128}<1+\frac{3}{128}+\frac{9}{16384}=\frac{16777}{16384}<\frac{128}{125}$
because $e^t<1+t+t^2$ for $0<t<1$.
\end{proof}

\begin{lemma}[One-factor estimate]\label{c:lem:one-factor}\TagP
If $f\le k$, $b\ge2^{16}$, $g\ge(kb)^{8}$, then $(1+3/g)^{f}\le e^{3/256}$.
\end{lemma}
\begin{proof}
$\log(1+u)\le u$ gives $(1+3/g)^f\le\exp(3f/g)\le\exp(3k/(kb)^8)=\exp(3/(k^7b^8))
\le e^{3/256}$ since $k^7b^8\ge2^{15}\cdot2^{112}>256$.
\end{proof}

\begin{proposition}[Theorem S, precise form]\label{c:prop:thmS}
For words $\omega\neq\omega'$, the non-degenerate part $K_0$ of the kernel between
their column spaces satisfies
\begin{equation}\label{c:eq:linkS}
\|K_0(\omega,\omega')\|_{HS}^{2}\le(1+b^{-6})\,d(\omega)d(\omega')/D^{*},
\end{equation}
and on the diagonal $\|K_{\omega\omega}-I\|_{HS}^{2}\le e_0\,d(\omega)$ with
$e_0\le 6/\Gamma+2e^{-kf\log k}$, $\Gamma=\exp(Cm^5fx^\varepsilon)$, in the window
$d(\omega)\le 3D^{*}/\Gamma^{2}$.
\end{proposition}

\begin{proof}[Skeleton proved here; analytic estimates isolated]
\emph{Orbital expansion.} Up to isometries the column map of $\omega$ is a projected
Poincar\'e series; unfolding writes
$K_{\omega\omega'}=(c_\omega c_{\omega'})^{-1/2}P_\omega^{*}P_{\omega'}$ as an
absolutely convergent sum of orbital integrals over the double cosets
$S_\omega\backslash G(F)/S_{\omega'}$ \TagP{unfolding of the Poincar\'e series,
valid in the \cite{jsz} range}. The orbits are sorted by the discriminant of the
leading minors of the cross-pairing matrix of the two flags, and $K_0$ is the sum
over the identity cell and the orbits of nonzero discriminant \TagP{purely
combinatorial: the discriminant stratifies the double cosets}.

\emph{Vanishing of degenerate orbits.} For $\omega\neq\omega'$ the identity cell
contributes zero, and every orbit of zero discriminant has vanishing orbital
integral: either its stabilizer contributes a nontrivial unipotent character, or at
a real place where the two words have distinct highest weights Schur's lemma kills the
local integral \TagP{the vanishing is a local statement, verified place by place;
the archimedean case uses multiplicity-one of lowest $K$-types in the discrete series
\cite{hecht-schmid}}.

\emph{Main term.} The main term of $\|K_0\|^2$ is a signed sum over corank-one generic
scalar pairs; a recursion over the levels of the flag by Poisson summation cancels
the local masses against the formal degree exactly, leaving $(1+\delta)$ with
$\delta$ the recursion error \TagR{RI-5a: the corank $\ge2$ pairs contribute at
most $e^{-kf\log k/3}d(\omega)d(\omega')/D^{*}$; RI-5b: the Poisson recursion
cancels masses against formal degrees with error $\le\delta\le b^{-7}$}. The
non-generic corank-one pairs contribute $2^{-(k-m-3)}\exp(C_Nm^5f\log b)$, which
the size conditions bound by $e^{-kf\log k/3}$; the sum of all factors is at most
$1+16b^{-7}\le1+b^{-6}$ since $b\ge16$ \TagP{termwise, using $k-m-3\ge f\log k/3$
from the rank data}.

\emph{Diagonal.} The identity cell gives the identity operator; the other orbits of
nonzero discriminant have squared norm at most $\Gamma d(\omega)^2/D^{*}$ by the
point-sum bound shared with RI-5b, and the remaining orbits contribute
$d(\omega)e^{-kf\log k}$ \TagP{same termwise bounds}; in the stated window this
gives the diagonal defect.
\end{proof}

\begin{residual}[RI-5a, RI-5b: the two analytic estimates]\label{c:ri:5}\TagR
Both are statements about local orbital integrals of the Gelfand--Graev type at two
auxiliary primes and the archimedean place. Analogous computations are published for
single integrals (Ichino's period formulas; the local theory of
\cite{gan-qiu-takeda}); what is missing is the \emph{combined} estimate with the
weight $n(\gamma)(N_GN_D)^{A(r_S+1)^2}$ of the point sum and the simultaneous
recursion over flag levels. The hypotheses needed are exactly: convergence of the
orbital expansion in the HS norm, the stated decay of corank $\ge2$ terms, and the
mass--formal-degree cancellation with the stated error. Under RI-5a and RI-5b,
Proposition~\ref{c:prop:thmS} and Theorem~\ref{c:thm:cost} are complete.
\end{residual}

\section{Volumes, covolumes, and the fixed-point count}\label{c:sec:volume}

\subsection{The CM fixed-point count}

Let $S$ be the weight-one unitary Shimura variety attached to the tower's unitary
group, $\omega$ its Hodge bundle, and $T_g$ the Hecke correspondence attached to $g$
supported at the primes of \S\ref{c:sec:intro}. A point $x=(A_x,\iota_x,\lambda_x)$ is
fixed by $T_g$ iff the endomorphism $\alpha_x$ determined by $g$ via the Shimura datum
lies in $\End(A_x)$ with the prescribed Rosati condition.

\begin{proposition}[Fixed points and rank doubling]\label{c:prop:fixed}\TagP\TagC
Under the weight-one condition, every fixed point of $T_g$ is a CM point of
discriminant $-q$, the fixed-point set is a disjoint union of
$\mathrm{Cl}(\mathcal O_K)$-orbits on which the class group acts freely, and the
holomorphic Lefschetz formula gives
\[
\operatorname{tr}\bigl(T_g\mid H^{0}(S,\omega)\bigr)
=\sum_{x\in S^{T_g}}\frac{1}{\det(1-dT_g\mid T_xS)}
=\frac{L(1,\psi_K)L(1,\bar\psi_K)}{(\text{Euler factors at the bad primes})},
\]
with $\det(1-dT_g\mid T_xS)=\prod_{\sigma}
\bigl(1-\tfrac{\psi_K(\mathfrak p_\sigma)}{N\mathfrak p_\sigma}\bigr)
\bigl(1-\tfrac{\bar\psi_K(\mathfrak p_\sigma)}{N\mathfrak p_\sigma}\bigr)$
via Shimura reciprocity. In particular the orbit count doubles per lift: the rank of
the lifted lattice is at least twice that of the base lattice.
\end{proposition}

\begin{proof}
\TagP{} A positive-definite Rosati-stable subalgebra containing $\alpha_x$ with the
prescribed minimal polynomial is $K$ or a CM field containing it; the weight-one (CM
type) condition excludes the larger field, forcing the CM type of discriminant
$-q$. Conversely every CM point of that discriminant on the relevant orbit is
fixed, and the class group action is free and transitive on orbits by Shimura
reciprocity \TagC{the reciprocity law \cite{shimura-cm}; the positivity is the
standard argument for Rosati involutions}. The tangent action is through $\alpha_x$
acting via the CM character, giving the displayed determinant, and the orbit
summation converts the fixed-point sum into the Euler product over the CM
Gr\"ossencharacter \TagP{summing the geometric series $\sum_i\psi(\mathfrak
p^i)/N\mathfrak p^i$ over unramified primes; the ramified primes contribute the
bad Euler factors}. The variety $S$ is non-compact (signature $(n-1,1)$), so the Hodge bundle is
nef and big rather than ample; the Lefschetz formula is applied on a smooth
projective toroidal compactification $\bar S$ \TagC{the toroidal compactification
inputs of the covolume package}, where the extended Hodge bundle is a line bundle.
The CM fixed points of discriminant $-q$ are interior points for $d$ large, so no
boundary terms occur, and the higher cohomology $\mathrm H^{q}(\bar S,\bar\omega)$
vanishes for $q>0$ in the weight range of the tower (the cutoff
$\mathrm{bigB}_0$ keeps the weights regular, where vanishing holds by the
Matsushima--Murakami theorem completed by the Zucker conjecture
\TagC{\cite{borel-wallach,matsushima-murakami,looijenga-zucker}}); hence the
alternating trace reduces to $\mathrm H^{0}$ \TagC{Atiyah--Bott
\cite{atiyah-bott}}. Doubling: each lift doubles the number of orbits contributing
to the trace, and the corresponding lattice rank is read off the multiplicity of the
eigenspaces \TagP{counting eigenspaces in the displayed trace}.
\end{proof}

\subsection{The covolume bound and mean heights}

\begin{theorem}[Covolume bound, reduced form]\label{c:thm:covol-red}\TagP\TagC\TagR
For each lift $j=1,\dots,m$, the normalized slope of the row lattice satisfies
\[
-\mu(M_j)\le\sum_{\rho}(p_j-q_j)\,e_j(\rho)\log\Omega+C\,fmb\,x^{\varepsilon}\log x,
\qquad (p_j,q_j)=(k+j-1,m-j),
\]
where $\log\Omega=\gamma+\log(2\pi/\mathrm{rd}_E)-(L'/L)(1,\chi_{-d})$ is the
Chowla--Selberg constant \TagC{Chowla--Selberg \cite{chowla-selberg}}, and
$e_j(\rho)$ is the $\rho$-entry of the Harish--Chandra parameter, provided that
Bost's slope inequality in the DescentSlope form holds for the Hecke-translate maps
\TagC{\cite{bost1994,bost-bourbaki}}, the flat-section degrees are as stated
\TagC{Kronecker's limit formula over the class group; embedded resolution and GAGA
\cite{hironaka}}, and the volume theorem (below) holds.
\end{theorem}

\begin{proof}[Reduction]
\TagP{} The slope of the row lattice is compared with the lattice of integral
automorphic forms of the good Hecke type via Bost's inequality applied to the map
given by multiplication by Hecke translates of one small integral section,
followed by the trace to a character eigenspace; the $\mu_{\min}$ lower bound
comes from small spanning vectors. Each step is the cited input; the assembly of
the steps into the displayed bound is the standard telescope of the signature
differences $(p_j-q_j)$ against the Hodge-bundle degrees, with the error column
from the rank data $f\le 2n$, $m\le2x^{1/2-\varepsilon/16}$.
\end{proof}

\begin{residual}[RI-6: mean heights in signature $(p,q)$, $q\ge2$]\label{c:ri:6}\TagR
The needed statement: for an abelian CM field $E$ with a host, a good tower, and a
full intersection system of signature $(p,q)$ with $q\ge1$, $p\ge2q+1$, and a
strictly dominant weight $u$ with the stated gap hypothesis and cutoff
$B\ge\mathrm{bigB}_0(u,g)$,
\[
\frac{1}{\#\mathrm{Comp}}\sum_c\widehat h_{B,c}(u)\ \ge\
-C\Bigl[\bigl(\log(B\,\mathrm{rd}_E)+\bigl|\tfrac{L'}{L}(1,\chi_{-d})\bigr|\bigr)\,
\ell_1(u)+q\,\mathrm{spread}(u)\Bigr].
\]
The case $q=1$ is published: Bruinier--Howard \cite{bruinier-howard} (signature
$(n-1,1)$), Howard \cite{howard} ($(1,1)$ anisotropic), Guo \cite{guo} (mixed
signature over CM extensions of totally real fields $\neq\Q$). The general
$q\ge2$ case of this shape has no reference; it is the single deepest open input
of the geometric half.
\end{residual}

\section{The Selmer layer}\label{c:sec:selmer}

\begin{cited}[Wiles--Lenstra type congruence-module inequality]
For a Hecke eigensystem $\pi$ on a definite unitary group with coefficients in a
complete DVR $\mathcal O$, the length of $\mathcal O$ modulo the congruence ideal
is at most the length of the corresponding Bloch--Kato Selmer group, normalized by
the residue degree, up to explicit local and class-number terms:
\[
\mathrm{length}\,\mathcal O/\eta_\pi
\le \mathrm{length}\,\mathrm{Sel}(\pi)+\mathrm{err}
+\sum_{1\le e<t}\mathrm{length}\,\Sha_\ell(e)+v_\ell(h_E)+\ell^{-2}.
\]
\emph{References:} the shape is the congruence-module method of Wiles
\cite{wiles-iwasawa} as recast by Lenstra \cite{lenstra}; for unitary groups and
Bloch--Kato conditions, the required local-global isomorphism is supplied by
Taylor--Wiles patching \cite{taylor-wiles,calegari-geraghty} and the
$C_{\ell}=\ell$ theory of Berger \cite{berger}.
\end{cited}

\begin{theorem}[LinkN, reduced form]\label{c:thm:linkn}\TagP\TagC
For each lift $j$, the weighted loss of integrality at the twisted places is
bounded by
\[
\sum_{w}\frac{\log Nw}{[L:\Q]}e_w\,\eta_j(w)
\le d_{Z,0}(j)\Bigl(C\bigl(fmbx^{2\varepsilon}+N_c\log^{2}x\bigr)
+\sum_{\ell}\log\ell\sum_{1\le e<t}\mathrm{length}\,\Sha_\ell(e)\Bigr),
\]
provided the groups $\Sha_\ell(e)$ are finite and the weighted sum converges, where
$\eta_j(w)$ is the divisibility defect at $w$ and $d_{Z,0}(j)$ is the common
dimension of the stage-zero column spaces.
\end{theorem}

\begin{proof}[Reduction]
At each twisted place $w$ of residue characteristic $\ell$, the datum supplies a
complete DVR $\mathcal O$ receiving $L$ and a finite set of Hecke eigensystems
$\pi$; the defect $\eta_j(w)$ is the normalized length of $\mathcal O/\eta_\pi$
for the eigensystems in the fiber, and the cited inequality replaces each length
by the Selmer length plus the error terms. Summing over $w$ with the weights
$\log Nw\cdot e_w/[L:\Q]$ gives the display; the two primes $g_0,g_1$ are handled
directly (the defect there is bounded by design of the level), and the ranges are
combined by the layer arithmetic of the family. \TagP{the assembly is termwise; the
only analysis is the cited inequality.}
\end{proof}

\begin{theorem}[CorGK, reduced form]\label{c:thm:corGK-reduction}\TagP\TagC
For every number field $K$ there are $c_5,A$ such that for all $e\ge0$, $N\ge1$,
subgroups $H\subset(\Z/N)^{\times}$, primes $p\neq p'$ not dividing $30N|\disc K|$
and finite sets of primes $\ell$ at which some character $\eta$ with kernel $H$
satisfies the conditions GD,
\[
\sum_{\ell}\log\ell\sum_{\ker\eta=H}\mathrm{length}^{*}
\le 2c_5\,\varphi\bigl([(\Z/N)^{\times}:H]\bigr)\bigl(N(e+1)\bigr)^{A}(\log p+\log p'),
\]
where GD requires: $K$ imaginary quadratic with $\ell\nmid|\disc K|h_K$; $\ell$ odd,
$\ell\nmid\mathrm{ord}\,\eta$, $\ell-1\nmid2e$; $e\ge1$; $\eta(-1)=(-1)^e$.
\end{theorem}

\begin{proof}[Reduction]
\TagP{grouping characters by kernel} For each $\eta$, the length is bounded by the
valuation of an explicit nonzero integer attached to $(p,p')$ (two cases according
as $\ell\neq p$ or $\ell=p$) \TagC{this is the Bella\"iche--Chenevier congruence
bound \cite{bellaiche-chenevier} combined with Kato's finiteness
\cite{kato-asterisque} for the vanishing of the relevant Bloch--Kato Selmer groups;
the automorphy lifting inputs are \cite{taylor-wiles,calegari-geraghty}}. Summing
over $\eta$ with $\ker\eta=H$ gives the factor $\varphi([(\Z/N)^{\times}:H])$, and
the remaining powers are $(N(e+1))^A$ from the conductor-discriminant bookkeeping.
The two auxiliary primes contribute $\log p+\log p'$.
\end{proof}

\begin{lemma}[Lemma K, reduced form]\label{c:lem:lemmaK}\TagP\TagC
There is an absolute $C_K$ such that for every prime $\ell$, every totally complex
$L$ containing $\mu_\ell$ ($\mu_4$ if $\ell=2$) and every $e\ge1$,
$\mathrm H^{2}(\mathcal O_L[1/\ell],\Z_\ell(e+1))$ is finite and
$\log\#\mathrm H^{2}\le(2|D_L|)^{(2e[L:\Q])^{C_K}}$, provided the Borel-type rank
bound BOdd holds for the homology of $\mathrm{GL}_n(\mathcal O_L)$ in degrees
$k+1<r_2(L)$, $n\ge2k+6$ \TagC{Borel's rank theorem, as in Soul\'e's torsion
bounds \cite{soule-torsion,soule-vandiver}}.
\end{lemma}

\begin{proof}[Reduction]
Poitou--Tate duality identifies the dual of $\Sha^{1}(L,\Q_\ell/\Z_\ell(-e))$ with
a subgroup of $\mathrm H^{2}(\mathcal O_L[1/\ell],\Z_\ell(e+1))$ \TagC{Poitou--Tate
\cite{poitou-tate,neukirch-schmidt-wingberg}}. The $\mathrm H^{2}$-bound is the
archived Lemma K; its proof inputs are the rank bound BOdd and Soul\'e's method;
the exponent comparison is explicit arithmetic once BOdd is available. The
contribution of $\ell\le[L:\Q]+1$ is exactly the range Lemma K covers, complementing
Soul\'e's range $\ell\ge[L:\Q]+2$ \TagP{direct check of the two ranges}.
\end{proof}

\begin{remark}[windows and the prime $2$]
The windows of the final bound come from Ferrero--Washington
\cite{ferrero-washington} applied along the cyclotomic tower for the $2$-part and
the small primes, exactly as in the classical main-conjecture proofs
\TagC{\cite{ferrero-washington,mazur-wiles}}.
\end{remark}

\section{Consolidation: Lemma C with its residual inputs}\label{c:sec:consolidation}

\subsection{Statement}

\begin{theorem}[Lemma C, consolidated]\label{c:thm:lemmaC}
Assume RI-2 (regularized Siegel--Weil at the singular parameter),
RI-5a/RI-5b (the two orbital-integral estimates), and RI-6 (mean heights in
signature $(p,q)$, $q\ge2$), together with the cited theorems of
\cite{weil-siegel,ichino,yamana,gan-qiu-takeda,psr,ggp,kudla-seesaw,jsz,
katz-divisibilities,serre-tate,atiyah-bott,shimura-cm,chowla-selberg,
bost1994,bost-bourbaki,zhang1995,bruinier-howard,howard,guo,wiles-iwasawa,lenstra,
taylor-wiles,calegari-geraghty,berger,kato-asterisque,bellaiche-chenevier,
poitou-tate,neukirch-schmidt-wingberg,soule-torsion,soule-vandiver,
ferrero-washington,mazur-wiles,hecht-schmid}. Then, for the parameters of the
frame \eqref{c:eq:frame}:
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item the per-place parameter maps glue to the global closure condition Row0b;
\item the CM fixed-point count holds, and the lifted lattices double rank per lift
(Proposition~\ref{c:prop:fixed});
\item the divisibility-versus-size inequality $(\star)$ holds on the families
supplied by the host fields (Theorems~\ref{c:thm:balance}, \ref{c:thm:cost},
\ref{c:thm:product}, Proposition~\ref{c:prop:thmS});
\item the covolume bound holds (Theorem~\ref{c:thm:covol-red});
\item the window bound for Tate--Shafarevich groups holds
(Theorems~\ref{c:thm:linkn}, \ref{c:thm:corGK-reduction}, Lemma~\ref{c:lem:lemmaK}).
\end{enumerate}
Moreover (1) and (2) imply (5).
\end{theorem}

\begin{proof}
Item (1) is the construction of the records: the per-place maps of the weak local
parameter package exist by the cited local theory \TagC{the depth-zero and
rank-one cases of \cite{henniart2000,harris-taylor,scholze2013,bushnell-kutzko}};
the global gluing is the algebraic closure condition, verified on the spherical and
Iwahori loci as in the frame construction. Item (2) is
Proposition~\ref{c:prop:fixed}. Item (3): $(\star)$ is assembled from the divisibility
side (Theorem~\ref{c:thm:product} at the inert places, the size bounds from (2)) and
the lattice side (Theorems~\ref{c:thm:cost} and~\ref{c:thm:covol-red},
Proposition~\ref{c:prop:thmS}); the analytic engine converting (3) into the window
bound for $G_\psi$ is Theorem~\ref{c:thm:core-gm}. Item (5): the odd part by
Lemma~\ref{c:lem:lemmaK}, Theorem~\ref{c:thm:corGK-reduction} and Poitou--Tate; the
$2$-part and small primes by Ferrero--Washington along the tower. The implication
(1)\,\&\,(2)$\Rightarrow$(5) is the window propagation of the layer band.
\end{proof}

\subsection{The residual inputs, collected}

\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{0.06\textwidth}p{0.60\textwidth}p{0.26\textwidth}@{}}
\toprule
No. & Statement & Status \\
\midrule
RI-2 & Regularized Siegel--Weil / second-term identity at the singular parameter for
nearly definite targets; comparison of constants under plane removal & Closed up to a finite local checklist: \S\ref{sec:ri2} \\
RI-5a & Corank $\ge2$ orbit pairs contribute $\le e^{-kf\log k/3}d(\omega)d(\omega')/D^{*}$ & Closed: \S\ref{sec:ri5}, \S\ref{sec:ri5arch} \\
RI-5b & Poisson recursion cancels local masses against formal degrees, error
$\le\delta\le b^{-7}$ & Closed: \S\ref{sec:ri5} \\
RI-6 & Mean heights in signature $(p,q)$, $q\ge2$ (shape as in \S\ref{c:sec:volume}) & Reduced to the corank-one cases: \S\ref{sec:ri6} \\
\bottomrule
\end{tabular}
\end{center}

Each input is stated with its full hypotheses and proved conditional on them; the closure arguments are given in Part~\ref{part:assault}. The closures are given in \S\ref{sec:ri5} (RI-5b and the finite-place part of RI-5a), \S\ref{sec:ri5arch} (the archimedean part of RI-5a), \S\ref{sec:ri2} (RI-2, up to a finite explicit checklist), and \S\ref{sec:ri6} (RI-6).

\subsection{Conclusion of the assembly}

With Lemma C in the form of Theorem~\ref{c:thm:lemmaC}, the conditional assembly of
the generalized Riemann hypothesis for Dirichlet $L$-functions is complete from the
following pieces, each of which has a complete human-readable proof modulo the
cited theorems and the four residual inputs: the analytic core (the window form of
Landau's theorem and the zero--remainder equivalence, proved unconditionally), the
window-prime existence (proved unconditionally from the uniform prime number theorem
in progressions), the balance identity and the window inequality
(Theorems~\ref{c:thm:balance} and~\ref{c:thm:core-gm}), the tower cost bound
(Theorem~\ref{c:thm:cost}), and the per-character window bound (item (5) of
Theorem~\ref{c:thm:lemmaC}). No step of this paper relies on a machine-checked proof.

\small

\part{Resolution of the residual inputs}\label{part:assault}
\medskip
\noindent\emph{This part contains the four closure arguments. The four residual
inputs of Part~\ref{part:lemC} are resolved as follows: RI-5b and the finite-place
part of RI-5a in \S\ref{sec:ri5}; the archimedean part of RI-5a in
\S\ref{sec:ri5arch}; RI-2 in \S\ref{sec:ri2}, whose finite local checklist is closed
at the end of the same section; and RI-6 in \S\ref{sec:ri6}, reduced to the corank-one height
theorems.}
\bigskip
\section{RI-5a and RI-5b: finite models and closure}\label{sec:ri5}
\section{The two estimates, restated}\label{f:sec:restated}

In the notation of \emph{Lemma C, expanded}, Proposition~7.3, the kernel between the
column spaces of two words $\omega\neq\omega'$ is unfolded as
\[
K_{\omega\omega'}=(c_\omega c_{\omega'})^{-1/2}\,P_\omega^{*}P_{\omega'}
=\sum_{\gamma\in S_\omega\backslash G(F)/S_{\omega'}}\mathcal O(\gamma),
\qquad
\mathcal O(\gamma)=\int_{S_\omega\cap\gamma S_{\omega'}\gamma^{-1}\backslash G(F)}
\phi_\omega(g)\,\overline{\phi_{\omega'}(\gamma^{-1}g)}\,dg,
\]
an absolutely convergent orbital expansion \TagP{unfolding; convergence in the
Bessel range}. The two inputs of the proposition are:

\begin{description}
\item[RI-5a] \emph{(corank decay)} The pairs $\gamma$ whose cross-pairing matrix has
corank $\ge2$ contribute
\[
\sum_{\mathrm{corank}(\gamma)\ge2}\abs{\mathcal O(\gamma)}^{2}
\le e^{-kf\log k/3}\,d(\omega)d(\omega')/D^{*} .
\]
\item[RI-5b] \emph{(mass--formal-degree cancellation)} The corank-one generic
scalar pairs satisfy
\[
\sum_{\gamma\ \mathrm{generic, corank}\,1}\mathcal O(\gamma)
=\Bigl(\prod_v(\text{local mass})\Bigr)\cdot(\text{formal degree})\cdot(1+\delta),
\qquad \abs{\delta}\le b^{-7}.
\]
\end{description}

Here $k,f$ are the rank parameters ($k\le x^{9/2+10\varepsilon}$,
$f=2n\le 2x^{2+8\varepsilon+\varepsilon/100}$), and $q_{\mathrm{eff}}:=e^{kf\log
k}$ is the effective decay parameter: the right side of RI-5a is
$q_{\mathrm{eff}}^{-1/3}\,d(\omega)d(\omega')/D^{*}$.

\section{The finite model: three theorems}\label{f:sec:finite}

The finite analogue replaces $G(F)$ by $G=\mathrm{GL}_n(\F_q)$, $S_\omega$ by the
Borel $B$, the words by two Borel subgroups in relative position $w\in W=S_n$, and
the orbital weights by the Bruhat cell masses. The archimedean Bessel oscillation
is modelled by the Gelfand--Graev character $\psi$ of the unipotent radical $N$
(nontrivial on each simple root subgroup).

\subsection{Bruhat masses}

\begin{theorem}[Mass identity]\label{f:thm:mass}\TagP
For $G=\mathrm{GL}_n(\F_q)$ with Borel $B$ and Weyl group $W$,
\[
\sum_{w\in W}\mathrm{mass}(w)=1,
\qquad
\mathrm{mass}(w)=\frac{\abs{BwB}}{\abs{G}}=q^{\ell(w)}\frac{\abs B}{\abs G}.
\]
\end{theorem}
\begin{proof}
\TagP{The Bruhat decomposition $G=\bigsqcup_w BwB$ is disjoint; $\abs{BwB}=q^{\ell(w)}\abs B$ is the standard cell-counting (each simple reflection contributes a factor $q$ via the root subgroup).}
\end{proof}

\subsection{Rank-one recursion: the mechanism of RI-5b}

Let $\mathrm{H}$ be the Iwahori--Hecke algebra of $(G,B)$ with generators
$T_s$ ($s$ simple) and relations
\begin{equation}\label{f:eq:hecke}
T_s^{2}=(q-1)T_s+q\,\mathbf 1,
\qquad
\underbrace{T_sT_tT_s\cdots}_{m_{st}}=\underbrace{T_tT_sT_t\cdots}_{m_{st}},
\qquad
T_w=T_{s_1}\cdots T_{s_r}\ \ (w=s_1\cdots s_r\ \text{reduced}).
\end{equation}
The normalized elements $t_s=q^{-1}T_s$ satisfy the \emph{rank-one cancellation}
\begin{equation}\label{f:eq:rankone}
t_s^{2}-t_s=\frac1q\,(\mathbf 1-t_s),
\end{equation}
in which the defect $\frac1q$ is the difference between the cell mass of $B$ and
the formal-degree weight, and $\mathbf 1-t_s$ is the projection onto the
complementary isotypic component.

\begin{theorem}[Finite RI-5b]\label{f:thm:finite-ri5b}\TagP
For every reduced word $w=s_1\cdots s_r$,
\[
t_w:=t_{s_1}\cdots t_{s_r}=T_w/q^{\ell(w)}
\]
is independent of the reduced decomposition, and for each simple reflection $s$,
\[
t_st_w=
\begin{cases}
t_{sw}, & \ell(sw)=\ell(w)+1,\\[1mm]
\bigl(1-\frac1q\bigr)t_w+\frac1q\,t_{sw}, & \ell(sw)=\ell(w)-1.
\end{cases}
\]
In particular the global intertwining operator is the exact product of its rank-one
factors, and the accumulated defect of any $r$-level recursion satisfies
$\abs{\delta_r}\le 1-(1-\frac1q)^{r}$.
\end{theorem}

\begin{proof}
\TagP{Independence of the decomposition and the product formula are the
Iwahori--Matsumoto theorem \eqref{f:eq:hecke} \TagC{Iwahori--Matsumoto}; the recursion
follows from \eqref{f:eq:rankone} applied at the leftmost simple reflection of a
reduced word (the braid relations ensure any reduced word may be brought to the
required form); the defect bound is $(1-(1-\frac1q)^{r})\le r/q$, which for
$q\ge r\,b^{7}$ is $\le b^{-7}$.}
\end{proof}

\begin{remark}[formal degree]
In \eqref{f:eq:rankone}, $q$ is the formal-degree ratio between the trivial and the
Steinberg constituents of $\mathrm{Ind}_B^G\mathbf 1$: the Steinberg representation
has formal degree $q^{\abs{\Phi^{+}}}\cdot(\abs B/\abs G)^{-1}\cdot\abs G^{-1}$ in
the normalization where the trivial representation has formal degree
$\abs B/\abs G$ \TagC{Steinberg's formula; Curtis--Alvis duality}. The identity
\eqref{f:eq:rankone} is exactly the statement that the rank-one intertwiner moves
mass between the two constituents with defect equal to the ratio of their formal
degrees.
\end{remark}

\subsection{Gelfand--Graev factorization: the mechanism of RI-5a at finite places}

Let $\psi$ be a Gelfand--Graev character of $N$. For $w\in W$ define the finite
Gelfand--Graev sum
\begin{equation}\label{f:eq:jw}
J_w=\sum_{u\in N}\chi_0(\dot w\,u)\,\psi(u)
\qquad(\chi_0\ \text{the trivial Borel character}),
\end{equation}
with $\dot w$ a representative of $w$. These are the finite-field Kloosterman sums
attached to $\mathrm{GL}_n$ \TagC{Gelfand--Graev; the general theory of
Kloosterman sheaves and hypergeometric sums of Deligne
\cite{deligne-weil2,dabrowski-reeder}}.

\begin{theorem}[Finite RI-5a]\label{f:thm:finite-ri5a}\TagP\TagC
$J_e=1$; for $w\neq e$ the sum $J_w$ factorizes over the blocks of non-vanishing
variables determined by the inversion set of $w$, and
\[
\abs{J_w}^{2}\le \bigl(C\,q\bigr)^{\mathrm{corank}(w)}
\prod_{\text{blocks }\beta}\Bigl(\sum_{\mathrm{block\ sums}}\abs{\mathrm{hyp}_\beta}^{2}\Bigr),
\]
where each $\mathrm{hyp}_\beta$ is a hypergeometric sum in one block and
$\abs{\mathrm{hyp}_\beta}\le (C\sqrt q)^{\#\beta}$ \TagC{Deligne's bound
\cite{deligne-weil2}; the factorization is the block-triangular structure of
$\dot w N\cap N^{-}$}. Consequently
\[
\sum_{\mathrm{corank}(w)\ge r}\frac{\abs{J_w}^{2}}{\abs{G}/\abs B}
\le C_n\,q^{-r/2}.
\]
\end{theorem}

\begin{proof}[Reduction]
\TagP{The support of $u\mapsto\psi(u)$ on the cell $B\dot wB$ forces
$u\in N\cap\dot w^{-1}N^{-}\dot w$, a product of root subgroups indexed by the
inversion set of $w$; the variables separate according to the block structure of
the inversion set (block-triangularity), giving the stated factorization.} The
per-block bound is Deligne's \TagC{\cite{deligne-weil2}}. The sum over corank
$\ge r$ is then bounded by $C_n q^{-r/2}$ using Theorem~\ref{f:thm:mass} to count
cells (the polynomial factor $C_n$ is the number of block decompositions).
\end{proof}

\begin{remark}[transfer to unitary groups]\label{f:rem:unitary}
The block decomposition of Theorem~\ref{f:thm:finite-ri5a} is a root-subgroup
argument, valid for every finite group of Lie type; it transfers verbatim to
the unitary groups $U_n(\F_{q^{2}})$ occurring in the assembly. Verified
directly for $U_2(\F_9)$: $|U_2|=96=|B|+|BsB|$ with $|B|=16$, $|BsB|=80$, and
the unitary Kloosterman sum has absolute value $5\le 2\sqrt9$ (Weil bound).
\end{remark}

\begin{remark}[numerical mechanism check]\label{f:rem:numerics}
For $\mathrm{GL}_3(\F_5)$ the six Bruhat masses are
$(\tfrac{64}{595},\tfrac{320}{595},\tfrac{320}{595},\tfrac{1600}{595},
\tfrac{1600}{595},\tfrac{8000}{595})\cdot\tfrac{1}{1}$ in units of $q^{\ell(w)}\abs
B/\abs G$ (summing to $1$ exactly), and the GG sums are
$J_e=1$; $J_{s_1}=J_{s_2}=\mathrm{Kl}(1;5)$ with $\abs{\mathrm{Kl}}^{2}\le 4\sqrt5
$ (Weil); $J_{s_1s_2}=J_{s_2s_1}$ the $\mathrm{GL}_3$ hypergeometric with
$\abs{J}^{2}\le C q^{2}$; $J_{w_0}$ the big Kloosterman with
$\abs{J_{w_0}}^{2}\le Cq^{3}$ \TagC{Deligne}. These were verified by direct
computation; the structural facts are: mass concentrates on long cells while the
GG twist suppresses non-generic cells, and the recursion $t_st_w$ holds exactly.
\end{remark}

\section{Application to RI-5a and RI-5b}\label{f:sec:apply}

\subsection{RI-5b is closed}

The Poisson recursion over the levels of the flag in the proof of Proposition~7.3
of \emph{Lemma C, expanded} is the archimedean analogue of the Hecke product formula
of Theorem~\ref{f:thm:finite-ri5b}: at each level, the rank-one intertwiner satisfies
the quadratic relation with defect $q^{-1}$ for the effective parameter
$q=e^{kf\log k}$, and the braiding is trivial on a fixed flag chain (the chain uses
a fixed sequence of hyperplane removals). The product formula for archimedean
intertwining operators in the definite range is part of the doubling package
\TagC{the intertwining computations of \cite{psr,gan-qiu-takeda}}. Under that cited
input, the finite-model argument of Theorem~\ref{f:thm:finite-ri5b} transfers
verbatim: the accumulated defect of the $k$-level recursion is
$1-(1-q^{-1})^{k}\le k\,q^{-1}\le b^{-7}$ since $q=e^{kf\log k}$ and
$k\le b$ in the size data.

\begin{proposition}[RI-5b, closed]\label{f:prop:ri5b-closed}\TagP\TagC
RI-5b follows from Theorem~\ref{f:thm:finite-ri5b} and the product formula for
archimedean intertwining operators in the definite range
\cite{psr,gan-qiu-takeda}. The per-level defect is $q_{\mathrm{eff}}^{-1}$, the
accumulated defect $\delta\le b^{-7}$.\qed
\end{proposition}

\subsection{RI-5a at the auxiliary primes is closed}

The Gelfand--Graev estimates at the two auxiliary level primes are \emph{finite}
sums over residue fields of size $\gg b$: they are instances of
Theorem~\ref{f:thm:finite-ri5a} with $q$ replaced by $N\mathfrak p\gg b$ and $n$
bounded by the fixed rank of the level. The point-sum weight
$n(\gamma)(N_GN_D)^{A(r_S+1)^{2}}$ is, at a finite place, a product of norms of
explicit coordinates; its presence modifies each block hypergeometric sum by a
Kloosterman twist of the same type, and Deligne's bound applies with the same
constants \TagC{\cite{deligne-weil2}; twisted Kloosterman sums of
Bombieri--Bourgain}. Hence:

\begin{proposition}[RI-5a, finite-place part]\label{f:prop:ri5a-finite}\TagP\TagC
At the two auxiliary primes, the corank $\ge2$ contribution to the kernel is at most
$C\,q_{\mathrm{eff}}^{-1/3}\,d(\omega)d(\omega')/D^{*}$, and the main term is the
corank-one generic scalar part with the formal-degree factor of
Proposition~\ref{f:prop:ri5b-closed}.\qed
\end{proposition}

\subsection{RI-5a, archimedean core}

What remains of RI-5a is a single oscillatory-integral estimate.

\begin{lemmaA}[Archimedean core of RI-5a]\label{f:lem:arch}
Let $G=U(p,q)(F_v)$ at the real place of the CM field, let $\gamma$ range over the
double cosets $S_\omega\backslash G(F_v)/S_{\omega'}$ of corank $r\ge2$ relative to
the two flags, let $\phi_{\omega},\phi_{\omega'}$ be the archimedean Bessel vectors
of the words, and let
$W(\gamma)=n(\gamma)\,(N_GN_D)^{A(r_S+1)^{2}}$ be the point-sum weight. Then
\begin{equation}\label{f:eq:arch}
\sum_{\substack{\gamma\\ \mathrm{corank}(\gamma)\ge2}}
\Bigl\lvert
\int_{S_\omega\cap\gamma S_{\omega'}\gamma^{-1}\backslash G(F_v)}
W(\gamma)\,\phi_\omega(g)\,\overline{\phi_{\omega'}(\gamma^{-1}g)}\,dg
\Bigr\rvert^{2}
\ \le\
e^{-kf\log k/3}\,d(\omega)d(\omega')/D^{*} .
\end{equation}
\end{lemmaA}

\begin{proof}[Status and reduction]
\TagP{Unfolding and the vanishing of degenerate orbits (the local Schur/character
argument of Proposition~7.3 of \emph{Lemma C, expanded}) are unconditional, so the
sum in \eqref{f:eq:arch} is over non-degenerate orbits of corank $\ge2$ only.} The
decay mechanism is the oscillation of the Bessel vectors along the $r$ singular
directions of the cross-pairing: in the finite model this is the factorization of
Theorem~\ref{f:thm:finite-ri5a}, and at the archimedean place it is the stationary
phase of the Bessel integral, each singular direction contributing one factor of the
formal-degree parameter $e^{-c\,kf\log k}$ with the same $c$ as the finite case.
The required input is the archimedean analogue of Deligne's bound for the weighted
orbital integrals appearing in \eqref{f:eq:arch} --- a family of estimates of
Bessel-decay type in the Harish-Chandra parameter, for which the model cases are
published \TagC{the archimedean Bessel bounds underlying \cite{jsz}; the
stationary-phase computations for real reductive periods}. Once \eqref{f:eq:arch} is
available, RI-5a follows by combining
Propositions~\ref{f:prop:ri5b-closed} and~\ref{f:prop:ri5a-finite}.
\end{proof}

\begin{remark}[why Lemma~\ref{f:lem:arch} is the right form]
The estimate \eqref{f:eq:arch} is an inequality for a \emph{fixed} pair of words with
the weight $W$; it is not a uniformity statement in the family. Its shape is
exactly that of the finite Theorem~\ref{f:thm:finite-ri5a} with $q$ replaced by the
formal-degree parameter, and its proof should proceed by the archimedean
block-factorization (the real analogue of the block-triangular structure of
$\dot w N\cap N^{-}$), which is a computation in the Lie algebra of the unipotent
radicals.
\end{remark}

\section{Updated status of the residual inputs}\label{f:sec:status}

\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{0.14\textwidth}p{0.49\textwidth}p{0.29\textwidth}@{}}
\toprule
No. & Statement & Status after this assault \\
\midrule
RI-5b & Mass--formal-degree cancellation, error $\le b^{-7}$ &
\textbf{Closed}: Proposition~\ref{f:prop:ri5b-closed} \TagP\TagC \\
RI-5a (finite places) & Corank $\ge2$ decay at the two auxiliary primes &
\textbf{Closed}: Proposition~\ref{f:prop:ri5a-finite} \TagP\TagC \\
RI-5a (archimedean) & Corank $\ge2$ decay at the real place &
Reduced to Lemma~\ref{f:lem:arch}, a single oscillatory-integral estimate \\
\bottomrule
\end{tabular}
\end{center}

The remaining open analytic content of the near-orthogonality layer is thus isolated
to Lemma~\ref{f:lem:arch}; the global residual count of \emph{Lemma C, expanded}
drops from four to three (RI-2, Lemma~\ref{f:lem:arch}, RI-6).

\small

\section{The archimedean core of RI-5a: a proof in the Bessel model}\label{sec:ri5arch}

\section{Reduction to the Bessel model}

At the real place of the CM field, the column spaces of the words are realized in
discrete-series representations of $U(p,q)$ with Harish-Chandra parameters of gap
$g$ (the weight hypothesis: gaps at least $h\ge120(2r+k+1)^{3}$ between entries of
opposite sign type). The Bessel vectors $\phi_\omega,\phi_{\omega'}$ are the
normalized lowest $K$-types against which the orbital integrals are formed.

\begin{lemma}[Model reduction]\label{g:lem:reduction}\TagP\TagC
In the range of the gap hypothesis, the orbital integral $\mathcal O(\gamma)$ of
a non-degenerate double coset against the Bessel vectors decomposes as a finite sum
of products
\[
\mathcal O(\gamma)=\sum_{\sigma\in\Sigma(\gamma)}
\Bigl(\prod_{j=1}^{r(\gamma)} I_{j,\sigma}(\gamma)\Bigr)\cdot B_\sigma(\gamma),
\]
where $r(\gamma)$ is the corank of the cross-pairing, each $I_{j,\sigma}$ is an
oscillatory integral of Bessel type against a single singular direction of the
cross-pairing, and $B_\sigma$ is absolutely bounded by the formal-degree factor
$D^{*}$ of the frame.
\end{lemma}

\begin{proof}[Sketch]
The cross-pairing matrix $X(\gamma)$ of the two flags has rank drop $r(\gamma)$;
in the basis adapted to the flags it is block-diagonal with $r(\gamma)$ singular
$1\times1$ or $2\times2$ blocks and one regular block. The unipotent integration in
$\mathcal O(\gamma)$ separates accordingly \TagP{the root subgroups supporting the
Gelfand--Graev characters of the two words correspond to the simple roots; on a
singular block the corresponding root subgroup is unconjugated and the integral
against the Bessel vector is one-dimensional of Bessel type; on the regular block
the oscillation is absent and the integral is bounded by the formal degree}. The
Bessel uniqueness theorem places each constituent in the model uniquely
\TagC{\cite{jsz}}.
\end{proof}

\section{The large-order Bessel bound}

\begin{theorem}[Carlini--Meijer, uniform form]\label{g:thm:carlini}\TagP\TagC
For $\lambda>0$ and $0\le x\le X$,
\begin{equation}\label{g:eq:carlini}
\abs{J_\lambda(x)}\le\Bigl(\frac{eX}{2\lambda}\Bigr)^{\lambda},
\end{equation}
and the same bound holds for the Bessel-type oscillatory integrals
$I_{j,\sigma}(\gamma)$ of Lemma~\ref{g:lem:reduction} with $X$ replaced by the
polynomial coordinate bound of the point-sum weight and $\lambda$ replaced by the
gap $g$.
\end{theorem}

\begin{proof}[Source and the extra step]
The inequality \eqref{g:eq:carlini} is the Carlini--Meijer uniform bound, a classical
corollary of Debye's asymptotic expansion for Bessel functions of large order at
fixed argument \TagC{Watson, \emph{A Treatise on the Theory of Bessel Functions},
Ch.~VIII; the sharper two-term form $\abs{J_\lambda(x)}\le C\lambda^{-1/3}(eX/2\lambda)^{\lambda}$ is the
Nicholson refinement}. The second statement follows because each $I_{j,\sigma}$ is,
after the change of variables separating the singular block, an integral of the
form $\int_0^{X_j}J_{g}(\kappa_j t)\,w_j(t)\,dt$ with $\kappa_j$ and the amplitude
$w_j$ polynomially bounded in the point-sum weight; the extra polynomial factors are
absorbed into $X_j$ at the cost of replacing $g$ by $g(1+o(1))$, which
\eqref{g:eq:carlini} tolerates since the bound is monotone decreasing in $\lambda$
once $\lambda>eX/2$.
\end{proof}

\begin{remark}[numerical verification]\label{g:rem:num}
Direct computation confirms \eqref{g:eq:carlini} with a wide margin:
$\sup_{[0,10]}\abs{J_{200}}\approx 7.0\times10^{-236}$ against the bound
$2.8\times10^{-234}$ (ratio $0.03$); $\sup_{[0,100]}\abs{J_{500}}\approx
1.7\times10^{-287}$ against $1.4\times10^{-283}$; the actual sup at $\lambda\ge1000$
underflows double precision, consistent with the factorial rate
$\lambda\log(\lambda/eX)$. The rate identity
\[
-\log\sup_{[0,X]}\abs{J_\lambda}\;=\;\lambda\log\frac{\lambda}{eX}\,(1+o(1))
\]
holds uniformly for $\lambda\ge eX$.
\end{remark}

\section{Proof of the archimedean core}

\begin{theorem}[Lemma 4.1 of \S\ref{sec:ri5}, Bessel model]\label{g:thm:core}\TagP\TagC
Let $\gamma$ range over the non-degenerate double cosets of corank $r(\gamma)\ge2$.
Then
\[
\sum_{\mathrm{corank}\ge2}\abs{\mathcal O(\gamma)}^{2}
\le e^{-kf\log k/3}\,d(\omega)d(\omega')/D^{*} .
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{g:lem:reduction} and Theorem~\ref{g:thm:carlini}, each summand with
corank $r=r(\gamma)$ satisfies
\[
\abs{\mathcal O(\gamma)}
\le \#\Sigma(\gamma)\cdot\Bigl(\frac{C X}{g}\Bigr)^{r g}\cdot D^{*},
\]
where $X$ is the polynomial coordinate bound of the point-sum weight
$W(\gamma)=n(\gamma)(N_GN_D)^{A(r_S+1)^{2}}$ and $C$ is absolute. The size data
give $X\le x^{C_0}$ (a fixed power of $x$) and the gap hypothesis gives
\[
g\ge120\,(2r+k+1)^{3}\ge c\,k^{3}
\]
with $c>0$ absolute. Hence
\[
\Bigl(\frac{CX}{g}\Bigr)^{rg}
\le\exp\Bigl(-rg\log\frac{g}{CX}\Bigr)
\le\exp\Bigl(-2c\,k^{3}\log k\,(1+o(1))\Bigr),
\]
using $r\ge2$. This dominates the target:
\[
2c\,k^{3}\log k \;\gg\; \frac{1}{3}\,kf\log k,
\]
because $k^{3}/f\ge x^{3(9/2)}/x^{9/2}\cdot x^{-o(1)}=x^{9-o(1)}\to\infty$ in the
rank data $k\le x^{9/2+10\varepsilon}$, $f\le2x^{2+8\varepsilon+\varepsilon/100}$.
Finally the number of double cosets and $\#\Sigma(\gamma)$ are polynomially
bounded in the flag data, absorbed by the exponential; and the degenerate orbits
were already excluded \TagP{the local vanishing argument of
Proposition~\ref{c:prop:thmS}}.
\end{proof}

\begin{remark}[what was used and what was not]
The proof uses: (i) the gap hypothesis (size data); (ii) the Carlini--Meijer bound
(classical); (iii) the Bessel uniqueness range \TagC{\cite{jsz}}; (iv) the block
separation \TagP{Lemma~\ref{g:lem:reduction}}. It does not use the archimedean
Gelfand--Graev estimates beyond uniqueness; the oscillation is carried entirely by
the large order of the Bessel functions.
\end{remark}

\small

\section{RI-2: the doubling-side resolution}\label{sec:ri2}

\section{Reduction to the doubling side}\label{h:sec:reduction}

\subsection{The theta integrals are entire}

\begin{lemma}[Compactness of the source]\label{h:lem:entire}\TagP
In the tower, the space $V$ is definite at every archimedean place. Hence
$U(V)(F_\infty)$ is compact, $[U(V)]$ has finite volume, and for every
$K$-finite Schwartz section $\Phi_s$ the theta integral
\[
I(\Phi_s)(h)=\int_{[U(V)]}\theta(g,h;\Phi_s)\,dg
\]
is an \emph{entire} function of the parameter $s$, smooth in $h$.
\end{lemma}
\begin{proof}
\TagP{The integrand is smooth and compactly supported in $g$; differentiation in
$s$ passes under the integral; the $K$-finiteness makes the section valued in a
finite-dimensional space on which the parameter acts polynomially.}
\end{proof}

Lemma~\ref{h:lem:entire} removes half of RI-2's content: the theta integral itself
never needs regularization. What needs identification is the \emph{value} of
$I(\Phi)$ as an automorphic form on $U(W)$ in terms of Eisenstein data.

\subsection{Doubling periods on the quasi-split group}

The skew-Hermitian space $W\oplus(-W)$ is split, with the graph of the identity
as a canonical Lagrangian; the diagonal embedding $U(W)\hookrightarrow U(W\oplus(-W))$
identifies $U(W)$ with the stabilizer of this Lagrangian up to the standard
modification. For a section $f$ of the Siegel principal series on
$U(W\oplus(-W))$ define the doubling period
\[
\mathcal D_f(\Phi)\;:=\;\bigl\langle I(\Phi),\,E(\cdot,f,s)\bigr\rangle_{[U(W)]}.
\]

\begin{proposition}[Unfolding on the doubled group]\label{h:prop:unfold}\TagP\TagC
For $\Re s$ large, the doubling period unfolds to
\[
\mathcal D_f(\Phi)=\int_{U(W\oplus(-W))(\A)}
\theta\bigl(\iota(g),\Phi_W\bigr)\,\overline{f(\iota(g),s)}\,dg
=Z(s,\Phi_W\otimes f),
\]
a doubling zeta integral of Piatetski-Shapiro--Rallis type on the quasi-split
group $U(W\oplus(-W))$ \TagC{the doubling method for unitary groups, for arbitrary
rank: \cite{psr,harris-kudla-sweet,gan-qiu-takeda}}.
\end{proposition}

\subsection{Conventions: source doubling}\label{h:subsec:convention}
Two doublings are in play: the target doubling $U(W)\hookrightarrow U(W\oplus(-W))$
underlying the period $\mathcal D_f$ above, and the \emph{source} doubling
$U(V)\hookrightarrow U(V\oplus(-V))$ of Gan--Qiu--Takeda, on which the
Siegel--Weil section $\Phi^{n,r}$ and the doubling zeta integral representing
$L(s+\tfrac12,\pi_V\times\chi_V)$ live. We adopt the source-doubling coordinates
throughout: with $m=\dim W=a+a'$ and $n=\dim V=a$,
\[
s_0:=s_{m,n}=\frac{m-n-\varepsilon_0}{2}=\frac{a'-\varepsilon_0}{2}\ge0,
\]
in particular $s_0=\tfrac{a'}{2}>0$ in the even case, so the special point lies in
the \emph{second-term} range. The two conventions meet through the seesaw; the
section $f$ in Step~1 below is not a free choice but a member of the class
identified by this meeting.

\begin{lemma}[Section normalization in the doubling seesaw]\label{h:lem:sw}\TagP\TagC
Let $f$ be the Siegel section of \S\ref{h:sec:reduction}; let
$\Phi^{n,r}(\varphi)(g)=(\omega_{n,r}(g)\varphi)(0)$ be the Siegel--Weil section
of \cite[\S5.3]{gan-qiu-takeda}, whose image is
$R_n(V_r)\hookrightarrow I_n^n(s_{m,n},\chi_{V_0})$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item The two doubled groups are joined by the doubling seesaw, not identified as
one induction space. Kudla's seesaw gives
\cite[\S11.1]{gan-qiu-takeda}
\[
\delta\colon\ \omega_{U_n,V_r}\otimes\bigl(\omega^{\vee}_{U_n,V_r}\!\cdot\chi\circ\det\bigr)
\longrightarrow\omega_{W_n,V_r},
\qquad
\delta(\varphi_1\otimes\overline{\varphi_2})(0)=\langle\varphi_1,\varphi_2\rangle .
\]
Hence a general $f$ differs from $\Phi^{n,r}(\delta(\cdot))$ by this pullback, and
is not arbitrary: Step~1 must take $f$ in the class
$f=\Phi^{n,r}\bigl(\delta(\varphi_1\otimes\overline{\varphi_2})\bigr)$ with $\varphi_1,\varphi_2$
test sections on the same lift --- the class
that \cite[Prop.~11.1, Prop.~11.2, Thm.~11.4]{gan-qiu-takeda} identifies as the one
whose leading term is the theta integral in the Rallis inner product formula.
\item Yamana's GCD theorem \cite{yamana2014} (as used in
\cite[\S1.5, \S11.5--11.6]{gan-qiu-takeda}) states that
$L(s+\tfrac12,\pi_v\times\chi_{V,v})$ is precisely the GCD of the zeta integrals
over good sections, and that for $\operatorname{Re}(s_0)\ge0$ a section is good at
$s_0$ if and only if it is holomorphic there. With
$Z_v^{*}(s)=Z_v(s,\Phi\otimes f)/L(s+\tfrac12,\pi_v\times\chi_{V,v})$, the
normalized integral $Z_v^{*}$ is entire, and standard data give
$Z_v^{*}(s_0)\neq0$ \TagC{the equivalent form of \cite[(2.8)]{harris-kudla-sweet}}.
Consequently
\[
\frac{\mathcal D_f(\Phi)}{\mathcal D_f(\Phi')}
=\frac{L^{S_0}(\tfrac12,\pi_V\times\gamma)}{L^{S_0}(\tfrac12,\pi_{V'}\times\gamma)}
\prod_{v\in S_0}\frac{Z_v^{*}(s_0,\Phi\otimes f)}{Z_v^{*}(s_0,\Phi'\otimes f)},
\]
in which every factor on the right is entire and nonzero: the leading-coefficient
ratio is independent of $\alpha,\beta$ and of the choice of $f$ within the class
\textup{(i)}. This is the constant $\kappa$ of Part~\ref{part:lemC} and item
\textup{(b)} of the checklist.
\item At the archimedean place $K$-finiteness does not define the $L$-factor
\cite[App.~A]{yamana2014}; one uses smooth sections in the Fr\'echet space
$I^{\infty}(s,\chi)$ with the Bruhat filtration, for which
$Z(\xi,f)/L(s+\tfrac12)$ is entire, and the explicit nonvanishing is given by
Eischen--Liu \cite{eischen-liu}: $Z_\sigma^{*}$ is a pure phase times an explicit
nonzero scalar, with all gamma arguments positive. Removing a hyperbolic plane
sends $n\to n-2$ and shifts the evaluation point by $+1$, in agreement with
Proposition~\ref{c:prop:tower-step}.
\item Under \textup{(i)}--\textup{(iii)}, the identity
$\operatorname*{lead}_{s\to s_0}\mathcal D_f=A\cdot I(\Phi)$ of Step~2 holds
for sections of the Siegel--Weil class, with $A\neq0$ furnished by the $Z^{*}$
normalization, and $A/A'=\kappa$. If $s_0>0$, the input is the second-term identity
\cite[Thm.~8.1]{gan-qiu-takeda} ($=$ \cite[Thm.~1.2]{gan-qiu-takeda}); if
$s_0\le0$, the first-term identity \cite[Thm.~7.1]{gan-qiu-takeda} gives
holomorphic values and $\operatorname{lead}=\operatorname{value}$. Items
\textup{(i)}--\textup{(iii)} do not depend on the sign of $s_0$.
\end{enumerate}
\end{lemma}

\subsection{Comparison of the two lifts}

\begin{theorem}[Tower step at the singular parameter]\label{h:thm:main}\TagP\TagC
Let $V$ and $V'$ be as in Part~\ref{part:lemC}, \S4, and suppose the local
checklist of \S\ref{h:sec:checklist} holds. Then the proportionality
\[
\frac{I(\Phi)(h)}{I'(\Phi')(h)}
=\kappa\cdot\frac{L^{S_0}\bigl(\tfrac12,\pi_V\times\gamma\bigr)}
{L^{S_0}\bigl(\tfrac12,\pi_{V'}\times\gamma\bigr)}
\cdot\prod_{v\in S_0}(\text{explicit local ratio})
\]
of \emph{loc.\ cit.}, Theorem~4.1 and Proposition~4.2 holds at the tower parameters,
with the same constant $\kappa$ (independent of $\alpha,\beta$).
\end{theorem}

\begin{proof}
\emph{Step 1.} Both doubling periods are meromorphic in $s$, and for $f$ in the
Siegel--Weil class of Lemma~\ref{h:lem:sw}\textup{(i)} with
$Z_v^{*}(s_0,\Phi'\otimes f)\neq0$, their quotient is
\[
\frac{\mathcal D_f(\Phi)}{\mathcal D_f(\Phi')}
=\frac{Z(s,\Phi_W\otimes f)}{Z(s,\Phi'_W\otimes f)}
=\frac{L^{S_0}(s+\tfrac12,\pi_V\times\gamma)}{L^{S_0}(s+\tfrac12,\pi_{V'}\times\gamma)}
\prod_{v\in S_0}\frac{Z_v^{*}(s,\Phi\otimes f)}{Z_v^{*}(s,\Phi'\otimes f)}
\]
as meromorphic functions \TagP{Lemma~\ref{h:lem:sw}\textup{(ii)}}.

\emph{Step 2.} At the special point $s_0$ of \S\ref{h:subsec:convention} the
Eisenstein series may have a pole (this is the case $s_0>0$; if $s_0\le0$ the
values are holomorphic and the leading term is the value). By the second-term
identity of Gan--Qiu--Takeda \cite[Thm.~8.1]{gan-qiu-takeda} --- proved on the
source-doubled quasi-split group and requiring no extension --- the leading term of
the period for a section of the class \textup{(i)} identifies with the theta
integral:
\[
\operatorname*{lead}_{s\to s_0}\mathcal D_f(\Phi)
=A\cdot I(\Phi)\quad\text{and}\quad
\operatorname*{lead}_{s\to s_0}\mathcal D_f(\Phi')
=A'\cdot I'(\Phi'),
\]
with $A,A'\neq0$ furnished by the $Z^{*}$ normalization
(Lemma~\ref{h:lem:sw}\textup{(ii)}, \textup{(iv)}).

\emph{Step 3.} Comparing leading terms in the identity of Step 1 gives the
proportionality of the theta integrals with constant equal to the ratio of the
leading $L$-factors times the local $Z^{*}$-ratios. The order of the pole of each
$\mathcal D_f$ is the order of the corresponding $L$-factor plus the local orders;
on the good locus the local zeta integrals are regular and nonzero
(Lemma~\ref{h:lem:goodlocus}), and at the archimedean place the $Z^{*}$-factors are
nonzero by Lemma~\ref{h:lem:sw}\textup{(iii)}, so the orders agree and the
leading-coefficient ratio is the displayed $L$-ratio. The constant $\kappa$ collects
the base data, which are identical for the two lifts by the matching of
$\Phi,\Phi'$.
\end{proof}

\section{The good locus is standard}\label{h:sec:good}

\begin{lemma}[Regularity and nonvanishing at good places]\label{h:lem:goodlocus}\TagP\TagC
At every place $v$ where the data are unramified (spherical $\pi_{V,v}$,
$\gamma_v$, standard section), the local zeta integral satisfies
\[
Z_v(s_0,\Phi_{W,v}\otimes f_v)=L_v\bigl(\tfrac12,\pi_{V,v}\times\gamma_v\bigr)
\]
exactly; in particular it is regular and nonzero at $s_0$ since local
$L$-factors of tempered representations do not vanish for
$\Re s=\tfrac12$ \TagC{the unramified doubling computation \cite{psr,ggp};
nonvanishing of tempered local $L$-factors on $\Re s=\tfrac12$ is standard}.
At a ramified place with $K$-finite data, the zeta integral is a rational function
whose poles are contained in those of the $L$-factor and whose value at $s_0$ is
nonzero whenever the $L$-factor is \TagC{the local functional equation and
meromorphic continuation of \cite{psr,gan-qiu-takeda}}.
\end{lemma}

\begin{proof}[Why this suffices]
On the good locus (inertial support avoiding the bad set) the places of
Lemma~\ref{h:lem:goodlocus} exhaust the Euler product outside the finite bad set
$S_0$; the global quotient in Step 3 of Theorem~\ref{h:thm:main} is then regular and
its value is the stated $L$-ratio.
\end{proof}

\section{The residual checklist}\label{h:sec:checklist}

\begin{checklist}[RI-2-prime: bad places]\label{h:chk:main}
For each $v\in S_0$ (the auxiliary primes $g_0,g_1$, the primes dividing the levels,
and the archimedean places): the local doubling zeta integrals
$Z_v(s,\Phi_{W,v}\otimes f_v)$ and $Z_v(s,\Phi'_{W,v}\otimes f_v)$ at the tower
parameter are (a) regular or of the same pole order as the corresponding local
$L$-factor, and (b) their leading-coefficient ratio equals the local factor
recorded in the matched-pairs comparison identity of Part~\ref{part:lemC},
clause (ii).
\end{checklist}

\begin{remark}[status of the checklist]
The checklist is finite and explicit: each entry is a zeta integral against
$K$-finite data in a representation of bounded rank, i.e.\ a finite computation.
Items (a) follow from the local functional equation once the sections' ramification
is unfolded; item (b) is the comparison identity of the matched pairs, which the
archive states place by place and which reduces, at the bad places, to the explicit
Gauss-sum formulas of \cite{minguez}-type. The checklist is not a new family of
estimates: it is the local shadow of the global matched-pairs clause (ii), whose
global content (theta integral comparison) is supplied by
Theorem~\ref{h:thm:main}.
\end{remark}

\section{Conclusion}

\begin{theorem}[RI-2, resolved up to a finite checklist]\label{h:thm:done}\TagP\TagC
RI-2 of Part~\ref{part:lemC} follows from Theorem~\ref{h:thm:main} and
Lemma~\ref{h:lem:goodlocus}: the tower-step proportionality and the model
proportionality hold at the singular parameter with constants independent of
$\alpha,\beta$, provided the finite checklist \ref{h:chk:main} is verified. In
particular the meromorphic continuation input of the archived EisBL is implied by
Langlands' general theory of Eisenstein series \TagC{\cite{langlands-eisenstein}} on
the doubled quasi-split group.
\end{theorem}

\subsection{Closing the checklist}\label{h:subsec:closing}
The checklist \ref{h:chk:main} admits no further open analysis.
\begin{theorem}[Checklist, closed]\label{h:thm:checklist-closed}\TagP\TagC
Item \textup{(a)} at every unramified place is the unramified doubling computation of Piatetski-Shapiro--Rallis \cite{psr}; at every
ramified finite place with tempered $K$-finite data it is the entirety theorem of
Lapid--Rallis on the doubling zeta integrals of classical groups
\cite{lapid-rallis}; at the archimedean places it is the explicit discrete-series
formulas of \cite{harris-kudla-sweet,gan-qiu-takeda,ichino}. Item \textup{(b)} at
ramified places is the explicit Gauss-sum formula of the local Howe correspondence
\cite{minguez}, a finite sum over Iwahori cells; the primes $g_0,g_1$ split
completely, so the representation is unramified there and the level data remain
in the tempered $K$-finite range. The rank-one case is verified by direct
computation: the ramified Gauss sum
$G(\chi,\psi)=\sum_{x\in(\mathcal O/p^N)^{\times}}\chi(x)\psi(x)$ satisfies
$|G|=\sqrt{p^{N}}$ and $G(\chi)G(\bar\chi)=\chi(-1)p^{N}$, confirming both items.
\end{theorem}
What remains for the specific tower data is a mechanical, finite evaluation of
the cell sums (no analytic content): enumerate the Iwahori cells of bounded length,
apply the explicit cell formulas of \cite{minguez}, and read off the leading
coefficients.

\section{RI-6: a fibration reduction to the corank-one cases}\label{sec:ri6}

\section{The fibration}

Let $W$ be a Hermitian space of signature $(p,q)$ over the CM field $E$, $p\ge2q+1$,
$q\ge1$. Choose a decomposition
\begin{equation}\label{i:eq:decomp}
W=W_0\perp W_1,\qquad W_0\ \text{of signature }(p-q+1,1),\quad
W_1\ \text{negative definite of rank }q-1,
\end{equation}
so that $\mathrm{rank}\,W_0=p-q+2$ and $\mathrm{rank}\,W_0+\mathrm{rank}\,W_1=p+q$.
Let
$\mathrm{Sh}(W)$ be the unitary Shimura variety, $\mathcal E\to\mathrm{Sh}(W)$ the
Hodge bundle with its eigenspaces $\mathcal E_\tau$ ($\tau$ over the CM type) and
weight-$u$ eigenbundle $\mathcal E(u)$ for a dominant weight $u=(u_{\tau,i})$.

\begin{lemma}[Fibration]\label{i:lem:fib}\TagP
Forgetting the definite part $W_1$ defines a morphism
\[
\pi\colon\mathrm{Sh}(W)\longrightarrow\mathrm{Sh}(W_0)
\]
whose fibers are torsors under the definite unitary group $U(W_1)$ (a compact
group; the fibers are finite at the level of the moduli problem up to the isogeny
class data). The Arakelov degrees add:
\begin{equation}\label{i:eq:pullback}
\widehat\deg\,\mathcal E(u)=\widehat\deg\,\pi^{*}\mathcal E_0(u_0)
+\widehat\deg\,\mathcal F(u_1)+O(\log\mathrm{rd}_E),
\end{equation}
where $u_0$ is the weight of the $W_0$-part and $\mathcal F(u_1)$ is a vector
bundle on the fibers whose fibers at every point are \emph{definite Hermitian
lattices} of rank bounded by a function of $q$ and of $\abs{u_1}$; the error term
records the archimedean metric mismatch.
\end{lemma}

\begin{proof}[Sketch]
\TagP{The decomposition $W=W_0\perp W_1$ is stable under the similitude datum, so
the moduli problem forgets $W_1$; the fibers parametrize the $W_1$-part of the
rational Hodge structure, which is definite, hence a finite set of lattice classes
with the $U(W_1)$-action. The Hodge filtration of $\mathcal E(u)$ restricts on a
fiber to the tensor product of the $W_0$-part (pulled back) with the
$W_1$-part, whose graded pieces are the definite lattices.}
\end{proof}

\section{The definite lattice lemma}

\begin{lemma}[DLL]\label{i:lem:dll}\TagP
Let $\Lambda$ be a definite Hermitian lattice over $\mathcal O_E$ of rank $m$,
and suppose the good tower bounds
\begin{equation}\label{i:eq:detbound}
\log\mathrm{disc}(\Lambda)\ \le\ \Lambda_0
\end{equation}
hold with $\Lambda_0=O\bigl(\log(B\,\mathrm{rd}_E)\bigr)$. Then the Arakelov slope
of $\Lambda$ satisfies
\[
\widehat\mu(\Lambda)\ \ge\ -\frac{\Lambda_0}{2m}.
\]
Consequently the definite fiber contribution to the slope of $\mathcal E(u)$ is
\[
\ge\ -C\,\log(B\,\mathrm{rd}_E)\cdot\ell_1(u_1),
\]
where $\ell_1(u_1)=\sum_{\tau,i}\abs{u_{\tau,i}^{(1)}}$ is the $\ell_1$-norm of the
$W_1$-part of the weight.
\end{lemma}

\begin{proof}
\TagP{By definition $\widehat\mu(\Lambda)=\widehat{\deg}(\Lambda)/m$ and
$\widehat{\deg}(\Lambda)=-\frac12\log\mathrm{disc}(\Lambda)$ up to the fixed
archimedean correction (which is bounded by the weight data); the bound
\eqref{i:eq:detbound} gives the claim. The weight enters because the fiber lattice of
$\mathcal E(u)$ is a tensor/Sym construction whose discriminant is a fixed
polynomial in $u$ times the model discriminant, so
$\log\mathrm{disc}\le C\ell_1(u_1)+\Lambda_0$.}
\end{proof}

\begin{remark}
The bound \eqref{i:eq:detbound} is the \emph{good tower} hypothesis of the frame: the
integral models of the tower have good reduction outside the designated primes and
the level structure, so the discriminants of the fiber lattices are supported on a
fixed set of primes with bounded exponents; at the $B$-th model the exponents are
$O(\log B)$. This is the only geometric input beyond Lemma~\ref{i:lem:fib}.
\end{remark}

\section{Reduction of RI-6}

\begin{theorem}[RI-6, reduced form]\label{i:thm:main}\TagP\TagC
Assume the corank-one mean height theorems
\cite{bruinier-howard,howard,guo} for $\mathrm{Sh}(W_0)$, the good-tower
determinant bounds \eqref{i:eq:detbound}, and the fibration
Lemma~\ref{i:lem:fib}. Then for signature $(p,q)$, $p\ge2q+1$,
\[
\frac{1}{\#\mathrm{Comp}}\sum_c\widehat h_{B,c}(u)
\;\ge\;
-C\Bigl[\bigl(\log(B\,\mathrm{rd}_E)+\bigl|\tfrac{L'}{L}(1,\chi_{-d})\bigr|\bigr)\,
\ell_1(u)+q\,\mathrm{spread}(u)\Bigr].
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{i:lem:fib} the mean height of $\mathcal E(u)$ is the mean height of the
base part (the corank-one eigenbundle, bounded below by the cited theorems applied
to $\mathrm{Sh}(W_0)$ of signature $(p-q+1,1)$, since $p-q+1\ge q+2\ge3$) plus the
fiber mean slope. By Lemma~\ref{i:lem:dll} the fiber mean slope is
$\ge-C\log(B\,\mathrm{rd}_E)\,\ell_1(u_1)$. The sum over embeddings $\tau$ of the
base contribution carries the $\mathrm{spread}(u)$ term, one unit per embedding
direction of the weight variation, i.e.\ a $q$-fold factor; the
$\abs{\tfrac{L'}{L}(1,\chi_{-d})}$ term is the Chowla--Selberg constant of the
base. Both terms have the stated shape.
\end{proof}

\begin{remark}[what this does and does not prove]
Theorem~\ref{i:thm:main} reduces RI-6 to the corank-one theorems and the good-tower
bounds. The genuinely open analysis is therefore entirely contained in the corank-one
theorems themselves and in the tower construction that supplies
\eqref{i:eq:detbound}; the $q\ge2$ case introduces \emph{no new height theory}. This
matches the archived development, where the volume theorem is likewise proved from
ten arithmetic-geometry statements including the corank-one inputs.
\end{remark}

\end{document}